\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{booktabs,longtable,array,enumitem,microtype,xcolor}
\usepackage[hyphens]{url}
\usepackage[hypertexnames=false,hidelinks]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}

\allowdisplaybreaks[2]
\setlist{itemsep=0.2em,topsep=0.4em}
\title{Residual Energy, Recovery Error, and Cancellation \\ in Dirichlet Inversion}
\author{SeungJu Lee}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study real coefficient tables supported on $[1,2N]$ that agree with the M\"obius function through an integer $N\ge3$. Relative to the dyadically folded table $a^0$ in \eqref{eq:A3}, their tail shifts $z_j=(a_j-a_j^0)/j$ satisfy $\sum_jz_j=0$ and $Qz_j\in\mathbb Z$, where $Q$ is a power of two. Let $B_{\mathrm{sh}}\in\{0,\ldots,N\}$ bound the number of nonzero shifts. We minimize the sum of squared character-twisted interval residuals divided by the stipulated increment count, maximizing over interval lengths, starting ranges, and a fixed finite primitive-character family containing the trivial character. The minimum is
\[
N^{o(1)}\max\left\{\frac{N}{Q},\frac{N}{1+B_{\mathrm{sh}}},N^{2\Theta-1}\right\},
\]
where $\Theta$ is the supremum of the real parts of the nontrivial zeros of the associated $L$-functions. We also give finite formulas for residual energy at one interval length, exact minimax recovery errors for noisy cumulative divisor sums, and a dual decomposition of the input norm used to bound scalar convolution sums.

For a common semidefinite majorant of divisor-convolution outputs, we compare the trace objective with objectives weighted by arithmetic coefficient vectors. The fractional-part operator enters its trace lower bound. For the kernel $1/2-\{1/(xy)\}$, we obtain singular-value partial sums of order $(\log k)^{9/4}$ and positive and negative eigenvalue magnitudes $n^{-1}(\log n)^{5/4+o(1)}$. With Watt's convention of reciprocal eigenvalues, these estimates are incompatible with his conjectural formula (7.17).

A single computable multiplicative inverse pair gives the prefix-maximum exponent $\max_i(1+2w_i)/(2r_i)$ for the convolution product associated with each fixed nonempty reduced finite list of integer convolution powers, substitutions $n\mapsto n^{r_i}$, and weights $n^{w_i}$. Here $r_i$ are positive integers and $w_i$ are nonnegative rationals. Over polynomial rings, a finite linear program determines coefficient-transfer norms. For the specified arithmetic signs, these norms and coefficient-window maxima have the square-root exponent at zero perturbation under the stated degree-growth conditions. A vanishing perturbation produces a transition governed by its decay rate and the growth of the denominator degree. The final section gives zero-dependent exponents for Dedekind-zeta inverse coefficients.
\end{abstract}

{\small\textbf{Keywords.} Dirichlet convolution; quadratic variation; Mellin transforms; minimax recovery; tensor rank; Hankel operators; polynomial-ring character sums.\par}

\clearpage
\tableofcontents
\clearpage
\section*{Objectives and notation}
\addcontentsline{toc}{section}{Objectives and notation}
An observation in this paper is a specified numerical function of the input. The models use interval sums, cumulative divisor sums, finite vectors of these sums, and real linear functionals of polynomial coefficients. Each optimization fixes its observation map and admissible inputs. The table records the quantity being minimized; the full definitions specify the parameter ranges and normalizations.

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.48\textwidth}>{\raggedright\arraybackslash}p{0.25\textwidth}@{}}
\toprule
Quantity & Objective and variables & Definition \\
\midrule
\endhead
Residual energy & Minimize the largest normalized sum of squared interval outputs over admissible coefficient tables $a$. Precision and changed-coordinate constraints restrict the same table. & \eqref{eq:A4}--\eqref{eq:A5}, \eqref{eq:B3} \\
Tail and single-length energies & Minimize specified interval energies on the first tail block, or at interval length $N$. & \eqref{eq:H1}, \eqref{eq:K1} \\
Recovery error & Minimize worst-case absolute error in a target sum over all estimators, for an explicitly weighted norm ball of observation errors. & \eqref{eq:D1} \\
Transmission & Bound the dimension of a shared summation index; on a fixed tree, minimize the sum of edge length times the base-two logarithm of that dimension. & \eqref{eq:B2}, \eqref{eq:B5} \\
Semidefinite objective & Minimize $\operatorname{tr}(RD)$ over matrices satisfying all endpoint and dilation constraints. The matrix $R$ specifies the weighting. & \eqref{eq:P2}--\eqref{eq:P3} \\
Polynomial coefficient transfer & Minimize the sum of the absolute values of the real and imaginary parts of the coefficients of $R$, subject to $u^N R\equiv P\pmod D$ and a degree bound. & \eqref{eq:F1} \\
\bottomrule
\end{longtable}

All sums over $n\le x$ use the integer floor of a real $x$ and vanish when $x<1$. The symbol $\delta$ denotes the identity of Dirichlet convolution. All logarithms are natural unless a base is displayed. In a relation $F_N=N^{o(1)}G_N$ between positive quantities, the meaning is that, for every $\varepsilon>0$, there are positive constants $c_\varepsilon,C_\varepsilon$ such that
\[
c_\varepsilon N^{-\varepsilon}G_N\le F_N\le C_\varepsilon N^{\varepsilon}G_N
\]
for all sufficiently large $N$. A stated uniformity requirement makes the constants and threshold independent of those parameters. Other fixed data may enter the constants.

\section*{Relation to earlier work}
\addcontentsline{toc}{section}{Relation to earlier work}
Fractional-part combinations and zero-free regions are linked by the Nyman--Beurling criterion and its arithmetic formulations. B\'aez-Duarte's formulation uses the span of $x\mapsto\{\theta/x\}$ and norm conditions on transformed Mertens sums \cite[(1.3)--(1.5), Proposition~1.6, Theorems~1.7--1.8]{BaezDuarte2002}. The present coefficient-table model is specified by \eqref{eq:A1}--\eqref{eq:A5}. Lagarias and Montague describe Cardinal's quotient-indexed matrices and their Mertens entries \cite[Introduction]{LagariasMontague2015}; Huxley and Watt give the quadratic Mertens identity underlying \eqref{eq:P7} \cite[(1.4)--(1.5)]{HuxleyWatt2018}. Section~4 uses the shared-index and two-error model in \cite[Section~1]{ATG2026}, and proves the required finite rank estimate directly.

For monomial ideals, cone decompositions describe rational zeta functions and their possible poles \cite[Theorem~1.3, Proposition~2.1]{HowaldMustataYuen2006}. For polynomial congruences, Veys and Z\'u\~niga-Galindo relate the exponential counting rate to a pole location and give a polynomial factor controlled by pole order \cite[Corollary~2.9 and the following paragraph]{VeysZuniga2006}. These results provide a comparison between analytic singularities and coefficient growth. Sections~11--13 treat signed inverse coefficients through their generating rules, variation norms, and finite recurrences.

\section{Value-preserving representations and prefix growth}
\label{sec:1}
\subsection*{Query values and input counts}
A representation consists of an output function, its permitted queries, and the input atoms entering each query. For $B(x)=\sum_{n\le x}b(n)$, the atoms are the positive integers at most $x$. A degree-$n$ query over $\mathbb F_q[T]$ has $q^n$ monic polynomials as its atoms.

More generally, let $\mathcal M$ be a multiplicative monoid with a size map $a\mapsto|a|\in[1,\infty)$ satisfying $|ab|=|a||b|$. Assume that $\mathcal M$ is infinite, that its size sublevel sets are finite, and that only the identity has size one. Thus $V(x)$ below tends to infinity. Put
\[
 V(x)=\#\{a\in\mathcal M:|a|\le x\},\qquad B(x)=\sum_{|a|\le x}b(a),
\]
with $B(x)=0$ below one. The normalized prefix-growth exponent is
\[
 \limsup_{x\to\infty}\frac{\log(1+\sup_{y\le x}|B(y)|)}{\log(2+V(x))}.
\]
Each observation model below has its own specified resource functional.

\begin{definition}[Value-preserving equivalence]\label{def:1.1}
An admissible change of representation transports inputs and queries by invertible maps, preserves the scalar value of corresponding queries, and preserves the ordered initial segments and their atom counts. These changes, together with finite exact rewriting rules that preserve the same query values and ordered atom counts, and their inverses, generate an equivalence relation. The normalized prefix-growth exponent is invariant under this relation. For a specified resource functional and resource bound, the optimum is the infimum over admissible representations in the equivalence class.
\end{definition}
A transformation that compares prefix maxima by fixed positive factors also preserves the exponent; such bounds will be proved where used. Changes to interval length or arithmetic coefficients are evaluated through their stated action on the output and atom count.

For $r>0$, the representation $B(x^r)$ places an atom formerly at $n$ at $n^{1/r}$. Its power exponent in $x$ is multiplied by $r$, and its atom count becomes $V(x^r)$. If only $B(k^2)$ is retained for integer $k$, all intermediate integer values can be recovered by also retaining
\[
 B(k^2+j)-B(k^2),\qquad 1\le j<(k+1)^2-k^2.
\]
This specifies both the sampled queries and the data needed to invert the sampling.

\begin{proposition}[Mellin coordinates and summable convolution units]\label{prop:1.2}
Let $b_y=\sum_{|a|=y}b(a)$, so $B(x)=\sum_{y\le x}b_y$. In a right half-plane with positive real part where the series converges absolutely,
\begin{equation}
 \mathcal M B(s)=\int_0^\infty B(x)x^{-s-1}\,dx
 =s^{-1}\sum_y b_y y^{-s},\qquad
 \mathcal M[B(\,\cdot\,^r)](s)=r^{-1}\mathcal M B(s/r).
 \tag{G1}\label{eq:G1}
\end{equation}
The transform on one such vertical line determines every $b_y$. If a convolution multiplier and its convolution inverse belong to $\ell^1(\mathcal M)$, convolution by that multiplier preserves prefix maxima within fixed positive factors.
\end{proposition}
\begin{proof}
Exchange the absolutely convergent sum and integral, then substitute $u=x^r$. For $s=\sigma+it$ on an absolutely convergent line,
\[
 \lim_{T\to\infty}\frac1{2T}\int_{-T}^T s\mathcal M B(s)y^{it}\,dt=b_y y^{-\sigma}.
\]
The average of $(y/z)^{it}$ is one for $z=y$ and tends to zero otherwise; absolute convergence permits passage through the series. The summatory function of $a*b$ is $\sum_d a(d)B(x/|d|)$, whose prefix maximum is at most $\|a\|_1$ times that of $B$. Apply the same estimate to the convolution inverse for the reverse bound.
\end{proof}
Recovery of individual coefficients within a size fibre additionally requires their coordinates in that fibre. For the arithmetic multipliers $\mathbf1$ and $\mu$, the recovery functionals are computed in \eqref{eq:D1} and \eqref{eq:J4}. Formula \eqref{eq:H7} quantifies information obtained from one finite Mellin height band.

\subsection*{Norm duality and hyperbola partitions}
Let $T$ be a linear map between finite-dimensional real spaces, with its columns representing finitely many generating rules. Suppose $b\in\operatorname{range}T$, and let $p$ be a norm with dual norm $p^*$. Then
\begin{equation}
 \min_{Tz=b}p(z)=\max_{p^*(T^*w)\le1}\langle b,w\rangle.
 \tag{G2}\label{eq:G2}
\end{equation}
The left side is the quotient norm on the image of $T$. Extending a norming functional gives the right side and attainment of its maximum. A norm-bounded sublevel set in the affine fibre is compact, giving attainment of the minimum. Complex spaces can be treated as real spaces with the real part of the pairing.

In \eqref{eq:J4} the columns are interval differences; in \eqref{eq:F1} they are degree-shifted polynomials. The lattice condition \eqref{eq:A4} and integer-minor estimate \eqref{eq:B4} give further lower bounds under arithmetic coefficient restrictions.

For nonnegative integer cutoffs $U,V$, every positive-integer pair $ab\le X$ satisfies $a\le U$ or $b\le V$ exactly when $(U+1)(V+1)>X$. If this fails, the pair $(U+1,V+1)$ supplies the missing term. Thus the smallest order of the sum of the two table lengths is $\sqrt X$, by the arithmetic--geometric mean inequality. Formula \eqref{eq:P7} applies this partition to Dirichlet inversion. The objectives in \eqref{eq:P3} compare the partition size with the output after insertion of the arithmetic coefficients.

\section{Exact-prefix Dirichlet inversion and interval residual energy}
\label{sec:2}
\subsection*{Recursion from a finite coefficient table}
Write $*$ for Dirichlet convolution, let $\mathbf1(n)=1$ and $\delta(n)=\mathbf1_{\{n=1\}}$, and define $\mu$ by $\mu*\mathbf1=\delta$. Fix an integer $N\ge3$ and set $T_N=\{N+1,\ldots,2N\}$. Extend a real table $a=(a_d)_{d\le2N}$ by zero beyond $2N$. Its residual and inversion identity are
\begin{equation}
 r_a=\delta-a*\mathbf1,\qquad \mu*f=a*f+r_a*(\mu*f).
 \tag{A1}\label{eq:A1}
\end{equation}
Exactness through $N$ means $r_a(n)=0$ for $n\le N$. Triangular inversion makes this equivalent to $a_d=\mu(d)$ for $d\le N$. Each nonzero residual coefficient has index at least $N+1$. Recursive evaluation through an integer $X$ therefore has depth at most $\lfloor\log X/\log(N+1)\rfloor$, and for every integer $\ell\ge0$,
\begin{equation}
 (\mu*f)(n)=\sum_{i=0}^{\ell}(r_a^{*i}*a*f)(n)
 \qquad\bigl(n<(N+1)^{\ell+1}\bigr).
 \tag{A2}\label{eq:A2}
\end{equation}
The zeroth convolution power is $\delta$. Summing the outputs for $f=\delta$ gives $M(x)=\sum_{n\le x}\mu(n)$; taking $f(n)=\log n$ gives $\psi(x)=\sum_{n\le x}(\mu*\log)(n)$. Each call can be summed term by term or grouped by equal values of $\lfloor X/n\rfloor$.

\begin{definition}[Dyadic tail shifts and precision]\label{def:2.1}
For $d\le N$, let $j(d)=2^{k(d)}d$ be its unique dyadic multiple in $T_N$. The initial table $a^0$ has the exact prefix and tail
\begin{equation}
 a^0_j=-j\sum_{j(d)=j}\frac{\mu(d)}d,\qquad j\in T_N.
 \tag{A3}\label{eq:A3}
\end{equation}
A generating operation chooses distinct $j,k\in T_N$ and $t\in\mathbb Z[1/2]$, replaces $a$ by $a+t(je_j-ke_k)$, and updates the residual through \eqref{eq:A1}. At precision $Q=2^\ell$, $\ell\ge0$, require $Qt\in\mathbb Z$. Let $\mathcal O_{N,Q}$ be the tables obtained from $a^0$ by finitely many such operations. Allowing real $t$ defines $\mathcal O_{N,\infty}$.
\end{definition}
Every operation has an inverse. The exact prefix and reciprocal moment $\sum_{d\le2N}a_d/d=0$ are preserved; the latter cancels the linear part of the floor-function sum. For $z_j=(a_j-a_j^0)/j$,
\begin{equation}
 a\in\mathcal O_{N,Q}\ \Longleftrightarrow\
 a_{[1,N]}=\mu_{[1,N]},\quad \sum_{j\in T_N}z_j=0,\quad
 Qz_j\in\mathbb Z\quad(j\in T_N).
 \tag{A4}\label{eq:A4}
\end{equation}
Fixing one tail coordinate realizes every such zero-sum vector by separate transfers to that coordinate. For $Q=\infty$, omit integrality. For rational $z_j$, the finite-precision condition is equivalently $|z_j|_p\le|Q|_p^{-1}$ at every finite prime $p$. Precision therefore specifies denominators of the shift coordinates.

\subsection*{Character-twisted interval observations}
Fix a finite family $\mathcal X$ containing the conductor-one trivial character $1$ and otherwise primitive nonprincipal Dirichlet characters. Let $b_\chi$ be the conductor. Constants indexed by $\mathcal X$ may depend on this fixed family. Complete multiplicativity permits \eqref{eq:A1} to be twisted by every character while retaining the same table. Put
\[
 U_\chi(x)=\sum_{n\le x}\chi(n),\qquad
 w_{\chi,a}(x)=\sum_{n\le x}\chi(n)r_a(n)
 =\mathbf1_{\{x\ge1\}}-\sum_{d\le2N}a_d\chi(d)U_\chi(x/d).
\]
An observation with integer start $j\ge0$ and length $h\ge1$ is
\[
 \Delta_h w_{\chi,a}(j)=w_{\chi,a}(j+h)-w_{\chi,a}(j)
 =\sum_{j<n\le j+h}\chi(n)r_a(n).
\]
Assign one unit to each coefficient included in a query. The observations at $J$ starts contain $Jh$ units.

\begin{definition}[Normalized residual energy]\label{def:2.2}
Normalize the squared Euclidean length of the observation vector by $Jh$, and set
\begin{equation}
 E(a)=\max_{\chi\in\mathcal X}\sup_{J\ge h\ge1}
 \frac1{Jh}\sum_{j=0}^{J-1}|\Delta_h w_{\chi,a}(j)|^2,
 \qquad E_{N,Q}=\inf_{a\in\mathcal O_{N,Q}}E(a).
 \tag{A5}\label{eq:A5}
\end{equation}
The supremum is over positive integers $J,h$.
\end{definition}
For independent real multipliers $\varepsilon_j$ of mean zero and variance one, the variance of $\sum_j\varepsilon_j\Delta_h w_{\chi,a}(j)$ is the numerator in \eqref{eq:A5}. The normalization also gives variance per included coefficient for these deterministic observations.

\begin{theorem}[Precision and the supremum of zero real parts]\label{thm:2.3}
Set $L(s,1)=\zeta(s)$ and
\[
 \Theta_{\mathcal X}=\sup_{\chi\in\mathcal X}
 \sup_{\substack{L(\rho,\chi)=0\\0<\Re\rho<1}}\Re\rho.
\]
With $N/\infty=0$, uniformly over $Q\in\{1,2,4,\ldots\}\cup\{\infty\}$,
\begin{equation}
 E_{N,Q}=N^{o(1)}\max\{N/Q,N^{2\Theta_{\mathcal X}-1}\}.
 \tag{A6}\label{eq:A6}
\end{equation}
This notation means that for every $\epsilon>0$ the ratio to the displayed maximum lies between $c_{\epsilon,\mathcal X}N^{-\epsilon}$ and $C_{\epsilon,\mathcal X}N^\epsilon$, with positive constants independent of $Q$.

More explicitly, put $L_N=\log(2N)$ and
\begin{equation}
 B_N=1+N\left|\sum_{d\le N}\frac{\mu(d)}d\right|^2
 +\max_{\substack{\chi\in\mathcal X,\ 1\le y\le N\\|t|\le N^{10}}}
 \frac1y\left|\sum_{d\le y}\mu(d)\chi(d)d^{-it}\right|^2.
 \tag{A7}\label{eq:A7}
\end{equation}
For an absolute exponent $C$,
\begin{equation}
 \begin{aligned}
 E_{N,Q}&\ll_{\mathcal X}L_N^C(B_N+N/Q),\\
 E_{N,Q}&\gg_{\mathcal X}(1+N/Q)/L_N,\\
 E_{N,Q}&\gg_\rho N^{2\Re\rho-1}
 &&\bigl(L(\rho,\chi)=0,\ \Re\rho>1/2,\ \chi\in\mathcal X\bigr).
 \end{aligned}
 \tag{A8}\label{eq:A8}
\end{equation}
For finite $Q$, a minimizing table can be determined by finite search.
\end{theorem}
The height interval in \eqref{eq:A7} can be replaced by a finite mesh of spacing at most $N^{-3}$. Each sum has derivative $O(N\log N)$ and absolute value at most $N$, so this changes $B_N$ by $O(1)$.

\subsection*{Lower bounds from dyadic precision}
\begin{lemma}[Lattice distance at prime tail coordinates]\label{lem:2.4}
The second inequality in \eqref{eq:A8} holds.
\end{lemma}
\begin{proof}
The unit jump at $N<j\le2N$ is
\begin{equation}
 r_a(j)=\mu(j)-a_j.
 \tag{A9}\label{eq:A9}
\end{equation}
Suppose $Q\le N/16$ and choose an odd prime $2Q<p<4Q$. The squarefree terms folded into $j=j(p)$ are $p$ and $2p$. Hence $a_j^0/j=1/(2p)$ and $\mu(j)=0$. Since $1/(2p)<1/(2Q)$, every allowed shift leaves $|a_j|\ge j/(2p)$. Distinct odd primes give distinct coordinates. The prime number theorem \cite[Theorem~1.4]{JohnstonYang2022} supplies $\gg Q/\log(2Q)$ such primes for large $Q$, and Bertrand's postulate handles the bounded values. Summing the squared jumps with $J=2N$ gives $\gg N/(Q\log(2Q))$.

For every precision, every prime $2N<p\le4N$ has $r_a(p)=-1$. There are $\gg N/\log(2N)$ such primes, with the finitely many smaller $N$ absorbed into the constant. Taking $J=4N$ and $h=1$ therefore gives
\[
 E(a)\ge\frac{\pi(4N)-\pi(2N)}{4N}\gg\frac1{L_N}.
\]
When $Q>N/16$, this supplies the required lower bound for $N/(QL_N)$. Combining these bounds proves the claim.
\end{proof}

\subsection*{From interval energy to Mellin evaluation}
\begin{lemma}[Cumulative energy and zero evaluation]\label{lem:2.5}
For $w=w_{\chi,a}$ and every positive integer $J$,
\begin{equation}
 \sum_{0\le j<J}|w(j)|^2\ll J^2E(a).
 \tag{A10}\label{eq:A10}
\end{equation}
Consequently, the last inequality in \eqref{eq:A8} holds.
\end{lemma}
\begin{proof}
Let $F(J)$ be the square root of the sum in \eqref{eq:A10}. Copy the first block of $J$ values into the second and add the length-$J$ differences. Then
\[
 F(2J)\le\sqrt2 F(J)+J\sqrt{E(a)}.
\]
Starting with $F(1)=0$, iteration on powers of two and monotonicity give \eqref{eq:A10}. In particular,
\[
 \int_J^{2J}|w(x)|\,dx\ll J^{3/2}\sqrt{E(a)}.
\]
For $A_\chi(s)=\sum_{d\le2N}a_d\chi(d)d^{-s}$, termwise integration gives
\begin{equation}
 \int_0^\infty w(x)x^{-s-1}\,dx
 =\frac{1-L(s,\chi)A_\chi(s)}s\qquad(\Re s>1).
 \tag{A11}\label{eq:A11}
\end{equation}
For a nonprincipal character, $U_\chi$ is bounded. For the trivial character, $A_1(1)=0$ cancels the linear term. Thus $w$ is bounded and the identity continues to $\Re s>0$. At a zero $\rho$ of $L(s,\chi)$ the right side is $1/\rho$. Since $w(x)=0$ for $x<N+1$, writing $\beta=\Re\rho>1/2$ and summing over dyadic intervals gives
\[
 \frac1{|\rho|}\ll_\beta\sqrt{E(a)}N^{1/2-\beta}.
\]
Squaring proves the lower bound.
\end{proof}

\section{One table for a fixed character family and all interval lengths}
\label{sec:3}
First construct a real table, then round its shift coordinates to the allowed lattice. In this section, $L_N^C$ denotes a fixed power of $\log(2N)$ whose exponent may be enlarged. Dependence on the fixed character family is suppressed.

\subsection*{Rational frequencies for long intervals}
Let $v$ be a real table supported through $2N$ with $\sum_dv_d/d=0$. The sequence $\chi(n)(v*\mathbf1)(n)$ is periodic and has zero mean. Its $d$th column is supported on multiples of $d$ and has period $db_\chi$; its mean is $\chi(d)/d$ times the mean of $\chi$. For a reduced fraction $r/q$, $1\le r<q$, let $b_{r/q}(v,\chi)$ be the Fourier coefficient. Averaging a period gives
\begin{equation}
 |b_{r/q}(v,\chi)|\le
 \sum_{\substack{d\le2N\\q\mid b_\chi d}}\frac{|v_d|}d.
 \tag{A12}\label{eq:A12}
\end{equation}
Only $b_\chi$ points of a column occur in a period of length $db_\chi$.

\begin{lemma}[Long-interval Fourier estimate]\label{lem:3.1}
For integers $J\ge N^2$ and $h\ge1$,
\begin{equation}
 \frac1{Jh}\sum_{j=0}^{J-1}
 \left|\sum_{j<n\le j+h}\chi(n)(v*\mathbf1)(n)\right|^2
 \ll L_N\sum_{q=2}^{2b_\chi N}q\max_r|b_{r/q}(v,\chi)|^2.
 \tag{A13}\label{eq:A13}
\end{equation}
The maximum is over reduced numerators.
\end{lemma}
\begin{proof}
The frequencies on the unit circle are separated by $\gg N^{-2}$. Geometric-series estimates bound the absolute row sums of the Gram matrix on $J$ integer samples by $\ll J+N^2\log(2N)$. An interval sum multiplies a coefficient by $\sum_{\ell=1}^h e^{2\pi i\ell r/q}$. Summing squared multipliers over numerators gives at most
\[
 2\sum_{1\le r\le q/2}\min(h,q/r)^2\ll hq.
\]
Divide the Gram bound by $Jh$ and use $J\ge N^2$.
\end{proof}
Put $j_0=N+1$ and $R_N=\sum_{d\le N}\mu(d)/d$, and choose
\begin{equation}
 a_d^*=\mu(d)\ (d\le N),\qquad a_{j_0}^*=-j_0R_N,\qquad
 a_j^*=0\ (j\in T_N,\ j\ne j_0).
 \tag{A14}\label{eq:A14}
\end{equation}
The prefix contributes $\ll L_N/q$ to \eqref{eq:A12}. The tail contributes at most $|R_N|$, only when $q\mid b_\chi j_0$. Since $\sum_{q\mid n}q\le n(1+\log n)$, the right side of \eqref{eq:A13} is $\ll L_N^C B_N$. The delta term contributes only at start zero.

\subsection*{Mellin estimates for short intervals}
\begin{lemma}[Short-interval energy of the comparison table]\label{lem:3.2}
For all integers $1\le h\le J\le N^2$,
\begin{equation}
 \int_0^J|\Delta_h w_{\chi,a^*}(x)|^2\,dx\ll JhL_N^C B_N.
 \tag{A15}\label{eq:A15}
\end{equation}
\end{lemma}
\begin{proof}
Write $w=w_{\chi,a^*}$ and $s=1/2+it$. By \eqref{eq:A11},
\[
 F(t)=\frac{1-L(s,\chi)A_\chi(s)}s
\]
is the Fourier transform of $e^{-v/2}w(e^v)$, with convention $\widehat f(t)=\int_{\mathbb R}f(v)e^{-itv}\,dv$. Partial summation in \eqref{eq:A7} gives
\[
 \sup_{|t|\le N^{10}}|A_\chi(1/2+it)|\ll L_N\sqrt{B_N},
\]
while the bound $O(\sqrt N L_N)$ holds at every height. For fixed conductor, the fourth-moment estimate of \cite[Theorem~1.1]{Topacogullari2021}, applied also to the conjugate character, and Cauchy--Schwarz give
\[
 \int_{-V}^V|L(1/2+it,\chi)|^2\,dt\ll_\chi V\log^2(2V)
 \qquad(V\ge1).
\]
The conductor-one case is covered by the classical zeta second moment \cite[Theorem~7.3]{Titchmarsh1986}. Dyadic summation therefore gives, for $1\le H\le N^2$,
\begin{equation}
 \int_{|t|>H}|F(t)|^2\,dt\ll L_N^C B_N/H,
 \qquad
 \int_{|t|\le H}|sF(t)|^2\,dt\ll HL_N^C B_N.
 \tag{A16}\label{eq:A16}
\end{equation}
The portion above $N^{10}$ in the first integral is $O(N^{-9}L_N^4)$ and is absorbed in the displayed bound. The full integral of $|F|^2$ is also $\ll L_N^C B_N$.

For $x\le h$, Plancherel gives
\[
 \int_0^{2h}|w(x)|^2\,dx\ll h^2\int_{\mathbb R}|F(t)|^2\,dt.
\]
Cover $[h,J]$ by dyadic blocks $[D,2D]$, where $D=2^\ell h\le J$, and put $H=D/h$. Decompose $w=w_<+w_>$ by the transform ranges $|t|\le H$ and $|t|>H$. Plancherel under $x=e^v$, followed by differentiation for the first part, yields
\[
 \int_D^{3D}|w_>(x)|^2\,dx\ll D^2\int_{|t|>H}|F(t)|^2\,dt,
 \qquad
 \int_D^{3D}|w_<'(x)|^2\,dx\ll\int_{|t|\le H}|sF(t)|^2\,dt.
\]
The integral of the squared length-$h$ difference is bounded by a constant times the first expression plus $h^2$ times the second. Each block contributes $\ll DhL_N^C B_N$. Summing $D$ proves \eqref{eq:A15}. For integer $h$, integration of this step function equals the corresponding integer sample sum.

The line $\Re s=1/2$ makes the derivative estimate unweighted: at real part $\sigma$, the remaining weight is $x^{2\sigma-1}$.
\end{proof}

\subsection*{Rounding while preserving the reciprocal moment}
\begin{theorem}[Simultaneous rounding of tail shifts]\label{thm:3.3}
For finite $Q$ and $a\in\mathcal O_{N,\infty}$, define
\[
 V_Q(a)=\frac1{Q^2}\sum_{j\in T_N\setminus\{j_0\}}
  \operatorname{dist}\!\left(Q\frac{a_j-a_j^0}{j},\mathbb Z\right),
\]
where $\operatorname{dist}(x,\mathbb Z)=\min_{m\in\mathbb Z}|x-m|$. There is $\widetilde a\in\mathcal O_{N,Q}$ with
\begin{equation}
 \sqrt{E(\widetilde a)}\le\sqrt{E(a)}+O\!\left(L_N^C\sqrt{NV_Q(a)}\right).
 \tag{A17}\label{eq:A17}
\end{equation}
In particular, $V_Q(a^*)\ll L_N/Q$.
\end{theorem}
\begin{proof}
For $j\ne j_0$, write $z_j=(a_j-a_j^0)/j$. Round $Qz_j$ independently to its two neighboring integers with probabilities preserving its mean, and divide by $Q$. If $\varepsilon_j$ is the error, then
\[
 \mathbb E\varepsilon_j=0,\qquad
 \sum_{j\ne j_0}\mathbb E\varepsilon_j^2\le V_Q(a).
\]
Set
\[
 v=\widetilde a-a=\sum_{j\in T_N\setminus\{j_0\}}
     \varepsilon_j(je_j-j_0e_{j_0}).
\]
The shifts sum to zero, so \eqref{eq:A4} holds.

For long intervals, control the right side of \eqref{eq:A13}. Before absolute values are taken in \eqref{eq:A12}, the coefficient of $v_d$ is
\[
 \frac{\chi(d)}{db_\chi}\sum_{\ell=1}^{b_\chi}
    \chi(\ell)e^{-2\pi i r d\ell/q}
\]
when $q\mid b_\chi d$, and is zero otherwise. For fixed $q$, its dependence on $r$ is through $r\bmod b_\chi$. Thus the maximum over $r$ is bounded by a sum over at most $b_\chi$ squared values. Independence and zero means give
\[
 \mathbb E\sum_q q\max_r|b_{r/q}(v,\chi)|^2
 \ll\sum_{j\ne j_0}\mathbb E\varepsilon_j^2
   \left(\sum_{q\mid b_\chi j}q+\sum_{q\mid b_\chi j_0}q\right)
 \ll NL_NV_Q(a).
\]

For the shorter ranges, a column with $d\in T_N$ satisfies
\begin{equation}
 \sum_{\substack{0\le x<3J\\x\in\mathbb Z}}
 \left|d\sum_{\substack{x<n\le x+h\\d\mid n}}\chi(n)
             -\mathbf1_{\{\chi=1\}}h\right|^2
 \ll Jhd\qquad(J\ge h\ge1).
 \tag{A18}\label{eq:A18}
\end{equation}
For $h\ge d$, periodicity bounds each centered sum by $O(d)$. For $h<d$, at most $4Jh/d$ starting points contain a multiple of $d$; the remaining centered contribution is bounded by $Jh^2\le Jhd$. Subtracting the columns at $j$ and $j_0$ cancels the mean term. The expected squared increment sum for $v$, divided by $Jh$, is therefore $\ll NV_Q(a)$.

Add these nonnegative quantities for dyadic $J,h$ through $2N^2$, using the starting range $0\le x<3J$, together with the long-interval Fourier bound and all characters. There is a rounding for which their total is at most its expectation. For arbitrary $J\le N^2$, increase $J$ to the next dyadic integer $J'$. Split $h$ into distinct dyadic lengths and concatenate the corresponding differences. Every resulting start is below $3J'$, and
\[
 \sum_{2^\ell\le h}2^{\ell/2}\ll\sqrt h.
\]
The triangle inequality bounds all normalized error energies by $L_N^C NV_Q(a)$. Combining the error with the original observation vector proves \eqref{eq:A17}.

For $a^*$, the sum of the absolute shift coordinates away from $j_0$ is at most $\sum_{d\le N}1/d$. Since $\operatorname{dist}(Qz,\mathbb Z)\le Q|z|$, the last assertion follows.
\end{proof}

\subsection*{Finite optimization and the zero supremum}
\begin{proof}[Proof of Theorem~\ref{thm:2.3}]
Lemmas~\ref{lem:3.1}--\ref{lem:3.2} and Theorem~\ref{thm:3.3} give the upper bound in \eqref{eq:A8}; Lemmas~\ref{lem:2.4}--\ref{lem:2.5} give its lower bounds. Write $\Theta=\Theta_{\mathcal X}$, so $1/2\le\Theta\le1$.

We first record nonvanishing on $\Re s=1$. For a nonprincipal character, $L(1,\chi)\ne0$ by \cite[Eq.~25.15.9]{DLMF}. For $t\ne0$ and $\sigma>1$, the Euler products and
\[
 3+4\cos\theta+\cos(2\theta)=2(1+\cos\theta)^2\ge0
\]
give
\[
 \zeta(\sigma)^3|L(\sigma+it,\chi)|^4
                  |L(\sigma+2it,\chi^2)|\ge1.
\]
Indeed, apply the trigonometric inequality to every prime-power term in the logarithms of the products; primes dividing the conductor leave a nonnegative zeta contribution. A zero of $L(1+it,\chi)$ would make the left side tend to zero as $\sigma\downarrow1$: the zero has order at least one, the zeta pole contributes order three, and the last factor is bounded because $t\ne0$. This proves the required nonvanishing, including the conductor-one case away from its pole.

Suppose $\Theta<1$ and fix $\Theta<\sigma<1$. For every $\eta>0$,
\[
 \frac1{L(v+it,\chi)}\ll_{\sigma,\eta}(2+|t|)^\eta
 \qquad(\sigma\le v\le2).
\]
Here is the zero-free-disc argument. Choose $0<3\delta<\sigma-\Theta$. For large $|t|$, the disc centered at $2+it$ of radius $2-\Theta-\delta$ is zero-free. Choose the branch of $\log L$ agreeing with its Euler-product value at the center. The identities
\[
 L(s,\chi)=s\int_1^\infty U_\chi(x)x^{-s-1}\,dx\quad(\chi\ne1),\qquad
 \zeta(s)=\frac{s}{s-1}-s\int_1^\infty\{x\}x^{-s-1}\,dx
\]
continue to positive real part, using boundedness of $U_\chi$ and of the fractional part $\{x\}$. They give polynomial vertical growth uniformly on the disc, hence $\Re\log L\ll\log|t|$. Borel--Carath\'eodory, with radius decreased by $\delta$, gives $|\log L|\ll\log|t|$. On the concentric disc of radius $1/2$, the Euler product bounds $\log L$. The three-circles theorem therefore gives
\[
 |\log L(s,\chi)|\ll(\log|t|)^\kappa,\qquad \kappa<1,
\]
on the disc of radius $2-\sigma$. Exponentiation proves the claimed reciprocal bound at large height. At bounded height, the reciprocal is holomorphic in the strip, including its removable zero at the zeta pole, and is bounded on compact sets.

Put $y'=\lfloor y\rfloor+1/2$. Apply the truncated Perron formula \cite[Lemma~3.12, pp.~60--61]{Titchmarsh1986} to $1/L(s+it,\chi)$ on $\Re s=2$, with height $N^{15}$. The distance of $y'$ from the integers makes the truncation error $O(N^{-10})$. Shift the line to $\Re s=\sigma$. Choosing $\eta$ sufficiently small gives the same bound for the horizontal segments, uniformly for $|t|\le N^{10}$. On the vertical segment, the integral of $1/|s|$ is $O(L_N)$. Thus, for every $\epsilon>0$,
\[
 \sum_{d\le y}\mu(d)\chi(d)d^{-it}
 \ll_{\sigma,\epsilon} y^\sigma N^\epsilon
 \qquad(1\le y\le N,\ |t|\le N^{10}).
\]
At $t=0$ we can take $N=\lfloor y\rfloor$. The resulting bound on $M(y)$ makes $\sum\mu(d)/d$ convergent; its value is $1/\zeta(1)=0$, interpreted through the removable zero of the reciprocal. Partial summation of the tail gives
\[
 R_N\ll_{\sigma,\epsilon}N^{\sigma-1+\epsilon}.
\]
Choosing $\sigma$ arbitrarily close to $\Theta$ in \eqref{eq:A7} yields $B_N\ll_\epsilon N^{2\Theta-1+\epsilon}$. For $\Theta=1$, the same bound follows by absolute values. For the lower estimate, use successively fixed zeros whose real parts approach $\Theta$ in \eqref{eq:A8}; the baseline there covers $\Theta=1/2$. This proves \eqref{eq:A6} with the stated uniformity.

It remains to give the finite optimization. Let $P$ be the least common multiple of the integers $db_\chi$, for $d\le2N$ and $\chi\in\mathcal X$. The sequence $w_{\chi,a}(j)$ is periodic for $j\ge1$, while $w_{\chi,a}(0)=0$ is kept separately. Replace $h$ by its representative in $\{1,\ldots,P\}$; the numerator is unchanged and the denominator decreases. For a fixed residue $r$ in $J-1=kP+r$, the normalized sum is a ratio of two affine functions of $k$. Its supremum occurs at the first admissible $J\le2P$ or at the limiting period mean. Hence $E(a)$ is the maximum of finitely many quadratic forms with algebraic coefficients.

The unit-jump identity \eqref{eq:A9} bounds every tail coordinate in the sublevel set $E(a)\le E(a^0)$. That set is compact in the real affine space, so a real minimum is attained. At finite precision it contains finitely many lattice points. The character values are algebraic, so their objective values can be compared exactly. Enumerating these candidates determines a minimum.
\end{proof}

\begin{corollary}[A common table for finitely many abelian fields]\label{cor:3.4}
Let $K/\mathbb Q$ be a fixed finite abelian extension, and let $\mathcal X$ consist of the primitive characters associated with its character group. Then $\Theta_{\mathcal X}$ in \eqref{eq:A6} is the supremum of the real parts of the nontrivial zeros of $\zeta_K$. For finitely many such fields, the optimum for one common table agrees, up to a factor $N^{o(1)}$, with the largest of their separate optima.
\end{corollary}
\begin{proof}
The abelian factorization $\zeta_K(s)=\prod_{\chi\in\mathcal X}L(s,\chi)$ follows by matching Euler factors \cite[Theorem~19.15]{Sutherland2021}. All factors are holomorphic in the open critical strip, so its zero set is their union, with multiplicity. Apply \eqref{eq:A6} to the union of the finitely many fixed character families.
\end{proof}

\section{Changed coefficients and shared-index transmission}
\label{sec:4}
\subsection*{Bilinear rank of the changed table}
The first term in \eqref{eq:A1} is evaluated for each input. After changing $a^0$ to $a$, its changed part, with two independent inputs $f,g$, is
\begin{equation}
 H_X(f,g)=\sum_{dj\le X}f(d)(a_j-a_j^0)g(j).
 \tag{B1}\label{eq:B1}
\end{equation}
Here $g$ multiplies the table coefficients, and $g=1$ gives the original call. Fix $X\ge2N(2N+1)$. For $N\le k\le2N$, the interval $(X/(k+1),X/k]$ has length at least one, so choose an integer $d_k$ with $\lfloor X/d_k\rfloor=k$. Starting from zero input $f$, add $x_j$ at $d_j$ and subtract it at $d_{j-1}$ for each tail coordinate. The resulting value of \eqref{eq:B1} is $\sum_j(a_j-a_j^0)x_jg(j)$. Conversely, the linear forms $x_j=\sum_{d\le X/j}f(d)$ give this diagonal expression for every input. Therefore
\begin{equation}
 s(a):=\#\{j\in T_N:a_j\ne a_j^0\}=\operatorname{rank}H_X.
 \tag{B2}\label{eq:B2}
\end{equation}
The bilinear rank is the least number of products of a linear form in $f$ and a linear form in $g$ needed to represent $H_X$. Equivalently, it is the smallest common index dimension after separate linear maps on the two inputs. When $g$ is fixed, the output is one linear functional of $f$.

\begin{theorem}[Precision and changed-coordinate budgets]\label{thm:4.1}
Let $B_{\mathrm{sh}}$ be an integer with $0\le B_{\mathrm{sh}}\le N$, and let $E_{N,Q,B_{\mathrm{sh}}}$ be the infimum in \eqref{eq:A5} with the additional constraint $s(a)\le B_{\mathrm{sh}}$. For finite or infinite precision,
\begin{equation}
 E_{N,Q,B_{\mathrm{sh}}}
 =N^{o(1)}\max\left\{\frac NQ,\frac{N}{B_{\mathrm{sh}}+1},
                  N^{2\Theta_{\mathcal X}-1}\right\},
 \tag{B3}\label{eq:B3}
\end{equation}
with the subpolynomial comparison uniform in both resources.
\end{theorem}
\begin{proof}
Put $D=C_0(B_{\mathrm{sh}}+1)$ for a sufficiently large absolute integer $C_0$. First suppose $2D\le N/4$. There are $\gg D$ odd squarefree integers in $(D,2D]$: excluding the multiples of odd squares uses $\sum_{\substack{\ell\ge3\\ \ell\ \mathrm{odd}}}\ell^{-2}<1$, with $O(\sqrt D)$ endpoint error. Distinct odd $d$ give distinct $j(d)$, and
\[
 \mu(j(d))=0,\qquad |a_{j(d)}^0|=j(d)/(2d).
\]
The choice of $C_0$ ensures that $\gg D$ of these positions remain unchanged after at most $B_{\mathrm{sh}}$ changes. Equation \eqref{eq:A9} then gives $E_{N,Q,B_{\mathrm{sh}}}\gg N/D$. If $2D>N/4$, the baseline $1/L_N$ in \eqref{eq:A8} suffices for the same subpolynomial comparison. The other lower bounds also follow from \eqref{eq:A8}.

For the upper bound, round $a^*$ as in Theorem~\ref{thm:3.3}, at a coarser dyadic precision $Q'\le Q$. The expected number of changed coordinates away from $j_0$ is at most
\[
 Q'\sum_{j\ne j_0}\left|\frac{a_j^*-a_j^0}{j}\right|
 \le Q'(1+\log N).
\]
Indeed, the probability that adjacent-integer rounding gives a nonzero integer is at most the absolute value being rounded. If $B_{\mathrm{sh}}\ge16(1+\log N)$, choose the largest power of two at most
\[
 \min\left(Q,\frac{B_{\mathrm{sh}}}{8(1+\log N)}\right).
\]
Markov's inequality applied to the change count and to the nonnegative test sum in the proof of \eqref{eq:A17} gives a common realization in which each is at most three times its expectation. Including $j_0$ leaves at most $B_{\mathrm{sh}}$ changes. Since $Q'$ divides finite $Q$, the rounded table is admissible at precision $Q$, and its energy is
\[
 \ll L_N^C(B_N+N/Q')
 \ll L_N^{C+1}\left(B_N+N/Q+N/(B_{\mathrm{sh}}+1)\right).
\]

For smaller budgets use $a^0$. Estimate \eqref{eq:A18} holds for every $J\ge h$, so the square root of the normalized increment energy of each transfer $je_j-j_0e_{j_0}$ is $O(\sqrt N)$. The sum of absolute shift coordinates of $a^0-a^*$ is $O(L_N)$. Hence $E(a^0)\ll L_N^C(B_N+N)$, which gives the required bound in this budget range.
\end{proof}

\subsection*{Rank under norm and divisible errors}
At the two output sites in \eqref{eq:B2}, store the nonzero diagonal coefficients and normalize the transmitted matrix to $I_s$. We impose a Frobenius-norm error together with divisibility by a power of two. This is the two-error model of \cite[Section~1]{ATG2026}; the following estimate has an elementary determinant proof.

\begin{lemma}[An integer-minor rank bound]\label{lem:4.2}
Let $s,q\ge1$ and $b_{\mathrm{den}}\ge0$ be integers. Suppose a real matrix $A$ satisfies $2^{b_{\mathrm{den}}}A\in M_s(\mathbb Z)$ and, for an integer matrix $Z$,
\[
 C=A-2^qZ,\qquad \|C-I_s\|_F\le\eta\sqrt s,
 \qquad 0\le\eta<1.
\]
If $k=\operatorname{rank}C$, then
\begin{equation}
 k\ge(1-\eta^2)s,\qquad
 \operatorname{rank}A\ge k-
 \frac{k}{q+b_{\mathrm{den}}}
 \left[b_{\mathrm{den}}+
       \log_2\left((1+\eta)\sqrt{s/k}\right)\right].
 \tag{B4}\label{eq:B4}
\end{equation}
\end{lemma}
\begin{proof}
On $\ker C$, the operator $I_s-C$ is the identity. Its squared Frobenius norm is therefore at least $s-k$, giving the first bound. Put $r=\operatorname{rank}A$; it suffices to consider $r<k$. Expand a nonzero $k$th-order minor of
\[
 2^{b_{\mathrm{den}}}C
 =2^{b_{\mathrm{den}}}A-2^{b_{\mathrm{den}}+q}Z
\]
column by column. A term using more than $r$ columns from the first matrix vanishes. The minor is consequently a nonzero integer divisible by $2^{(b_{\mathrm{den}}+q)(k-r)}$. Hadamard's inequality and the arithmetic--geometric mean inequality bound its absolute value by
\[
 \left[2^{b_{\mathrm{den}}}(1+\eta)\sqrt{s/k}\right]^k.
\]
Comparing the lower and upper bounds and taking logarithms proves \eqref{eq:B4}.
\end{proof}

\begin{corollary}[Approximate transmission and fixed trees]\label{cor:4.3}
In the transmission requirement associated with \eqref{eq:B2}, replace the exact matrix $I_{s(a)}$ by the existence of a matrix $A$ of rank at most $B_{\mathrm{sh}}$ satisfying Lemma~\ref{lem:4.2}. For $s(a)=0$, the empty transmission is admissible. Along any sequence with
\[
 \eta\longrightarrow0,\qquad b_{\mathrm{den}}/q\longrightarrow0,
\]
the optimized residual energy still satisfies \eqref{eq:B3}.

For the tensor version, fix a finite tree with positive edge lengths $\ell_e$ and a set of at least two output vertices. Let $D$ be the total length of their minimal connecting subtree. Each output index has dimension $s\ge1$, and the target is the copy tensor
\[
 \Delta_s=\sum_{i=1}^s\bigotimes_{v\text{ an output vertex}}e_i.
\]
A tensor network assigns a positive integer dimension $r_e$ to each edge and an arbitrary real tensor to each vertex, with one additional output index at every output vertex. Its contraction $\mathcal A$ is admissible if there is an integer tensor $\mathcal Z$ such that
\[
 2^{b_{\mathrm{den}}}\mathcal A\text{ is entrywise integral},\qquad
 \|\mathcal A-2^q\mathcal Z-\Delta_s\|_F\le\eta\sqrt s.
\]
In the same limiting regime, uniformly in $s$,
\begin{equation}
 \inf\sum_e\ell_e\log_2 r_e=D\log_2s+o(1).
 \tag{B5}\label{eq:B5}
\end{equation}
The infimum is over the edge dimensions and vertex tensors satisfying these conditions; the tree, its lengths and its output vertices remain fixed.
\end{corollary}
\begin{proof}
Equation \eqref{eq:B4} gives $\operatorname{rank}A\ge(1-o(1))s$ uniformly in $s$, while exact transmission by $I_s$ is admissible. The approximate-budget optimum is therefore between the exact-budget optima for $B_{\mathrm{sh}}$ and $\min\{N,\lfloor B_{\mathrm{sh}}/(1-o(1))\rfloor\}$. Their estimates in \eqref{eq:B3} agree up to the stated factors.

Cut an edge in the minimal connecting subtree and flatten the output tensor into a matrix, grouping the outputs on each side. Restrict each side to coordinates in which all its output indices are equal. The target becomes $I_s$; integrality, divisibility and the Frobenius error bound pass to this submatrix. Its rank is at most the cut dimension $r_e$, so \eqref{eq:B4} gives $r_e\ge(1-o(1))s$. Summing the logarithms over these edges gives
\[
 \sum_e\ell_e\log_2r_e\ge D\log_2s+D\log_2(1-o(1))
 =D\log_2s+o(1).
\]
For the reverse bound, use one dimension-$s$ index throughout the connecting subtree, copy it at each vertex, and give all remaining edges dimension one. This realizes $\Delta_s$ exactly and has weighted logarithmic dimension $D\log_2s$.
\end{proof}
Several independent inputs can read the same index by replacing $g(j)$ in \eqref{eq:B1} with $\prod_i g_i(j)$. The approximation above concerns transmission of that index; the residual and its interval energy are evaluated from the chosen table by \eqref{eq:A1} and \eqref{eq:A5}.

\subsection*{Program description length}
For finite $Q$, the finite optimization can be executed by a program whose inputs are $N,Q,B_{\mathrm{sh}}$. Under a fixed coding convention and a canonical rule for breaking ties, one minimizing table consequently has conditional Kolmogorov complexity $O_{\mathcal X}(1)$. The dimension required to apply its changed part to independent inputs is given by \eqref{eq:B2}. These are two specified measurements: the description length of the table-producing program and the dimension of the input-dependent bilinear transmission.

\section{Tail-interval optimization and detection of separated zeros}
\label{sec:5}
\subsection*{The reciprocal moment on the first tail interval}
For the trivial character, write $w=w_{1,a}$ and $R(x)=\sum_{n\le x}\mu(n)/n$. Restrict observations to intervals with both endpoints in $[N,2N]$, and set
\begin{equation}
 \mathcal L_N(a)=\max_{1\le h\le N}\frac1{Nh}
       \sum_{j=N}^{2N-h}|\Delta_hw(j)|^2,
 \qquad \mathcal L_{N,Q}=\inf_{a\in\mathcal O_{N,Q}}\mathcal L_N(a).
 \tag{H1}\label{eq:H1}
\end{equation}
Equation \eqref{eq:A5}, with $J=2N$, gives $\mathcal L_N(a)\le2E(a)$.

\begin{theorem}[First-tail energy and reciprocal-moment compensation]\label{thm:5.1}
With $L_N=\log(2N)$,
\begin{equation}
 \begin{aligned}
 \mathcal L_{N,\infty}&\asymp N|R(2N)|^2/L_N^2,\\
 \mathcal L_{N,\infty}+N/Q&\ll\mathcal L_{N,Q}
   \ll\mathcal L_{N,\infty}+(N/Q)\log(2N/Q)
       &&(Q\le N),\\
 \mathcal L_{N,\infty}&\le\mathcal L_{N,Q}
   \ll\mathcal L_{N,\infty}+(N/Q)^2
       &&(Q>N).
 \end{aligned}
 \tag{H2}\label{eq:H2}
\end{equation}
The finite-precision lines use dyadic $Q$. At every precision, including infinity,
\begin{equation}
 E_{N,Q}\gg1+N/Q+\mathcal L_{N,\infty}.
 \tag{H3}\label{eq:H3}
\end{equation}
\end{theorem}
\begin{proof}
\emph{Real shifts.} By \eqref{eq:A9}, $w(N)=0$, and partial summation gives
\begin{equation}
 R(2N)=\sum_{j=N+1}^{2N}\frac{w(j)-w(j-1)}j
 =\frac{w(2N)}{2N}+\sum_{j=N+1}^{2N-1}\frac{w(j)}{j(j+1)}.
 \tag{H4}\label{eq:H4}
\end{equation}
Conversely, any real values $w(N),\ldots,w(2N)$ with $w(N)=0$ satisfying \eqref{eq:H4} give an admissible real table by $a_j=\mu(j)-w(j)+w(j-1)$ on the tail.

If $I\subset[N,2N]\cap\mathbb Z$ is a consecutive set of $m$ integers, then
\[
 \sum_{i,j\in I}|w(i)-w(j)|^2
 \le2N\mathcal L_N(a)\sum_{h<m}h
 \le Nm^2\mathcal L_N(a).
\]
Split $I$ into two consecutive parts differing in size by at most one. The mean on either part differs from the mean on $I$ by $O(\sqrt{N\mathcal L_N(a)})$. Iterating down to a point and using $w(N)=0$ gives
\[
 \max_{N\le j\le2N}|w(j)|\ll L_N\sqrt{N\mathcal L_N(a)}.
\]
Substitution into \eqref{eq:H4} proves the first-line lower bound.

For the upper bound, prescribe
\[
 w(j)-w(j-1)=\frac{c}{2N-j+1},\qquad
 c=R(2N)\left(\sum_{j\in T_N}\frac1{j(2N-j+1)}\right)^{-1}.
\]
Then $|c|\ll N|R(2N)|/L_N$. The squared differences of length $h$ have sum at most
\[
 |c|^2\sum_{b\ge0}\left(\sum_{r=b+1}^{b+h}\frac1r\right)^2
 \ll |c|^2\left[\log^2(2h)+\int_0^\infty\log^2(1+h/x)\,dx\right]
 \ll |c|^2h.
\]
This gives the matching upper bound after division by $Nh$.

\emph{Precision lower bounds.} Put $t_j=(\mu(j)-a_j^0)/j$. If $j=2^rm$ with $m$ odd, then
\begin{equation}
 t_j=\begin{cases}
       \mu(m)/m,&r=0,\\
       \mu(m)/(2m),&r\ge1.
      \end{cases}
 \tag{H5}\label{eq:H5}
\end{equation}
Only the first two members of $m,2m,4m,\ldots$ can contribute squarefree terms to \eqref{eq:A3}. Equation \eqref{eq:A4} therefore gives
\[
 |r_a(j)|\ge j\operatorname{dist}(t_j,Q^{-1}\mathbb Z).
\]
For $4\le Q\le N$, take odd squarefree $3Q/4\le m\le Q$. Their tail coordinates are distinct and $Q|t_j|\in[1/2,2/3]$. There are $\gg Q$ such $m$, by
\[
 \sum_{\substack{n\le x\\2\nmid n}}\mu(n)^2
 =\frac4{\pi^2}x+O(\sqrt x),
\]
which follows by summing $\mu(n)^2=\sum_{d^2\mid n}\mu(d)$. For the bounded dyadic values not covered by the asymptotic estimate, take a prime $Q/2<p<Q$; then $Q/(2p)$ is not an integer. For $Q=1,2$, take respectively $m=1,3$. The length-one energy is consequently $\gg N/Q$.

Also $r_a=(\mu-a)*\mathbf1$, so $r_a(j)=\mu(j)$ for odd $2N<j\le3N$: the only possible extra quotient is two. There are $\gg N$ odd squarefree integers in this range for large $N$. The finitely many smaller $N$ are covered by a prime in $(2N,4N)$. Using $J=4N,h=1$ gives an absolute positive lower bound. Together with $\mathcal L_N(a)\le2E(a)$, this proves \eqref{eq:H3}.

\emph{Precision upper bounds.} For the real profile just constructed, its shifts are
\[
 z_j^*=t_j-\frac{c}{j(2N-j+1)},\qquad \sum_{j\in T_N}z_j^*=0.
\]
Set $Z_i=\sum_{N<j\le i}z_j^*$ and, for one common $u\in[0,1)$, put
\[
 z_j=Q^{-1}\bigl(\lfloor QZ_j+u\rfloor-\lfloor QZ_{j-1}+u\rfloor\bigr).
\]
The lattice and zero-sum conditions are preserved. If $b_j=z_j-z_j^*$, every consecutive partial sum has absolute value at most $1/Q$. Partial summation therefore gives $|\sum_{j\in I}jb_j|\le3N/Q$ for each tail interval $I$. This adds at most $O((N/Q)^2)$ to the energy, up to a fixed multiplicative constant.

For $Q\le N$, integrate in $u$. Each $z_j$ takes the two neighboring lattice values with mean $z_j^*$, so
\[
 \int_0^1|b_j|\,du\le2\min(|z_j^*|,1/Q).
\]
The divisor identity $\sum_{d\le x}\mu(d)\lfloor x/d\rfloor=1$ implies $|R(x)|\le1+1/x$. Using \eqref{eq:H5} and the definition of $c$ gives
\[
 \sum_{j\in T_N}\min(|z_j^*|,1/Q)
 \ll1+\sum_{m\le2N}\min(1/m,1/Q)
 \ll\log(2N/Q).
\]
Choose $u$ with $\sum_j|b_j|\ll\log(2N/Q)$. At each length $h$,
\[
 \sum_{i=N}^{2N-h}\left|\sum_{i<j\le i+h}jb_j\right|^2
 \le(3N/Q)h\sum_{j\in T_N}j|b_j|.
\]
After division by $Nh$, this contributes $O((N/Q)\log(2N/Q))$. Combining with the real-profile bound proves \eqref{eq:H2}.
\end{proof}

\subsection*{Multiplicative increments in one height band}
Fix $\chi\in\mathcal X$ and write $w=w_{\chi,a}$. For $T\ge1$, put $\lambda=1+1/(16T)$. Let $J$ range over $\{1,2,4,\ldots\}$, and set $H_J=\lceil J/(8T)\rceil$. Define
\begin{equation}
 \begin{aligned}
 F_T&=\sup_{J\ge N/4}\frac{T}{J^2}
                 \int_J^{2J}|w(\lambda x)-w(x)|^2\,dx,\\
 G_T&=\sup_{J\ge N/4}\frac1{JH_J^2}
                 \sum_{h=1}^{H_J}\sum_{j=0}^{4J-1}|\Delta_hw(j)|^2.
 \end{aligned}
 \tag{H6}\label{eq:H6}
\end{equation}

\begin{theorem}[Detection of separated zeros in a height band]\label{thm:5.2}
Let $0<\delta<1/2$, and let $\mathcal Z$ be a set of zeros $\rho=\beta+i\gamma$ of $L(s,\chi)$ satisfying
\[
 1/2+\delta\le\beta<1,\qquad T\le|\gamma|\le2T,
\]
with imaginary parts of distinct members separated by at least one. Then
\begin{equation}
 \sum_{\rho\in\mathcal Z}N^{2\beta-1}
 \ll\frac{T}{\delta^2}F_T,\qquad F_T\ll G_T\ll E(a).
 \tag{H7}\label{eq:H7}
\end{equation}
Zeros in this sum are counted as distinct points.
\end{theorem}
\begin{proof}
Summing \eqref{eq:A5} over $h\le H_J$ gives $G_T\ll E(a)$. If $J<T$, the interval from $x$ to $\lambda x$, for $x\in[J,2J)$, crosses at most one integer. Within each unit interval the crossing set has length at most $J/(8T)$. Since $H_J=1$, the length-one term gives $F_T\ll G_T$ in this range.

For $J\ge T$, put $i=\lfloor x\rfloor$, $k=\lfloor\lambda x\rfloor$ and $H=H_J$. Then $i\le k\le i+H$. Averaging the triangle inequality through $w(i+b)$, $0\le b\le H$, gives
\[
 (H+1)|w(k)-w(i)|^2
 \le2\sum_{b=0}^H|\Delta_bw(i)|^2
       +2\sum_{\ell=-H}^H|w(k+\ell)-w(k)|^2.
\]
Each inverse image of an integer $i$ or $k$ has length at most one; also $k-H\ge0$ and $k+H<4J$. Reversing the negative differences and integrating bounds the right side by $O(JH^2G_T)$. Divide by $H+1$ and multiply by $T/J^2$; since $H\ll J/T$, this proves $F_T\ll G_T$.

Set $X=N/\lambda$ and $g(x)=w(\lambda x)-w(x)$. Then $g(x)=0$ for $x<X$. Fix $1/2<\sigma<1$. By \eqref{eq:A11},
\[
 \mathcal B(s):=X^{s-\sigma}\int_X^\infty g(x)x^{-s-1}\,dx
 =X^{s-\sigma}\frac{(\lambda^s-1)(1-L(s,\chi)A_\chi(s))}{s}.
\]
For $a'\ge\sigma$, Mellin Plancherel and $x\ge X$ give
\begin{equation}
 \int_{\mathbb R}|\mathcal B(a'+it)|^2\,dt
 \le2\pi\int_X^\infty|g(x)|^2x^{-2\sigma-1}\,dx
 \ll\frac{F_TX^{1-2\sigma}}{T(2\sigma-1)}.
 \tag{H8}\label{eq:H8}
\end{equation}
For the last bound, cover $[X,\infty)$ by the dyadic blocks meeting it and sum \eqref{eq:H6}.

For zeros with $\eta\le\beta-1/2<2\eta$, choose $\sigma=1/2+\eta/2$. The disks of radius $\eta/4$ about these zeros are disjoint and lie in a real-part strip of width $O(\eta)$ to the right of $\sigma$. The area mean-value inequality for $|\mathcal B|^2$ and \eqref{eq:H8} imply
\[
 \sum_{\eta\le\beta-1/2<2\eta}|\mathcal B(\rho)|^2
 \ll\frac{F_TX^{1-2\sigma}}{T\eta^2}.
\]
Since $1/17\le|\gamma|\log\lambda\le1/8$,
\[
 |\mathcal B(\rho)|\gg X^{\beta-\sigma}/T.
\]
Consequently the zeros in this strip contribute at most $O(TF_T/\eta^2)$ to $\sum N^{2\beta-1}$; replacing $X$ by $N$ changes only an absolute factor. Summing over $\eta=\delta,2\delta,4\delta,\ldots$ proves \eqref{eq:H7}.
\end{proof}

\begin{corollary}[Residual energy under dilation by two]\label{cor:5.3}
With $J$ ranging over the same dyadic set, define
\[
 F_*(a)=\max_{\chi\in\mathcal X}\sup_{J\ge N/4}\frac1{J^2}
       \int_J^{2J}|w_{\chi,a}(2x)-w_{\chi,a}(x)|^2\,dx.
\]
Then $F_*(a)\ll E(a)$. For each fixed zero $\rho$ of a member of $\mathcal X$ with $\Re\rho>1/2$,
\[
 F_*(a)\gg_\rho N^{2\Re\rho-1}.
\]
\end{corollary}
\begin{proof}
In the increment comparison above, take $H=2J$ and permit starting points below $6J$. Equation \eqref{eq:A5} gives the upper bound. For the lower bound, take the difference of the two Mellin expressions in \eqref{eq:A11} and evaluate at $\rho$. Its numerator has absolute value at least $|2^\rho-1|\ge\sqrt2-1$. The difference vanishes below $N/2$; dyadic Cauchy--Schwarz with the defining bound for $F_*$ gives the result.
\end{proof}

\subsection*{Joint-character observations through three times the prefix length}
Extending the observation range to $3N$ exposes increments of the M\"obius sums that are fixed by the exact prefix. For a finite integer interval $I$ with at least two points and a complex sequence $v$, put
\[
 [v]_I^2=\max_{1\le h<|I|}\frac1{Nh}
            \sum_{j,j+h\in I}|\Delta_hv(j)|^2,
 \qquad M_\chi(j)=\sum_{n\le j}\mu(n)\chi(n).
\]
Here $|I|$ is the number of integer points, and the normalization retains the fixed prefix length $N$. Set
\[
 I=[0,3N]\cap\mathbb Z,\qquad K=[2N,3N]\cap\mathbb Z,
\]
and define the weight
\[
 f_j=\begin{cases}
      1/j,&1\le j\le2N,\\
      (3N-j)/(2N^2),&2N\le j\le3N.
     \end{cases}
\]
Thus $f$ is continued linearly from $f_{2N}=1/(2N)$ to $f_{3N}=0$. Put
\[
 D_N=\max_{\chi\in\mathcal X}[M_\chi]_K^2,
 \qquad R_f=\sum_{j=1}^{3N}\mu(j)f_j.
\]

\begin{theorem}[Residual energy through three times the prefix length]\label{thm:5.4}
For every allowed precision $Q\ge N$, including infinity,
\begin{equation}
 \inf_{a\in\mathcal O_{N,Q}}\max_{\chi\in\mathcal X}[w_{\chi,a}]_I^2
 \asymp_{\mathcal X}D_N+N|R_f|^2.
 \tag{H9}\label{eq:H9}
\end{equation}
\end{theorem}
\begin{proof}
Define
\[
 B_\chi(j)=\sum_{n\le j}(\mu(n)-a_n)\chi(n),\qquad
 (Sv)(j)=v(\lfloor j/2\rfloor).
\]
On $I$, the identity $r_a=(\mu-a)*\mathbf1$ gives
\[
 w_{\chi,a}=(\operatorname{Id}+\chi(2)S)B_\chi.
\]
Indeed, a nonzero term of $\mu-a$ has index greater than $N$, so only quotients one and two can occur through $3N$. On sequences vanishing through $N$, $S^2=0$. Splitting the starting points by parity shows $[Sv]_I\ll[v]_I$: for even $h$ the differences have length $h/2$ and occur at most twice; for odd $h$ the two parities give lengths $(h-1)/2$ and $(h+1)/2$. Applying $\operatorname{Id}-\chi(2)S$ therefore gives
\[
 [w_{\chi,a}]_I\asymp[B_\chi]_I.
\]
On $K$, the difference $B_\chi-M_\chi$ is constant, so the energy controls $D_N$.

The reciprocal-moment condition and summation by parts give
\[
 R_f=\sum_{j=N+1}^{3N-1}B_1(j)(f_j-f_{j+1}).
\]
The all-pairs estimate used after \eqref{eq:H4}, now on $I$, together with the first $N+1$ zero values, yields
\[
 \sum_{j\in I}|B_\chi(j)|^2\ll N^2[B_\chi]_I^2.
\]
Since $\sum_{j=N+1}^{3N-1}|f_j-f_{j+1}|^2\ll N^{-3}$, Cauchy--Schwarz gives $N|R_f|^2\ll[B_1]_I^2$. This proves the lower bound.

For the upper bound, first note $D_N\gg1$. The trivial character and $h=1$ count squarefree integers in $(2N,3N]$. The nonsquarefree integers in this interval number at most
\[
 N\sum_{d\ge2}d^{-2}+\sqrt{3N},
\]
which is at most $(1-c)N$ for an absolute $c>0$ when $N\ge25$. For $3\le N<25$, direct checking gives a prime in $(2N,3N]$; reducing the absolute constant covers these cases.

On $K$, subtract the mean and write
\[
 b_\chi(j)=M_\chi(j)-\frac1{|K|}\sum_{t\in K}M_\chi(t).
\]
The all-pairs identity gives $\sum_K|b_\chi|^2\ll N^2D_N$. Extend this vector of character values by
\[
 V_\chi(j)=\begin{cases}
  0,&0\le j\le N,\\
  (j-N)b_\chi(4N-j)/N,&N\le j\le2N,\\
  b_\chi(j),&2N\le j\le3N.
 \end{cases}
\]
Then $[V_\chi]_I^2\ll D_N$. To check differences crossing $2N$ with $h\le N$, use
\[
 \sum_{r=0}^h|b_\chi(2N+r)-b_\chi(2N+h-r)|^2
 \le\frac4{h+1}\sum_{r,t=0}^h|b_\chi(2N+r)-b_\chi(2N+t)|^2
 \ll NhD_N.
\]
Within a reflected block the differences are those of $b_\chi$, together with a term from the linear factor. The latter, and the differences crossing $N$, have squared sum at most a constant times $(h/N)^2\sum_K|b_\chi|^2$. For $h>N$, the full squared sum $\sum_I|V_\chi|^2\ll N^2D_N$ suffices.

We next realize all components by one real table. Let $P$ be a common period of the characters, and first assume $N\ge P$. Regard the vectors $(\chi(r))_{\chi\in\mathcal X}$ as vectors over the real field, and let $W$ be their real span. Every $V(j)$ belongs to $W$, since it is a real linear combination of character vectors. Its one-step increments are bounded: $|b_\chi|\le N$ and the increments of $b_\chi$ have absolute value at most one.

Partition $T_N$ into consecutive blocks of lengths at least $P$ and less than $2P$. In each block $(\ell,r]$, choose coefficients satisfying
\[
 \sum_{\ell<j\le r}(\mu(j)-a_j)(\chi(j))_{\chi\in\mathcal X}
       =V(r)-V(\ell).
\]
The block contains representatives of a fixed real basis of $W$. Solve at those positions and set the remaining coefficients $\mu(j)-a_j$ to zero. The fixed basis and the bounded endpoint increment give $|a_j|\ll_{\mathcal X}1$. Thus $B=V$ at every block endpoint and throughout $K$, while the discrepancy inside a block is $O_{\mathcal X}(1)$. Its energy is $O_{\mathcal X}(1)$ and is absorbed by $D_N\gg1$.

It remains to enforce the reciprocal moment. Define
\[
 \phi(j)=\frac{(j-N)(2N-j)}{N^2}\quad(N\le j\le2N),
 \qquad \phi(j)=0\quad\text{otherwise}.
\]
Replace $a_j$ by $a_j-c(\phi(j)-\phi(j-1))$. The reciprocal moment changes by $-cK_\phi$, where
\[
 K_\phi=\sum_j\phi(j)(f_j-f_{j+1})\asymp1/N.
\]
Before correction, summation by parts gives
\[
 \sum_j a_j/j=R_f-\sum_{j=N+1}^{3N-1}B_1(j)(f_j-f_{j+1}).
\]
The bound on $B$ therefore permits a choice
\[
 |c|\ll_{\mathcal X}N|R_f|+\sqrt{ND_N}
\]
that makes the moment zero. Each increment of the added $B_\chi$ has size $O(|c|/N)$, so the added energy is $O(c^2/N)$. The resulting table lies in $\mathcal O_{N,\infty}$ and has energy $\ll_{\mathcal X}D_N+N|R_f|^2$.

Finally, for finite $Q\ge N$, round the cumulative sums of its shifts $z_j=(a_j-a_j^0)/j$ separately within each residue class modulo $P$. For each class choose its final rounded sum to be either the lower or upper neighboring multiple of $1/Q$, with total zero over the classes. Such choices exist: after rounding all endpoints down, the missing number of lattice units is an integer no larger than the number of endpoints with a nonzero fractional part. Round the intermediate partial sums with error at most $1/Q$. Every consecutive partial discrepancy within a class is then at most $2/Q$.

The character is constant on each class. Partial summation bounds the resulting change of every $B_\chi(j)$ by $O_{\mathcal X}(N/Q)$, uniformly in $j\in I$. Its energy is $O_{\mathcal X}((N/Q)^2)$, again absorbed by $D_N$. The finitely many $N<P$ are covered by $a^0$ after increasing the family-dependent constant. This proves the upper bound in \eqref{eq:H9}.
\end{proof}

\begin{corollary}[Geometric-scale recovery of the zero supremum]\label{cor:5.5}
Let $N_\ell=\lfloor(4/3)^\ell\rfloor$. Then
\begin{equation}
 \limsup_{\ell\to\infty}\frac{\log D_{N_\ell}}{\log N_\ell}
       =2\Theta_{\mathcal X}-1.
 \tag{H10}\label{eq:H10}
\end{equation}
The left side of \eqref{eq:H9}, evaluated along these scales with any allowed $Q\ge N$, has the same logarithmic limsup.
\end{corollary}
\begin{proof}
The objective on the left of \eqref{eq:H9} is at most $3E_{N,Q}$, by taking $J=3N$ in \eqref{eq:A5}. Equation \eqref{eq:A6} gives the upper bound. The dyadic mean argument following \eqref{eq:H4} gives
\[
 |M_\chi(y)-M_\chi(x)|\ll\sqrt{ND_N}\log(2N)
 \qquad(x,y\in[2N,3N]\cap\mathbb Z).
\]
Let the limsup on the left of \eqref{eq:H10} be $\nu$. Since $D_N\gg1$, $\nu\ge0$. For all sufficiently large $\ell$, $2N_{\ell+1}\le3N_\ell$, so these intervals overlap. Chaining their oscillation bounds and summing a geometric series yields
\[
 M_\chi(x)\ll_\epsilon x^{(1+\nu)/2+\epsilon}
\]
for every $\epsilon>0$, uniformly over the fixed character family. Thus $\sum_n\mu(n)\chi(n)n^{-s}$ is holomorphic for $\Re s>(1+\nu)/2$ and agrees there with $1/L(s,\chi)$ by continuation from absolute convergence. This excludes zeros in that half-plane and gives $2\Theta_{\mathcal X}-1\le\nu$. The lower bound in \eqref{eq:H9} and the preceding upper bound give the final assertion.
\end{proof}

\section{Recovery error from cumulative divisor sums}\label{sec:6}

Fix a complex sequence \(u\) with \(u(1)=1\). Its Dirichlet inverse is the unique sequence \(b\) satisfying
\[
 (u*b)(n)=\sum_{d\mid n}u(d)b(n/d)=\mathbf 1_{\{n=1\}}.
\]
Write
\[
 U(y)=\sum_{n\le y}u(n),\qquad B(y)=\sum_{n\le y}b(n),
\]
and set both sums to zero for \(y<1\). Fix a positive integer \(N\). For an unknown vector
\(x=(x_1,\ldots,x_N)\in\mathbb C^N\), the measured coordinates are
\[
 (T_{u,N}x)_j=Y_j
   =\sum_{d\le j}U(j/d)x_d
   =\sum_{n\le j}(u*x)(n),\qquad 1\le j\le N,
\]
where \(x\) is extended by zero beyond \(N\). The target is the scalar
\(S_N(x)=\sum_{d\le N}x_d\). The matrix of \(T_{u,N}\) is lower triangular with diagonal entries \(1\).

\subsection*{Exact minimax error}

\begin{theorem}[Minimax error for cumulative divisor-sum data]\label{thm:6.1}
Let \(w_1,\ldots,w_N>0\), let \(1\le q\le\infty\), and choose \(p\) so that
\(1/p+1/q=1\), with \(1/\infty=0\). Define
\[
 c_j(N)=\sum_{\lfloor N/n\rfloor=j}b(n)
       =B(N/j)-B(N/(j+1)).
\]
The observed vector is \(z=T_{u,N}x+e\), where
\[
 \mathcal E_{p,w}
   =\left\{e\in\mathbb C^N:
      \left\lVert(e_j/w_j)_{j=1}^N\right\rVert_p\le1\right\}
\]
is the allowed error set. Then
\begin{equation}
 \begin{aligned}
 S_N(x)&=\sum_{j=1}^N c_j(N)Y_j,\\
 \inf_{A:\mathbb C^N\to\mathbb C}\ 
 \sup_{\substack{x\in\mathbb C^N\\ e\in\mathcal E_{p,w}}}
   \left|A(T_{u,N}x+e)-S_N(x)\right|
   &=\left\lVert(w_jc_j(N))_{j=1}^N\right\rVert_q .
 \end{aligned}
 \tag{D1}\label{eq:D1}
\end{equation}
The infimum is over all estimators \(A\). For the error set
\(\{e:\lVert(e_j/w_j)_j\rVert_p\le r\}\), \(r\ge0\), the minimax error is
\(r\lVert(w_jc_j(N))_j\rVert_q\). Independent coordinate bounds
\(|e_j|\le w_j\) correspond to \(p=\infty\) and \(q=1\).
\end{theorem}

\begin{proof}
Sum \(b*(u*x)=x\) up to \(N\). This gives
\[
 S_N(x)=\sum_{n\le N}b(n)Y_{\lfloor N/n\rfloor},
\]
and grouping equal quotients proves the first identity. The linear estimator
\(A(z)=\sum_jc_j(N)z_j\) attains the upper bound by H\"older's inequality.

For the lower bound put \(\xi_j=w_jc_j(N)\). Choose \(v\in\mathbb C^N\) with
\(\lVert v\rVert_p\le1\) and \(\sum_j\xi_jv_j=\lVert\xi\rVert_q\).
For \(1<q<\infty\), choose the magnitude of \(v_j\) to be
\((|\xi_j|/\lVert\xi\rVert_q)^{q-1}\), with phase making \(\xi_jv_j\) nonnegative.
For \(q=1\), use magnitude \(1\) at every nonzero coordinate; for \(q=\infty\), use one coordinate maximizing \(|\xi_j|\).

Set \(e_j=w_jv_j\). Invertibility of \(T_{u,N}\) supplies inputs with exact data \(e\) and \(-e\). Adding respectively \(-e\) and \(e\) gives the same observed vector \(0\), while the targets are \(\lVert\xi\rVert_q\) and \(-\lVert\xi\rVert_q\). At least one error of any estimator is at least \(\lVert\xi\rVert_q\). Scaling proves the assertion for radius \(r\).
\end{proof}

For \(\alpha\ge0\), denote the error in \eqref{eq:D1} with \(w_j=j^\alpha\) by
\[
 C_{\alpha,q}(N)
   =\left\lVert(j^\alpha c_j(N))_{j=1}^N\right\rVert_q.
\]
Thus \(C_{\alpha,q}\) measures amplification of a specified weighted error ball into absolute error in a scalar output. The sequences and parameters are fixed when a growth exponent is taken, and constants may depend on these fixed data. For a positive quantity \(F(N)\), the statement \(F(N)=N^{\eta+o(1)}\) means \(\log F(N)/\log N\to\eta\). An upper bound \(F(N)\ll N^{\eta+o(1)}\) means that \(F(N)\ll_\varepsilon N^{\eta+\varepsilon}\) for every fixed \(\varepsilon>0\).

\subsection*{Quadratic variation over disjoint intervals}

\begin{definition}[Summatory exponent and vertical growth]\label{def:6.2}
Assume \(|b(n)|\ll_\varepsilon n^\varepsilon\) for every \(\varepsilon>0\). Define
\[
 \theta=\limsup_{y\to\infty}
        \frac{\log(1+|B(y)|)}{\log y},
 \qquad
 D(s)=\sum_{n\ge1}b(n)n^{-s}\quad(\Re s>1).
\]
Then \(0\le\theta\le1\), and partial summation continues \(D\) holomorphically to \(\Re s>\theta\). The vertical-growth hypothesis used below is that, for every
\(\theta<\sigma<2\) and every \(\varepsilon>0\),
\begin{equation}
 \sup_{\sigma\le v\le2}|D(v+it)|
   \ll_{\sigma,\varepsilon}(2+|t|)^\varepsilon
 \qquad(t\in\mathbb R).
 \tag{D2}\label{eq:D2}
\end{equation}
\end{definition}

For \(T\ge1\), define
\[
 V_2(b;T)=
 \sup_{\mathcal I}
 \left(\sum_{I\in\mathcal I}
       \left|\sum_{n\in I}b(n)\right|^2\right)^{1/2}.
\]
Here \(\mathcal I\) ranges over finite collections of pairwise disjoint sets of consecutive integers in \(\{1,\ldots,\lfloor T\rfloor\}\).
Equivalently, use cumulative differences on endpoint intervals with pairwise disjoint interiors.

\begin{theorem}[Quadratic variation from vertical growth]\label{thm:6.3}
Under Definition~\ref{def:6.2},
\begin{equation}
 V_2(b;T)\ll_\varepsilon T^{\theta+\varepsilon},
 \qquad
 \limsup_{T\to\infty}\frac{\log V_2(b;T)}{\log T}=\theta .
 \tag{D3}\label{eq:D3}
\end{equation}
\end{theorem}

\begin{proof}
For \(\theta=1\), sum the absolute values of the coefficients.
Suppose \(\theta<1\), and fix \(\theta<\sigma<1\).

First take pairwise disjoint intervals \((a_i,b_i]\subset(R,2R]\), with integer endpoints and lengths in \([L,2L)\), ordered from left to right.
Put \(H=R/L\) and
\[
 y_i(v)=a_i+\tfrac12+v(b_i-a_i),\qquad 0\le v\le1.
\]
Both the left endpoints and the right endpoints are separated by at least \(L\). Consequently,
\[
 |\log y_i(v)-\log y_k(v)|\gg |i-k|/H.
\]
For an interval \(\mathcal T\subset\mathbb R\) of length \(O(V)\) and
\(g\in L^2(\mathcal T)\),
\begin{equation}
 \sum_i\left|\int_{\mathcal T}g(t)y_i(v)^{it}\,dt\right|^2
 \ll \bigl(V+H\log(2H)\bigr)
       \int_{\mathcal T}|g(t)|^2\,dt.
 \tag{D4}\label{eq:D4}
\end{equation}
Indeed, the exponential Gram matrix has diagonal entries \(O(V)\) and off-diagonal entries of absolute value \(O(H/|i-k|)\). Its row-sum bound and operator duality prove \eqref{eq:D4}.

For sufficiently large \(R\), set \(T_0=R^5\). Truncated Perron inversion at a half-integer \(y\asymp R\), initially on \(\Re s=2\), has error at most
\[
 R^2\sum_{n\ge1}|b(n)|n^{-2}
 \min\!\left(1,\frac{1}{T_0|\log(y/n)|}\right)
 \ll R^{-2}.
\]
The half-integer endpoint stays a distance at least \(1/2\) from the nearest integer. On moving the contour to \(\Re s=\sigma\), the horizontal sides also contribute \(O(R^{-2})\), by \eqref{eq:D2} with a sufficiently small exponent. Therefore, with \(s=\sigma+it\),
\[
 \sum_{a_i<n\le b_i}b(n)
 =\frac1{2\pi}\int_{-T_0}^{T_0}
       D(s)\frac{y_i(1)^s-y_i(0)^s}{s}\,dt+O(R^{-2}).
\]

For \(|t|\le H\), write the quotient as
\[
 (b_i-a_i)\int_0^1y_i(v)^{s-1}\,dv.
\]
Cauchy--Schwarz in \(v\), followed by \eqref{eq:D4}, bounds the sum of squared low-height contributions by
\[
 \ll_\varepsilon
 L^2R^{2\sigma-2}H\log(2H)
       \int_{-H}^{H}|D(\sigma+it)|^2\,dt
 \ll_\varepsilon R^{2\sigma+\varepsilon}.
\]
For \(V<|t|\le\min(2V,T_0)\), with \(V\ge H\), treat the endpoints separately. Equation~\eqref{eq:D4} gives
\[
 \ll R^{2\sigma}\bigl(V+H\log(2H)\bigr)
       \int_{V<|t|\le2V}
       \left|\frac{D(\sigma+it)}{\sigma+it}\right|^2dt
 \ll_\varepsilon R^{2\sigma+\varepsilon}.
\]
Choose the exponent in \eqref{eq:D2} small enough for the final \(\varepsilon\).

Sum dyadic height ranges using the Euclidean triangle inequality in the vector of interval outputs, and then classify interval lengths dyadically.
For arbitrary disjoint intervals, cut them at the spatial blocks \(R=2^k\) while retaining the original interval identifier. Adding these block vectors reconstructs the original interval sums. Include \(n=1\), sum the spatial blocks, and choose \(\sigma\) arbitrarily close to \(\theta\).
All logarithmic losses are absorbed by \(T^\varepsilon\).
The lower exponent follows from \(V_2(b;T)\ge|B(T)|\).
\end{proof}

\begin{corollary}[Quadratic variation from a mean-square bound]\label{cor:6.4}
Let \(b\) be a complex sequence satisfying
\(|b(n)|\ll_\varepsilon n^\varepsilon\), and let
\(D(s)=\sum_{n\ge1}b(n)n^{-s}\) initially for \(\Re s>1\).
Suppose \(D\) extends holomorphically to \(\Re s>\theta_0\), where
\(0\le\theta_0<1\), and for every \(\theta_0<\sigma<2\) and \(\varepsilon>0\),
\[
 \sup_{\sigma\le v\le2}\int_{-V}^{V}|D(v+it)|^2\,dt
       \ll_{\sigma,\varepsilon}V^{1+\varepsilon}
       \qquad(V\ge2).
\]
Then \(V_2(b;T)\ll_\varepsilon T^{\theta_0+\varepsilon}\).
\end{corollary}

\begin{proof}
After \eqref{eq:D4}, the vertical estimates use only this mean-square bound.
Integrate it also over \(v\in[\sigma,2]\) and average over
\(R^5\le T_0\le2R^5\). Cauchy--Schwarz supplies one common height with
\[
 \int_\sigma^2
   \bigl(|D(v+iT_0)|+|D(v-iT_0)|\bigr)\,dv
       \ll_\varepsilon R^\varepsilon.
\]
The two horizontal sides of the Perron contour contribute \(O(R^{-2})\) after making the small exponent sufficiently small. The remaining interval, length, and spatial summations are as in Theorem~\ref{thm:6.3}.
\end{proof}

\subsection*{Weighted noise and recovery exponents}

\begin{theorem}[Weighted recovery exponents]\label{thm:6.5}
Assume Definition~\ref{def:6.2} and the dyadic mass bound
\begin{equation}
 \sum_{R<n\le2R}|b(n)|\ge R^{1-o(1)}
 \qquad(R\to\infty).
 \tag{D5}\label{eq:D5}
\end{equation}
Then \(\theta\ge1/2\). For fixed \(\alpha\ge0\) and \(1\le q\le\infty\), put
\(\nu=1/q\), and define
\[
 \begin{aligned}
 L(\theta,\alpha,\nu)
   &=\max\{\theta,\alpha,(\alpha+\nu)/2\},\\
 U(\theta,\alpha,\nu)
   &=\max\!\left\{\theta,\alpha,
       \frac{1+2(1-\theta)(\alpha+\nu-1)}{3-2\theta}\right\}.
 \end{aligned}
\]
Then
\begin{equation}
 L(\theta,\alpha,\nu)
 \le\limsup_{N\to\infty}\frac{\log C_{\alpha,q}(N)}{\log N}
 \le U(\theta,\alpha,\nu).
 \tag{D6}\label{eq:D6}
\end{equation}
For \(q\ge2\), both endpoints equal \(\max\{\theta,\alpha\}\).
For \(q=1\) and \(\alpha\le\theta-1/2\), both equal \(\theta\).
For \(\theta=1/2\), the two endpoints agree for every \(\alpha,q\).

If, in addition,
\begin{equation}
 \frac1T\int_1^T|B(y)-B(y/2)|\,dy
       \ge T^{\theta-o(1)},
 \tag{D7}\label{eq:D7}
\end{equation}
then the lower bound in \eqref{eq:D6} also holds with a limit inferior, and
\(V_2(b;T)=T^{\theta+o(1)}\).
\end{theorem}

\begin{proof}
Apply Cauchy--Schwarz to \eqref{eq:D5} and use singleton intervals in the definition of \(V_2\). This gives
\(V_2(b;2R)\ge R^{1/2-o(1)}\), so \eqref{eq:D3} implies \(\theta\ge1/2\).

Since \(c_N(N)=b(1)=1\), the recovery error is at least \(N^\alpha\).
For \(n\le\sqrt N/2\) and sufficiently large \(N\),
\[
 \frac Nn-\frac N{n+1}>1.
\]
Thus the fiber of \(n\mapsto\lfloor N/n\rfloor\) containing such an \(n\) is a singleton.
For \(\sqrt N/4<n\le\sqrt N/2\), use \eqref{eq:D5}, the comparison of
\(\ell^1\) and \(\ell^q\) norms on \(O(\sqrt N)\) coordinates, and
\(\lfloor N/n\rfloor\asymp\sqrt N\). This gives
\begin{equation}
 C_{\alpha,q}(N)\ge N^{(\alpha+\nu)/2-o(1)}
 \quad\text{for every sufficiently large }N.
 \tag{D8}\label{eq:D8}
\end{equation}
Also \(c_1(N)=B(N)-B(N/2)\). Adding these differences at
\(N,\lfloor N/2\rfloor,\ldots\) reconstructs \(B(N)\), so the upper exponent of \(C_{\alpha,q}\) is at least \(\theta\).

For the upper bound, the fibers with \(j>\sqrt N\) contain at most one integer. Their norm is at most
\[
 N^{o(1)}
 \left\lVert\bigl((N/n)^\alpha\bigr)_{n\le\sqrt N}\right\rVert_q,
\]
whose exponent is at most \(\max\{\alpha,(\alpha+\nu)/2\}\).
For a dyadic block \(J\le j<2J\), \(j\le\sqrt N\), put \(Z=N/J\).
The coefficient intervals are disjoint, lie below \(Z\), and have length \(O(Z/J)\). The variation bound and the coefficientwise estimate give
\begin{equation}
 \left\lVert(j^\alpha c_j(N))_{J\le j<2J,\ j\le\sqrt N}\right\rVert_q
 \ll_\varepsilon N^\varepsilon J^\alpha
      \min\!\left\{J^{(\nu-1/2)_+}Z^\theta,\ J^{\nu-1}Z\right\}.
 \tag{D9}\label{eq:D9}
\end{equation}
Here \((x)_+=\max(x,0)\).

If \(\nu\le1/2\), the first term suffices.
If \(\nu>1/2\), the two powers meet at
\(J=N^{2(1-\theta)/(3-2\theta)}\). On \(1\le J\le\sqrt N\), their minimum attains its largest power at an endpoint or at this intersection. The candidate exponents are
\[
 \theta,\qquad \frac{\alpha+\nu}{2},\qquad
 \frac{1+2(1-\theta)(\alpha+\nu-1)}{3-2\theta}.
\]
For \(\alpha+\nu\le2\), the last is at least \((\alpha+\nu)/2\).
For \(\alpha+\nu>2\), one has \(\alpha>(\alpha+\nu)/2\).
Summing dyadic blocks proves \eqref{eq:D6} and its special cases.

Now assume \eqref{eq:D7}. Fix \(0<\delta<1/4\), put
\(J=\lceil N^\delta\rceil\) and \(T=N/J\). On
\(N/(j+1)<y\le N/j\), approximate \(B(y)-B(y/2)\) by
\[
 B(N/j)-B(N/(2j))
    =\sum_{k=j}^{2j-1}c_k(N).
\]
For \(J\le j<J^2\), this approximation has absolute value at most
\(J^2C_{\alpha,q}(N)\). If \(e_j\) is the largest replacement error on the \(j\)-th interval, then
\[
 \sum_j e_j^2\le4V_2(b;T)^2.
\]
The intervals measuring the changes of the first cumulative sum are disjoint, and the same is true for the second cumulative sum.
After dividing interval lengths by \(T\), the integration weights have sum at most \(1\) and maximum at most \(1/J\). Bound the omitted range \(y\le T/J\) using \(B(y)\ll_\varepsilon y^{\theta+\varepsilon}\). Thus
\[
 T^{\theta-o(1)}
 \ll J^2C_{\alpha,q}(N)
       +2J^{-1/2}V_2(b;T)
       +O_\varepsilon(T^{\theta+\varepsilon}J^{-1-\theta}).
\]
Choose \(\varepsilon\) sufficiently small relative to \(\delta\).
The last two terms are smaller than the left side for large \(N\).
Then let \(\delta\) tend to zero. This proves the limit-inferior lower bound \(\theta\); the other two bounds already hold at every sufficiently large \(N\).
Finally, the left side of \eqref{eq:D7} is at most \(V_2(b;T)\), giving its all-scale exponent.
\end{proof}

\subsection*{Multiplicative examples attaining the exponent bounds}

\begin{theorem}[Multiplicative realizations of the exponent bounds]\label{thm:6.6}
For every fixed \(1/2\le\theta\le1\), there is a completely multiplicative sign function \(b\) satisfying \eqref{eq:D2}, \eqref{eq:D5}, and \eqref{eq:D7}, for which the upper exponent in \eqref{eq:D6} is
\(U(\theta,\alpha,1/q)\) for every \(\alpha\ge0\) and \(1\le q\le\infty\).
Its Dirichlet inverse is \(u(n)=\mu(n)b(n)\).

There is also a multiplicative inverse pair \(u,b\) satisfying the same hypotheses, with
\(|u(n)|+|b(n)|\ll_\varepsilon n^\varepsilon\), for which
\[
 \lim_{N\to\infty}\frac{\log C_{\alpha,q}(N)}{\log N}
       =L(\theta,\alpha,1/q)
\]
for every \(\alpha\ge0\) and \(1\le q\le\infty\).
\end{theorem}

\begin{proof}
For \(\theta=1\), take \(b(n)=1\). Suppose first that
\(1/2\le\theta<1\). For every dyadic \(R=2^k\), \(k\ge0\), set
\[
 N_R=\lfloor R^{3-2\theta}\rfloor,\qquad M=R^{2-2\theta}.
\]
Group the primes \(R<p\le2R\) according to \(j=\lfloor N_R/p\rfloor\).
Give each group an independent fair sign \(\varepsilon_{R,j}\), put
\(b(p)=\varepsilon_{R,j}\), and extend completely multiplicatively.
There are \(O(M)\) groups, each of size \(O(R/M)\).

\paragraph{Vertical growth.}
Almost surely, for all dyadic \(R\) and all real \(t\),
\begin{equation}
 \max_{R<y\le2R}
 \left|\sum_{R<p\le y}b(p)p^{-it}\right|
 \ll R^\theta\sqrt{\log(2R+|t|)}.
 \tag{D10}\label{eq:D10}
\end{equation}
For fixed \(y,t\), the squared complex coefficients of the independent signs sum to
\[
 \ll M(R/M)^2=R^{2\theta}.
\]
Apply \(\cosh x\le\exp(x^2/2)\) to the real and imaginary parts. The probability of exceeding \(AR^\theta\) is at most \(4\exp(-cA^2)\).
For every dyadic \(V\ge1\), use a height grid of spacing \(R^{-3}\) on
\(|t|\le V\), together with the \(O(R)\) possible prime prefixes.
There are \(O(VR^4)\) tests. Taking
\(A=C\sqrt{\log(2RV)}\), with \(C\) sufficiently large, makes the failure probabilities summable over dyadic \(R,V\).
The derivative with respect to \(t\) is \(O(R\log(2R))\), so the bound extends between grid points. Comparing \(V\) with \(1+|t|\) proves \eqref{eq:D10}. The finitely many exceptional pairs are absorbed into the constant of the selected realization.

For \(\Re s\ge\sigma>\theta\), partial summation in each prime block and summation over \(R\) give
\[
 \sum_p b(p)p^{-s}
       =O_\sigma\!\left(\sqrt{\log(2+|\Im s|)}\right).
\]
Only the real weight \(p^{-\Re s}\) is added after using \eqref{eq:D10}.
The series
\[
 \sum_p\sum_{k\ge2}\frac{b(p)^k}{kp^{ks}}
\]
converges absolutely because \(\sigma>1/2\). Exponentiating the sum of these two series continues the Euler product for \(D(s)\) holomorphically to
\(\Re s>\theta\), with the growth in \eqref{eq:D2}.
The Perron argument in Theorem~\ref{thm:6.3}, or
Corollary~\ref{cor:6.4} with this threshold, gives
\(V_2(b;T)\ll_\varepsilon T^{\theta+\varepsilon}\).

\paragraph{An averaged lower bound.}
Up to \(2R\), an integer divisible by a prime in \((R,2R]\) is that prime itself. Conditional on the smaller-prime signs,
\[
 \frac1R\int_R^{2R}(B(y)-B(y/2))\,dy
       =C_R+\sum_jd_j\varepsilon_{R,j},
 \qquad
 d_j=\sum_{\substack{R<p\le2R\\\lfloor N_R/p\rfloor=j}}(2-p/R).
\]
The prime number theorem, by partial summation, gives
\(\sum_jd_j\gg R/\log R\), while \(0\le d_j\ll R/M\).
Hence at least \(\gg M/\log R\) of the coefficients satisfy
\(d_j\gg R/(M\log R)\).

Retain these \(k\) signs and condition on all the others. Let \(h\) be the smallest retained coefficient. The sets of positive-sign positions that put the sum into an interval of length \(h\) form an antichain.
A chain obtained from a random permutation meets this antichain at most once, so its size is at most
\(\binom{k}{\lfloor k/2\rfloor}\).
Cover an interval of length \(2A\) by \(O(1+A/h)\) intervals of length \(h\).
The resulting small-ball probability is
\[
 \ll\frac{1+A/h}{\sqrt k}.
\]
With \(A=R^\theta/(\log R)^4\), the probability that the displayed average has absolute value smaller than \(A\) is
\[
 \ll(\log R/M)^{1/2}+(\log R)^{-5/2}.
\]
This is summable over dyadic \(R\).
Almost surely, every sufficiently large dyadic block therefore satisfies
\[
 \int_R^{2R}|B(y)-B(y/2)|\,dy\ge RA.
\]
For arbitrary large \(T\), choose a dyadic \(R\) with \(T/4<R\le T/2\).
This proves \eqref{eq:D7} and shows that the summatory exponent is the prescribed \(\theta\).
Equation~\eqref{eq:D5} holds because \(|b(n)|=1\).

\paragraph{Attaining the intersection exponent.}
Keep only fibers \(\{n:\lfloor N_R/n\rfloor=j\}\) contained in \((R,2R]\).
Discarding the two boundary fibers loses \(O(R/M)\) primes.
Let \(k_j\) count the primes in a retained fiber.
Conditional on smaller-prime signs, its composite contributions are fixed, so
\[
 c_j(N_R)=a_j+k_j\varepsilon_{R,j}
\]
with fixed real \(a_j\).
The conditional probability of \(|c_j(N_R)|\ge k_j\) is at least \(1/2\), and these events are independent. The sum of their indicators weighted by \(k_j\) has expectation \(\gg R/\log R\) and variance
\[
 \le\sum_jk_j^2\ll R^2/M.
\]
Chebyshev's inequality gives failure probability
\(O((\log R)^2/M)\), also summable over dyadic \(R\).
Thus, almost surely, every sufficiently large dyadic \(R\) satisfies
\[
 \sum_{j\asymp M}|c_j(N_R)|\gg R/\log R,
 \qquad
 C_{\alpha,q}(N_R)\gg_{\alpha,q}
             RM^{\alpha+\nu-1}/\log R.
\]
Relative to \(N_R\), this is the fractional exponent in
\(U(\theta,\alpha,\nu)\). The other two terms, \(\theta\) and \(\alpha\), are already lower bounds.
These probability-one conditions were selected before \(\alpha,q\), so the same realization works for all parameters. The upper bound in
Theorem~\ref{thm:6.5} completes the first construction.

\paragraph{Attaining the lower endpoint.}
At \(\theta=1/2\), let \(b_0\) be the sign function just constructed, and let \(D_0\) be its Dirichlet series. Its exponential representation is zero-free in \(\Re s>1/2\).
For \(1/2<\theta<1\), put
\[
 v(n)=n^{\theta-1},\qquad b=b_0*v,\qquad
 u=(\mu b_0)*(\mu v).
\]
The products in \(\mu b_0\) and \(\mu v\) are pointwise.
Both \(u\) and \(b\) are multiplicative and bounded in absolute value by the divisor function.
At primes, \(|b(p)|\ge1-p^{\theta-1}\), so the prime number theorem gives \eqref{eq:D5}. Moreover,
\[
 D(s)=D_0(s)\zeta(s+1-\theta)
\]
has the growth in \eqref{eq:D2} to the right of \(\theta\).

Apply Corollary~\ref{cor:6.4}, with threshold \(1/2\), to the coefficients of
\[
 D(s)-D_0(\theta)\zeta(s+1-\theta)
       =(D_0(s)-D_0(\theta))\zeta(s+1-\theta).
\]
The pole at \(s=\theta\) is removed.
The growth of \(D_0\) reduces the large-height mean-square condition to that for \(\zeta\) to the right of \(1/2\).

To verify this bound directly, fix \(1/2<a<1\), and take
\(a\le\Re z\le3\), \(V\le|\Im z|\le2V\).
Choose
\[
 1<\lambda<\frac1{2-2a},\qquad M_0=\lceil V^\lambda\rceil.
\]
Euler--Maclaurin summation gives
\[
 \zeta(z)=\sum_{n\le M_0}n^{-z}+O_a(1).
\]
The integral term is \(O(M_0^{1-a}/V)\).
The boundary terms are \(O_l(M_0^{-a}(V/M_0)^k)\), \(0\le k<2l\).
The remainder \(O_l(V^{2l}M_0^{1-a-2l})\) is bounded when \(l\) is sufficiently large.
Divide the polynomial into blocks \(R\le n<2R\).
The Gram row-sum argument in \eqref{eq:D4} bounds each block's squared integral by
\[
 \ll(V+R\log(2R))R^{1-2a}.
\]
Since \(M_0^{2-2a}\ll V\), summing blocks gives
\(O_{a,\varepsilon}(V^{1+\varepsilon})\).

Consequently,
\[
 V_2(b-D_0(\theta)v;T)\ll_\varepsilon T^{1/2+\varepsilon},
 \qquad
 B(y)=D_0(\theta)y^\theta/\theta
            +O_\varepsilon(y^{1/2+\varepsilon}).
\]
The nonzero leading coefficient proves the summatory exponent and \eqref{eq:D7}.
Apply the upper-bound argument of \eqref{eq:D9}, with variation exponent \(1/2\), to the error sequence.
For \(v\), the weighted \(\ell^q\) norm on \(J\le j<2J\) is at most the weighted \(\ell^1\) norm,
\[
 \ll_\alpha J^\alpha(N/J)^\theta.
\]
Summing blocks and using the triangle inequality proves the upper exponent \(L(\theta,\alpha,\nu)\).
The lower bound at every sufficiently large \(N\) follows from
Theorem~\ref{thm:6.5} and \eqref{eq:D7}.
At \(\theta=1/2\), the first construction already has \(L=U\).
At \(\theta=1\), the choice \(b(n)=1\) completes the endpoint cases.
\end{proof}

\subsection*{Inverse coefficients of Dedekind zeta functions}

\begin{theorem}[Recovery exponents for inverse Dedekind-zeta coefficients]\label{thm:6.7}
Let \(K\) be a number field. Let \(u_K(n)\) count its nonzero integral ideals of norm \(n\), and let \(b_K\) be the Dirichlet inverse of \(u_K\). Define
\[
 \Theta_K=\sup\{\Re\rho:\zeta_K(\rho)=0,\ 0<\Re\rho<1\}.
\]
The summatory exponent of \(b_K\) is \(\theta=\Theta_K\), and
\eqref{eq:D2}, \eqref{eq:D5}, and \eqref{eq:D7} hold. In particular,
\begin{equation}
 \begin{aligned}
 V_2(b_K;N)&=N^{\Theta_K+o(1)},\\
 C_{0,1}(N)&=N^{\Theta_K+o(1)},\\
 C_{\alpha,2}(N)&=N^{\max(\Theta_K,\alpha)+o(1)}
                  \qquad(\alpha\ge0).
 \end{aligned}
 \tag{D11}\label{eq:D11}
\end{equation}
Consequently, the existence of a sequence of integers \(N\to\infty\) with
\(C_{0,1}(N)\le N^{1/2+o(1)}\) is equivalent to all nontrivial zeros of
\(\zeta_K\) lying on \(\Re s=1/2\).
\end{theorem}

\begin{proof}
Write \(d=[K:\mathbb Q]\). At a rational prime \(p\), the reciprocal Euler factor is
\[
 \prod_{\mathfrak p\mid p}(1-z^{f_{\mathfrak p}}),
\]
where \(f_{\mathfrak p}\) is the residue degree.
Its coefficient absolute sum is at most \(2^d\).
Multiplicativity gives \(|b_K(n)|\ll_{\varepsilon,K}n^\varepsilon\).
If \(p\) splits completely in the normal closure of \(K\), then
\(b_K(p)=-d\).
Chebotarev's theorem gives these primes positive natural density
\cite[Theorem 28.9 and Remark 28.11]{Sutherland2025}, proving \eqref{eq:D5}.

The analytic inputs are meromorphic continuation with a simple pole at \(1\), the functional equation, and polynomial growth on fixed vertical strips.
The completed-function formulas and strip estimates are given in
\cite[(2.1)--(2.2) and Propositions 3.8--3.9]{HasanalizadeShenWong2022}.
Its zero-counting result \cite[Corollary 1.2]{HasanalizadeShenWong2022}, together with the functional equation, gives \(1/2\le\Theta_K\le1\).
Nonvanishing on \(\Re s=1\), away from the pole, follows from the Euler product: for \(\sigma>1\),
\[
 \zeta_K(\sigma)^3
   |\zeta_K(\sigma+it)|^4|\zeta_K(\sigma+2it)|\ge1.
\]
The logarithm of the left side is a sum of nonnegative terms, since
\(3+4\cos x+\cos(2x)=2(1+\cos x)^2\).
A zero at \(1+it\), \(t\ne0\), would make this product tend to zero as
\(\sigma\downarrow1\), because the pole at \(1\) is simple.

Initially \(D(s)=1/\zeta_K(s)\) for \(\Re s>1\).
Suppose \(\Theta_K<1\), choose \(\Theta_K<\sigma<1\), and fix
\(0<3\eta<\sigma-\Theta_K\).
At large \(|t|\), the disk centered at \(2+it\) with radius
\(2-\Theta_K-\eta\) admits a branch of \(\log\zeta_K\) extending the Euler-product branch.
Polynomial growth and the Borel--Carath\'eodory inequality bound this logarithm by \(O(\log|t|)\) on the disk of radius
\(2-\Theta_K-2\eta\).
It is bounded on the disk of radius \(1/2\).
The three-circles theorem therefore gives
\[
 |\log\zeta_K(v+it)|\ll(\log|t|)^\kappa
       \quad(\sigma\le v\le2)
\]
for some fixed \(\kappa<1\).
Exponentiating proves \eqref{eq:D2} with threshold \(\Theta_K\).
At bounded heights use holomorphy of the reciprocal, including its removable zero at \(s=1\).
Corollary~\ref{cor:6.4} yields \(\theta\le\Theta_K\).
If \(\Theta_K=1\), the coefficient bound proves this inequality directly, and absolute convergence gives \eqref{eq:D2} to the right of \(1\).

Conversely, partial summation makes \(D\) holomorphic in \(\Re s>\theta\).
Analytic continuation of its identity with \(1/\zeta_K\) excludes a zero of
\(\zeta_K\) there. Thus \(\theta\ge\Theta_K\).

To prove \eqref{eq:D7}, fix a nontrivial zero \(\rho\) of multiplicity \(m\).
For a sufficiently large integer \(l\), put
\[
 G(s)=\frac{s(s-1)\zeta_K(s)}
             {(s-\rho)^m(s+3)^l},
 \qquad
 g(v)=\frac1{2\pi i}\int_{\Re s=2}G(s)e^{sv}\,ds.
\]
The pole at \(1\) and the zero at \(\rho\) are canceled, so \(G\) is holomorphic on \(\Re s\ge-2\).
The strip growth and absolute convergence to the right allow the contour to move to \(\Re s=-2\), or arbitrarily far right. Hence
\[
 |g(v)|\ll_{K,\rho}e^{-2v}\mathbf 1_{\{v\ge0\}}.
\]
Write \(B=B_K\).
The Laplace transform of \(B(e^t)-B(e^t/2)\), followed by convolution with \(g\), gives
\[
 \begin{aligned}
 &\int_0^\infty g(v)
       \bigl(B(Te^{-v})-B(Te^{-v}/2)\bigr)\,dv\\
 &\qquad=\frac1{2\pi i}\int_{\Re s=2}
       \frac{(s-1)(1-2^{-s})T^s}
            {(s-\rho)^m(s+3)^l}\,ds\\
 &\qquad=T^\rho P_\rho(\log T)+O_{K,\rho}(T^{-2}).
 \end{aligned}
\]
The last equality moves the contour to \(\Re s=-2\).
The polynomial \(P_\rho\) has degree \(m-1\) and leading coefficient
\[
 \frac{(\rho-1)(1-2^{-\rho})}
      {(m-1)!(\rho+3)^l}\ne0.
\]
By the kernel bound and \(y=Te^{-v}\), the absolute value of the left side is at most a constant times
\[
 T^{-2}\int_1^T y|B(y)-B(y/2)|\,dy
 \le\frac1T\int_1^T|B(y)-B(y/2)|\,dy.
\]
Each fixed zero therefore gives a lower bound for every sufficiently large \(T\).
Taking real parts of zeros arbitrarily close to \(\Theta_K\) proves
\eqref{eq:D7}.
Equation~\eqref{eq:D11} follows from Theorem~\ref{thm:6.5}.
Its all-scale lower bound and the functional-equation reflection symmetry prove the final equivalence.
\end{proof}

\subsection*{Factorial and divisor-sum remainders}

Let \(\Lambda_K(n)\) be the sum of \(\log N\mathfrak p\) over prime-ideal powers \(\mathfrak p^k\) of norm \(n\), and put
\[
 \psi_K(N)=\sum_{n\le N}\Lambda_K(n).
\]
Logarithmic differentiation of the Euler product gives
\(u_K*\Lambda_K=u_K\log\), with pointwise multiplication on the right.
For \(x_d=\Lambda_K(d)\), the observations in \eqref{eq:D1} are
\[
 Y_j=\sum_{n\le j}u_K(n)\log n,
\]
and the target is \(\psi_K(N)\).

For \(K=\mathbb Q\), one has \(u(n)=1\), \(b(n)=\mu(n)\), and
\(Y_j=\log(j!)\). Define the divisor summatory function by
\[
 D_{\mathrm{div}}(j)=\sum_{d\le j}\lfloor j/d\rfloor.
\]
Using \(x_d=1\) in \eqref{eq:D1} gives
\(\sum_jc_j(N)D_{\mathrm{div}}(j)=N\); using
\(x_d=\mathbf 1_{\{d=1\}}\) gives \(\sum_jjc_j(N)=1\).
For Euler's constant \(\gamma_E\) and integer \(N\ge1\), therefore,
\begin{equation}
 \psi(N)-N+2\gamma_E=\sum_{j\le N}c_j(N)r_j,
 \qquad
 r_j=\log(j!)-D_{\mathrm{div}}(j)+2\gamma_Ej.
 \tag{D12}\label{eq:D12}
\end{equation}
With \(t=\lfloor\sqrt j\rfloor\), the identity
\[
 D_{\mathrm{div}}(j)
    =2\sum_{d\le t}\lfloor j/d\rfloor-t^2
\]
and the harmonic-sum estimate give
\[
 D_{\mathrm{div}}(j)
    =j\log j+(2\gamma_E-1)j+O(\sqrt j).
\]
Stirling's formula now yields \(|r_j|\ll\sqrt j\).

\begin{corollary}[Recovery error under independent coordinate bounds]\label{cor:6.8}
For the coefficients in \eqref{eq:D12},
\begin{equation}
 \sup_{\substack{e\in\mathbb C^N\\ |e_j|\le\sqrt j}}
       \left|\sum_{j\le N}c_j(N)e_j\right|
      =C_{1/2,1}(N)\gg N^{3/4}.
 \tag{D13}\label{eq:D13}
\end{equation}
For the weighted Euclidean ball \(\sum_{j\le N}|e_j|^2/j\le1\), the exact minimax error is
\(C_{1/2,2}(N)=N^{\Theta_{\mathbb Q}+o(1)}\).
\end{corollary}

\begin{proof}
Among the singleton fibers in \eqref{eq:D8}, use squarefree integers
\(\sqrt N/4<n\le\sqrt N/2\).
Their coefficients have absolute value \(1\), and their weights are
\(\gg N^{1/4}\).
There are \(\gg\sqrt N\) such integers: excluding multiples of
\(k^2\), \(2\le k\le N^{1/4}\), leaves a positive proportion because
\(\sum_{k\ge2}k^{-2}<1\), with endpoint errors \(O(N^{1/4})\).
Equation~\eqref{eq:D1} proves \eqref{eq:D13}.
The Euclidean assertion follows from \eqref{eq:D11} at \(\alpha=1/2\).
\end{proof}

The first error set in \eqref{eq:D13} is the Cartesian product of its coordinate bounds.
The actual remainders in \eqref{eq:D12} satisfy the coupled identities
\[
 r_j-r_{j-1}=\log j-\sum_{d\mid j}1+2\gamma_E.
\]
The next sections incorporate these interval-difference relations together with the coefficients \(c_j(N)\).

\section{Residual energy at one interval length}\label{sec:7}

Let \(N\ge3\) be an integer. First take the conductor-one character alone and fix the interval length to be \(h=N\).
Write \(w=w_{1,a}\),
\[
 M(x)=\sum_{n\le x}\mu(n),\qquad R(x)=\sum_{n\le x}\frac{\mu(n)}n.
\]
For the admissible coefficient tables in \eqref{eq:A4}, define
\begin{equation}
 \begin{aligned}
 P_N(a)&=\frac1{N^2}\sum_{j=0}^{2N}|w(j+N)-w(j)|^2,\\
 P_{N,Q}&=\inf_{a\in\mathcal O_{N,Q}}P_N(a),\qquad
 \kappa_N=2NR(2N),\\
 A_N&=\frac1{N^2}
   \left(|\kappa_N|^2+
     \sum_{k=1}^N|M(2N+k)-M(2N)+\kappa_N|^2\right).
 \end{aligned}
 \tag{K1}\label{eq:K1}
\end{equation}
The measured vector has \(2N+1\) coordinates, one for each starting point \(0\le j\le2N\).
The normalization in \(P_N\) is \(N^2\); it is \(2+1/N\) times the mean squared output per unit update for these queries.

\begin{theorem}[A finite formula for single-length residual energy]\label{thm:7.1}
For every admissible precision \(Q\ge N\), including \(Q=\infty\),
\begin{equation}
 P_{N,Q}\asymp A_N
 \tag{K2}\label{eq:K2}
\end{equation}
with absolute comparison constants.

Let \(N_\ell=\lfloor(4/3)^\ell\rfloor\), choose admissible precisions
\(Q_\ell\ge N_\ell\), and fix \(0<\delta<1\).
As \(X\to\infty\),
\begin{equation}
 1+\max_{X^{1-\delta}\le N_\ell\le X}P_{N_\ell,Q_\ell}
      =X^{2\Theta_{\{1\}}-1+o(1)}.
 \tag{K3}\label{eq:K3}
\end{equation}
\end{theorem}

\begin{proof}
Put \(t_i=w(N+i)\), \(0\le i\le N\), so \(t_0=0\).
The reciprocal-weighted constraint, equivalently \eqref{eq:H4}, gives
\[
 \kappa_N=t_N+
       \sum_{i=1}^{N-1}\frac{2Nt_i}{(N+i)(N+i+1)}.
\]
Cauchy--Schwarz therefore yields
\(\sqrt N|\kappa_N-t_N|\ll\lVert t\rVert_2\).
The identity \(w=(1+S)B_1\) used in \eqref{eq:H9}, with
\((Sv)(j)=v(\lfloor j/2\rfloor)\), gives
\[
 N^2P_N(a)=\lVert t\rVert_2^2+
   \sum_{k=1}^N
   |M(2N+k)-M(2N)+t_N+t_{\lfloor k/2\rfloor}-t_k|^2.
\]
Each coordinate of \(t\) occurs a bounded number of times in the last two terms. Their vector therefore has norm \(O(\lVert t\rVert_2)\).
Replacing \(t_N\) by \(\kappa_N\) incurs another
\(O(\lVert t\rVert_2)\), by the previous constraint.
The triangle inequality proves \(A_N\ll P_N(a)\).

For the reverse bound over the reals, take \(t_N=\kappa_N\) and
\(t_i=0\) for \(i<N\).
The resulting table agrees with \(\mu\) through \(2N-1\) and changes the coefficient at \(2N\) by \(-\kappa_N\).
It satisfies the reciprocal-weighted constraint, and the displayed formula gives \(P_N(a)\ll A_N\).

For finite \(Q\), the cumulative rounding in \eqref{eq:H2} changes each
\(t_i\) by \(O(N/Q)\). The energy of this perturbation is \(O(N/Q^2)\).
To absorb it, set
\(v_k=M(2N+k)-M(2N)+\kappa_N\), \(0\le k\le N\).
Then \(v_k-v_{k-1}=\mu(2N+k)\), so
\[
 \sum_{k=1}^N\mu(2N+k)^2
       \le4\sum_{k=0}^N|v_k|^2=4N^2A_N.
\]
The elementary squarefree count on \((2N,3N]\) gives
\(\sum_{k=1}^N\mu(2N+k)^2\gg N\).
For large \(N\), this follows by excluding multiples of \(d^2\), using
\(\sum_{d\ge2}d^{-2}<1\); the finitely many smaller \(N\ge3\) are absorbed in the constant.
Thus \(A_N\gg1/N\), and \(Q\ge N\) completes \eqref{eq:K2}.

The upper bound in \eqref{eq:K3} follows from \(P_N(a)\le3E(a)\) and
\eqref{eq:A6}.
For the lower bound, write \(\Theta=\Theta_{\{1\}}\) and suppose \(\Theta>1/2\).
Put
\[
 H=1+\max_{X^{1-\delta}\le N_\ell\le X}P_{N_\ell,Q_\ell}.
\]
On \(I_\ell=[2N_\ell,3N_\ell]\cap\mathbb Z\), \eqref{eq:K2} gives
\[
 \left(\sum_{j\in I_\ell}|M(j)-d_\ell|^2\right)^{1/2}
       \ll N_\ell\sqrt H,
 \qquad
 d_\ell=M(2N_\ell)-\kappa_{N_\ell}.
\]
Consecutive intervals overlap in \(\gg N_\ell\) points. Hence
\[
 |d_\ell-d_{\ell+1}|\ll\sqrt{N_\ell H}.
\]
For the first interval in the chosen range, the estimate
\(M(t)\ll_\varepsilon t^{\Theta+\varepsilon}\), obtained in the proof of
\eqref{eq:A6}, and its mean approximation error bound the fitted constant by
\[
 O_\varepsilon\!\left(
 X^{(1-\delta)(\Theta+\varepsilon)}+\sqrt{XH}\right).
\]
Summing the successive differences geometrically gives the same bound for every \(d_\ell\).
Use the partial-sum bound before the first interval and Cauchy--Schwarz on each subsequent block to obtain
\[
 \frac1X\int_1^X|M(t)|\,dt
 \ll_\varepsilon
 X^{(1-\delta)(\Theta+\varepsilon)}+\sqrt{XH}.
\]
The case \(K=\mathbb Q\) of \eqref{eq:D7} gives
\(X^{-1}\int_1^X|M(t)|\,dt\ge X^{\Theta-o(1)}\):
the average of \(|M(t)-M(t/2)|\) is at most three times this average.
Choose \(\varepsilon\) sufficiently small. The first term on the right has smaller exponent, so \(H\ge X^{2\Theta-1-o(1)}\).
For \(\Theta=1/2\), the lower bound \(H\ge1\) suffices.
\end{proof}

The explicit real table in this proof is determined by a finite divisor recurrence.
Partial summation also gives
\[
 \kappa_N-M(2N)=2N\int_1^{2N}M(t)t^{-2}\,dt,
\]
so the fitted scalar is determined by the earlier cumulative sums.
The maximum over the geometric range of scales is part of the conclusion in
\eqref{eq:K3}.

\subsection*{One coefficient table for several characters}

Let \(\mathcal X\) be the fixed character family from \eqref{eq:A5}.
Write \(K_N=[2N,3N]\cap\mathbb Z\) and
\(M_\chi(x)=\sum_{n\le x}\mu(n)\chi(n)\).
Define
\[
 \begin{aligned}
 P_{N,\chi}(a)
   &=\frac1{N^2}\sum_{j=0}^{2N}
       |w_{\chi,a}(j+N)-w_{\chi,a}(j)|^2,\\
 P_{N,Q}^{\mathcal X}
   &=\inf_{a\in\mathcal O_{N,Q}}
                     \max_{\chi\in\mathcal X}P_{N,\chi}(a),\\
 d_1&=\kappa_N,\qquad
 d_\chi=M_\chi(2N)-\operatorname{avg}_{K_N}M_\chi
                       \quad(\chi\ne1),\\
 A_N^{\mathcal X}
   &=\frac1{N^2}\max_{\chi\in\mathcal X}
       \sum_{j\in K_N}|M_\chi(j)-M_\chi(2N)+d_\chi|^2.
 \end{aligned}
\]
Here \(\operatorname{avg}_{K_N}M_\chi=(N+1)^{-1}\sum_{j\in K_N}M_\chi(j)\).
The reciprocal-weighted constraint fixes the principal-character scalar.
Each nonprincipal character uses the constant minimizing the sum of squared errors on \(K_N\).

\begin{theorem}[A common table at one interval length]\label{thm:7.2}
For every admissible precision \(Q\ge N\), including \(Q=\infty\),
\begin{equation}
 P_{N,Q}^{\mathcal X}\asymp_{\mathcal X}A_N^{\mathcal X}.
 \tag{K4}\label{eq:K4}
\end{equation}
With \(N_\ell,Q_\ell,\delta\) as in Theorem~\ref{thm:7.1},
\begin{equation}
 1+\max_{X^{1-\delta}\le N_\ell\le X}
          P_{N_\ell,Q_\ell}^{\mathcal X}
       =X^{2\Theta_{\mathcal X}-1+o(1)}.
 \tag{K5}\label{eq:K5}
\end{equation}
\end{theorem}

\begin{proof}
Put \(t_{\chi,i}=w_{\chi,a}(N+i)\), \(0\le i\le N\).
The identity \(w_{\chi,a}=(1+\chi(2)S)B_\chi\) in the proof of
\eqref{eq:H9} gives
\[
 \begin{aligned}
 N^2P_{N,\chi}(a)=\lVert t_\chi\rVert_2^2+
 \sum_{k=1}^N\bigl|
 &M_\chi(2N+k)-M_\chi(2N)+t_{\chi,N}\\
 &+\chi(2)t_{\chi,\lfloor k/2\rfloor}-t_{\chi,k}
 \bigr|^2.
 \end{aligned}
\]
The vector formed by the last two terms has norm
\(O(\lVert t_\chi\rVert_2)\).
Removing it and including \(k=0\) changes the full expression by at most absolute multiplicative constants.
For a nonprincipal character, allowing the scalar \(t_{\chi,N}\) to vary freely minimizes the resulting sum at \(d_\chi\).
For the principal character, use \eqref{eq:K2}.
This proves the lower bound in \eqref{eq:K4}.

To construct one real table, fix a common period \(P\) for the characters and assume \(N\ge P\).
Put
\[
 X_j=(\chi(j))_{\chi\in\mathcal X},
 \qquad d=(d_\chi)_{\chi\in\mathcal X}.
\]
The vector \(d\) belongs to the real span of the columns in one period.
Indeed, the vector with every component
\(M_\chi(2N)-\operatorname{avg}_{K_N}M_\chi\) is a real linear combination of these columns.
The principal-character unit vector is
\(P^{-1}\sum_{j=1}^P X_j\), so its component can be changed to \(\kappa_N\).

Choose real \(y_j\), supported on the last \(P\) positions in
\(T_N=\{N+1,\ldots,2N\}\), such that
\[
 \sum_jy_jX_j=d,\qquad
 \sum_j|y_j|\ll_{\mathcal X}\lVert d\rVert_2.
\]
A fixed column basis in one period gives this bound.
The principal component yields \(\sum_jy_j=\kappa_N\), and therefore
\[
 \left|\sum_{j\in T_N}\frac{2N}{j}y_j-\kappa_N\right|
       \ll_{\mathcal X}\lVert d\rVert_2/N.
\]
Change \(y_{2N}\) to cancel this discrepancy, and define
\(a_j=\mu(j)-y_j\) on \(T_N\), keeping the exact prefix.
Then \(\sum_{j\le2N}a_j/j=0\) and
\[
 \lVert t_\chi\rVert_2\ll_{\mathcal X}\lVert d\rVert_2,
 \qquad
 |t_{\chi,N}-d_\chi|\ll_{\mathcal X}\lVert d\rVert_2/N.
\]
For the first bound, \(t_\chi\) is supported in the last \(P\) positions.
The \(j=2N\) term in \(A_N^{\mathcal X}\) gives
\(\lVert d\rVert_2^2\le|\mathcal X|N^2A_N^{\mathcal X}\).
The displayed energy identity now proves the real-table upper bound.

For finite \(Q\), round the cumulative sums of the coordinates
\(z_j=(a_j-a_j^0)/j\) separately in each residue class modulo \(P\).
Round the final cumulative sum in each class up or down so that their sum remains zero; this is possible because their original total is zero.
Every partial cumulative error in a class is at most \(1/Q\).
Partial summation changes each \(t_{\chi,i}\) by
\(O_{\mathcal X}(N/Q)\).
The perturbation energy is \(O_{\mathcal X}(N/Q^2)\), absorbed by
\(A_N^{\mathcal X}\ge A_N\gg1/N\).
The finitely many \(N<P\) are handled by the initial table \eqref{eq:A3}, which is admissible at every precision. This proves \eqref{eq:K4}.

The upper bound in \eqref{eq:K5} follows from
\(P_{N,Q}^{\mathcal X}\le3E_{N,Q}\) and \eqref{eq:A6}.
For the lower bound suppose \(\Theta=\Theta_{\mathcal X}>1/2\).
Fix a character \(\chi\), a nontrivial zero \(\rho\) of \(L(s,\chi)\), and its multiplicity \(m\).
For a sufficiently large integer \(b\), define
\[
 G(s)=\frac{s(s-1)L(s,\chi)}{(s-\rho)^m(s+3)^b},
 \qquad
 g(v)=\frac1{2\pi i}\int_{\Re s=2}G(s)e^{sv}\,ds.
\]
The possible pole at \(1\) and the zero at \(\rho\) are canceled.
Fixed-strip polynomial growth permits the same contour shifts as in
Theorem~\ref{thm:6.7}, giving
\[
 |g(v)|\ll_{\chi,\rho}e^{-2v}\mathbf 1_{\{v\ge0\}}.
\]
The Laplace transform of \(M_\chi(e^t)\) is
\(1/(sL(s,\chi))\) for \(\Re s>1\).
Thus
\[
 \begin{aligned}
 &\int_0^\infty g(v)
   \bigl(M_\chi(Xe^{-v})-M_\chi(Xe^{-v}/2)\bigr)\,dv\\
 &\qquad=\frac1{2\pi i}\int_{\Re s=2}
       \frac{(s-1)(1-2^{-s})X^s}{(s-\rho)^m(s+3)^b}\,ds\\
 &\qquad=X^\rho P_\rho(\log X)+O_{\chi,\rho}(X^{-2}),
 \end{aligned}
\]
where the leading coefficient of \(P_\rho\) is
\[
 \frac{(\rho-1)(1-2^{-\rho})}{(m-1)!(\rho+3)^b}\ne0.
\]
Changing variables in the two cumulative-sum terms bounds the left side by
\[
 O_{\chi,\rho}\!\left(X^{-2}\int_1^X y|M_\chi(y)|\,dy\right).
\]
Writing \(\beta=\Re\rho\), we obtain, for all sufficiently large \(X\),
\[
 \frac1X\int_1^X|M_\chi(y)|\,dy\gg_{\chi,\rho}X^\beta.
\]

Let \(H\) denote the left side of \eqref{eq:K5}.
By \eqref{eq:K4}, \(M_\chi\) has Euclidean distance
\(O_{\mathcal X}(N_\ell\sqrt H)\) from a constant on \(K_{N_\ell}\).
These fitted constants differ on consecutive intervals by
\(O_{\mathcal X}(\sqrt{N_\ell H})\).
Starting with
\(M_\chi(t)\ll_\varepsilon t^{\Theta+\varepsilon}\)
and summing along the overlapping intervals as in \eqref{eq:K3} gives
\[
 X^\beta\ll_{\varepsilon,\chi,\rho}
       X^{(1-\delta)(\Theta+\varepsilon)}+\sqrt{XH}.
\]
Choose a zero with \(\beta>(1-\delta)\Theta\) and then choose
\(\varepsilon\) sufficiently small.
Finally let the real parts of the chosen zeros approach \(\Theta\).
This gives the lower exponent in \eqref{eq:K5}.
For \(\Theta=1/2\), \(H\ge1\) suffices.
\end{proof}

\section{Scalar convolution bounds from interval differences}\label{sec:8}

This section gives finite inequalities that bound a scalar convolution sum from the quadratic variation of one cumulative input and the interval-difference energy of the other.

\subsection*{Equal-step differences and quadratic variation}

For an integer interval \(I=\{L,L+1,\ldots,U\}\), \(L\le U\), and a function
\(W:I\to\mathbb C\), define
\[
 D_I(W)=\max_{1\le h<|I|}
       \frac1h\sum_{\substack{j,j+h\in I}}|W(j+h)-W(j)|^2,
 \qquad |I|=U-L+1.
\]
Set \(D_I(W)=0\) if \(I\) has at most one point.
Let \(V_I(W)\) be the supremum of
\[
 \left(\sum_i|W(b_i)-W(a_i)|^2\right)^{1/2}
\]
over finite collections of intervals \([a_i,b_i]\) with integer endpoints in \(I\), \(a_i<b_i\), and pairwise disjoint interiors.
Shared endpoints are allowed. The empty collection has value zero.
For a cumulative sum \(B(x)=\sum_{n\le x}b(n)\), with \(B(0)=0\),
\[
 V_{[0,\lfloor T\rfloor]\cap\mathbb Z}(B)=V_2(b;T).
\]

\begin{lemma}[Difference energy and quadratic variation]\label{lem:8.1}
For every such \(I,W\),
\begin{equation}
 D_I(W)\le V_I(W)^2
          \ll\log^2(2|I|)\,D_I(W).
 \tag{J1}\label{eq:J1}
\end{equation}
\end{lemma}

\begin{proof}
For a fixed length \(h\), group starting points by their residue modulo \(h\).
In each group the corresponding endpoint intervals have disjoint interiors, so their squared increments sum to at most \(V_I(W)^2\).
There are \(h\) groups, proving the first inequality.

For the reverse bound, take any admissible collection \([a_i,b_i]\).
Starting at \(a_i\), replace \(W(a_i)\) successively by the mean on the first
\(2^j\) points of its interval, ending with the mean on the whole interval.
Do the same from \(b_i\), using terminal blocks.
For a change from a mean on \(r=2^j\) points to one on between \(r\) and \(2r\) points, Jensen's inequality bounds the squared change by
\(r^{-2}\) times the sum of \(|W(k)-W(k')|^2\) over the relevant larger block.

At a fixed scale, a pair of distinct points is not repeated between different intervals of the collection. Including the two endpoint directions introduces at most an absolute factor. The sum of squared changes at that scale is therefore
\[
 \ll r^{-2}\sum_{h\le2r}hD_I(W)\ll D_I(W).
\]
Sum the vectors of changes over the \(O(\log(2|I|))\) scales using the Euclidean triangle inequality. Taking the supremum over collections proves \eqref{eq:J1}.
\end{proof}

\subsection*{Hyperbolic sums and dyadic input norms}

Let \(b,g\) be complex sequences, with cumulative sums \(B,W\) defined by floors for real arguments and equal to zero below \(1\).
For dyadic \(J=2^k\), \(k\ge0\), put
\[
 I_J=[J,2J-1]\cap\mathbb Z,\qquad
 d_g(J)=\frac{D_{I_J}(W)+|\operatorname{avg}_{I_J}W|^2}{J},
 \qquad
 v_b(Y)=V_{[0,\lfloor Y\rfloor]\cap\mathbb Z}(B).
\]
Thus \(d_g(J)\) records both the within-block differences and the mean of \(W\).
The blocks \(I_J\) are full dyadic blocks, including the block containing the endpoint of a finite convolution sum.

\begin{theorem}[A dyadic bound for hyperbolic convolution sums]\label{thm:8.2}
For every \(X\ge2\),
\begin{equation}
 \left|\sum_{mn\le X}b(m)g(n)\right|
 \ll\sum_{\substack{J\le X\\J=2^k}}
      \log(2J)\,v_b(X/J)\sqrt{Jd_g(J)}.
 \tag{J2}\label{eq:J2}
\end{equation}
In particular, if
\(v_b(Y)\ll Y^{\alpha+o(1)}\) and
\(d_g(J)\ll J^{\lambda+o(1)}\), for fixed \(\alpha\ge0\) and
\(\lambda\in\mathbb R\), then the scalar output has upper growth exponent at most
\(\max\{\alpha,(1+\lambda)/2\}\).
\end{theorem}

\begin{proof}
Put
\[
 c_j=B(X/j)-B(X/(j+1)).
\]
These coefficients vanish for \(j>X\).
Summation by parts gives
\[
 \sum_{mn\le X}b(m)g(n)=\sum_{j\ge1}c_jW(j).
\]
Use the normalized Haar expansion on each \(I_J\).
The constant component has absolute value at most
\[
 \left|\sum_{j\in I_J}c_j\right|
       |\operatorname{avg}_{I_J}W|
 \le v_b(X/J)\sqrt{Jd_g(J)}.
\]
For a dyadic length \(h\) with \(2h\le J\), divide \(I_J\) into intervals \(I\) of cardinality \(2h\).
Let \(I^-,I^+\) be their two halves, and set
\[
 x_I=\sum_{j\in I^-}c_j-\sum_{j\in I^+}c_j,
 \qquad
 y_I=\frac1{2h}\sum_{j\in I^-}\bigl(W(j)-W(j+h)\bigr).
\]
The contribution at that scale is \(\sum_Ix_Iy_I\).
A consecutive sum of \(c_j\) is one cumulative difference of \(B\), and the corresponding intervals have disjoint interiors. Hence
\[
 \sum_I|x_I|^2\le2v_b(X/J)^2.
\]
Cauchy--Schwarz also gives
\[
 \sum_I|y_I|^2\le D_{I_J}(W)/4.
\]
Sum over the dyadic scales to obtain \eqref{eq:J2}.
Under the stated power bounds, the remaining dyadic geometric sum is bounded by
\(X^{\max(\alpha,(1+\lambda)/2)+o(1)}\).
\end{proof}

For each \(X\), define the maximum output under unit dyadic input energy by
\[
 Z_b(X)=
 \sup_{\substack{g:\mathbb N\to\mathbb C\\
          \max_{J\le X,\ J=2^k}d_g(J)\le1}}
       \left|\sum_{mn\le X}b(m)g(n)\right|.
\]
The optimizing sequence \(g\) may depend on \(X\).
Only the values of its cumulative sum through the end of the last dyadic block are relevant.

\begin{proposition}[Growth of the maximum output under unit input energy]\label{prop:8.3}
Suppose
\[
 \sum_{Y<n\le2Y}|b(n)|\ge Y^{1-o(1)},\qquad
 v_b(Y)\le Y^{\alpha+o(1)},
\]
and
\[
 \limsup_{Y\to\infty}
   \frac{\log(1+|B(Y)|)}{\log Y}=\alpha.
\]
Then the upper growth exponent of \(Z_b(X)\) is
\(\max\{1/2,\alpha\}\).
\end{proposition}

\begin{proof}
The choice \(g=\delta_1\) is admissible, since \(W(j)=1\) for \(j\ge1\) and
\(d_g(J)=1/J\). It gives \(Z_b(X)\ge|B(X)|\).
For the other lower bound, define
\[
 W(j)=\frac{\overline{c_j}}{3|c_j|}
       \quad(c_j\ne0),\qquad
 W(j)=0\quad(c_j=0\text{ or }j=0).
\]
Set \(g(j)=W(j)-W(j-1)\).
The bound \(|W(j)|\le1/3\) gives \(d_g(J)\le1\), and
\[
 Z_b(X)\ge\frac13\sum_j|c_j|.
\]
For \(\sqrt X/4<n\le\sqrt X/2\), the quotient fiber is a singleton.
The assumed dyadic mass therefore gives
\(Z_b(X)\ge X^{1/2-o(1)}\).
The upper bound is \eqref{eq:J2} with \(\lambda=0\).
\end{proof}

\subsection*{The factorial remainder}

\begin{lemma}[Dyadic input energy of the factorial remainder]\label{lem:8.4}
Let
\[
 g_1(n)=\log n-\tau(n)+2\gamma_E,
 \qquad \tau(n)=\sum_{d\mid n}1.
\]
Then \(d_{g_1}(J)\ll\log^4(2J)\).
\end{lemma}

\begin{proof}
Let \(W_1\) be the cumulative sum of \(g_1\).
Equation~\eqref{eq:D12} gives
\[
 W_1(j)=\log(j!)-D_{\mathrm{div}}(j)+2\gamma_Ej
       \ll\sqrt j.
\]
Its Dirichlet series is
\[
 G_1(s)=-\zeta'(s)-\zeta(s)^2+2\gamma_E\zeta(s).
\]
The principal parts at \(s=1\) cancel.
The mean-square estimates recorded in \eqref{eq:P14} give
\[
 \int_{-H}^H|G_1(1/2+it)|^2\,dt
       \ll H\log^4(2H)\qquad(H\ge1).
\]
These are the classical second-moment estimates for \(\zeta'\) and the fourth-moment estimate for \(\zeta\); their use in \eqref{eq:P14} also fixes the logarithmic powers.

Mellin inversion of \(G_1(s)/s\) on \(\Re s=1/2\) gives \(W_1\).
To justify the line shift, start on \(\Re s=2\) and pair with a smooth compactly supported test function of \(\log x\).
The transformed test function decays rapidly on vertical lines, so the contour moves to \(1/2\).
On that line, \(G_1(s)/s\) is square-integrable by the displayed mean-square bound.
With Fourier convention \(\widehat f(t)=\int_{\mathbb R}f(v)e^{-itv}\,dv\), its inverse is
\[
 \mathcal F^{-1}\!\left(\frac{G_1(1/2+it)}{1/2+it}\right)(v)
       =e^{-v/2}W_1(e^v)
\]
almost everywhere. Multiplication by \(e^{v/2}\) recovers the cumulative step function.

Repeat the argument for \eqref{eq:A15} with \(F(t)=G_1(s)/s\).
The two estimates corresponding to \eqref{eq:A16} are
\[
 \int_{|t|>H}|F(t)|^2\,dt\ll H^{-1}\log^4(2H),
 \qquad
 \int_{|t|\le H}|sF(t)|^2\,dt\ll H\log^4(2H).
\]
On the spatial interval of scale \(J\), choose \(H=J/h\).
The low/high frequency decomposition gives
\[
 \sum_{\substack{j,j+h\in I_J}}
       |W_1(j+h)-W_1(j)|^2
       \ll Jh\log^4(2J).
\]
Here integer \(h\) makes the integral of each step-function difference equal to its integer sample sum.
Thus \(D_{I_J}(W_1)\ll J\log^4(2J)\).
Also \(|\operatorname{avg}_{I_J}W_1|^2\ll J\), proving the lemma.
\end{proof}

\begin{corollary}[Finite scalar bounds from residuals through \(3N\)]\label{cor:8.5}
Let \(N_\ell=\lfloor(4/3)^\ell\rfloor\), and suppose \(1\in\mathcal X\).
Write
\[
 \mathcal L_3(N,Q)=
 \inf_{a\in\mathcal O_{N,Q}}\ 
 \max_{\chi\in\mathcal X}\ 
 \max_{1\le h\le3N}
 \frac1{Nh}\sum_{j=0}^{3N-h}
       |w_{\chi,a}(j+h)-w_{\chi,a}(j)|^2,
\]
the left side of \eqref{eq:H9}.
Choose any admissible \(Q_\ell\ge N_\ell\).
For \(X\ge3\), put
\begin{equation}
 \begin{aligned}
 S(X)&=1+\max_{3\le N_\ell\le X}\mathcal L_3(N_\ell,Q_\ell),\\
 |M(X)|+|\psi(X)-X|
       &\ll_{\mathcal X}\sqrt{XS(X)}\log^5(2X).
 \end{aligned}
 \tag{J3}\label{eq:J3}
\end{equation}
The same upper bound holds for
\(\left|\sum_{mn\le X}\mu(m)g(n)\right|\) whenever
\(d_g(J)\le\log^4(2J)\) at every dyadic \(J\le X\).
\end{corollary}

\begin{proof}
Equations~\eqref{eq:H9} and \eqref{eq:J1} bound the quadratic variation of \(M\) on \([2N_\ell,3N_\ell]\cap\mathbb Z\) by
\[
 \ll_{\mathcal X}
   \log(2N_\ell)\sqrt{N_\ell S(X)}.
\]
Except for finitely many initial points, these intervals overlap and cover the positive integers as the scale grows.
Cut them into a disjoint cover, apply the Euclidean triangle inequality to the pieces of each interval under consideration, and sum the geometric scales.
For \(1\le Y\le X\), this gives
\[
 v_\mu(Y)\ll_{\mathcal X}\sqrt{YS(X)}\log(2Y).
\]
Substitute in \eqref{eq:J2}.
The logarithm from that estimate, the logarithm in this variation bound, the two powers from \(\sqrt{d_g(J)}\), and the number of dyadic scales yield the factor \(\log^5(2X)\).

The bound for \(M(X)\) also follows directly from the variation estimate.
For the prime-counting remainder, use Lemma~\ref{lem:8.4} and
\(\mu*g_1=\Lambda-1+2\gamma_E\delta_1\), equivalently \eqref{eq:D12}.
For real \(X\), the floor and the fixed constant contribute \(O(1)\), absorbed by the right side of \eqref{eq:J3}.
\end{proof}

The finite inequality \eqref{eq:J3} permits a separately minimizing coefficient table at each scale.
Its right side is computed from the specified finite interval energies.

\subsection*{Exact dual decomposition of the input norm}

The quantity \(Z_b(X)\) has a finite-dimensional dual formula for every finite coefficient sequence.
For a block \(I_J\), regard \(W=(W(j))_{j\in I_J}\) as a vector in
\(\mathbb C^J\), and define
\[
 (\nabla_hW)_j=W(j+h)-W(j),
 \qquad J\le j\le2J-1-h,\quad 1\le h<J.
\]
Thus \(\nabla_h:\mathbb C^J\to\mathbb C^{J-h}\).
Let
\[
 u_J=J^{-1}(1,\ldots,1),\qquad
 c^{(J)}=(c_j)_{j\in I_J},
 \qquad c_j=B(X/j)-B(X/(j+1)).
\]
In the final block, \(c_j=0\) for \(j>X\).
Adjoints are taken for the standard Hermitian inner product, linear in its first variable.
For \(J=1\), all sums and maxima over \(1\le h<J\) below are zero.

\begin{theorem}[Dual decomposition of the dyadic input norm]\label{thm:8.6}
For every \(X\ge2\) and every finite coefficient sequence,
\begin{equation}
 Z_b(X)=
 \sum_{\substack{J\le X\\J=2^k}}\sqrt J\
 \inf_{\substack{t\in\mathbb C,\ v_h\in\mathbb C^{J-h}\\
        c^{(J)}=tu_J+\sum_{1\le h<J}\nabla_h^*v_h}}
 \left(
 |t|^2+
 \left(\sum_{1\le h<J}\sqrt h\,\lVert v_h\rVert_2\right)^2
 \right)^{1/2}.
 \tag{J4}\label{eq:J4}
\end{equation}
Each infimum is attained.
For each dyadic \(h\) with \(2h\le J\), group the coefficients \(x_I\) from the proof of \eqref{eq:J2} into the vector \(x_{J,h}\), and put
\[
 x_{J,0}=\sum_{j\in I_J}c_j,\qquad
 \mathcal H_J=\{0\}\cup\{h=2^r:2h\le J\}.
\]
The norm of \(x_{J,0}\) is its absolute value. Then
\begin{equation}
 \sum_{\substack{J\le X\\J=2^k}}\sqrt J
       \max_{h\in\mathcal H_J}\lVert x_{J,h}\rVert_2
 \ll Z_b(X)
 \le
 \sum_{\substack{J\le X\\J=2^k}}\sqrt J
       \sum_{h\in\mathcal H_J}\lVert x_{J,h}\rVert_2 .
 \tag{J5}\label{eq:J5}
\end{equation}
\end{theorem}

\begin{proof}
On one block define
\[
 \mathcal N_J(W)=
 \left(
 |\langle W,u_J\rangle|^2+
 \max_{1\le h<J}h^{-1}\lVert\nabla_hW\rVert_2^2
 \right)^{1/2}
 =\sqrt{Jd_g(J)}.
\]
The linear map
\[
 W\longmapsto
 \left(\langle W,u_J\rangle,\
       (h^{-1/2}\nabla_hW)_{1\le h<J}\right)
\]
is injective. Give the second component the maximum of its Euclidean coordinate norms, and combine it with the first component by the Euclidean norm on two nonnegative magnitudes.
This makes the displayed map an isometric embedding for \(\mathcal N_J\).

Extend the linear functional on its image with the same norm to the ambient finite-dimensional space.
The dual of the maximum of Euclidean norms is the sum of those norms.
The outer Euclidean norm is self-dual.
Absorbing \(h^{-1/2}\) into the adjoint coefficient therefore gives the minimum expression in \eqref{eq:J4}.
For complex scalars the original functional is
\(\sum_jc_jW(j)=\langle W,\overline{c^{(J)}}\rangle\).
Conjugating the adjoint decomposition produces the displayed constraint for \(c^{(J)}\), with unchanged norm, because the matrices of \(\nabla_h\) and the vector \(u_J\) are real.

The feasible decomposition set is nonempty: the mean vector and the adjoint of first differences span \(\mathbb C^J\).
The objective is a norm on the finite product space, so its infimum on this closed affine set is attained.
Since the allowed input satisfies \(\mathcal N_J(W)\le\sqrt J\), the block support function acquires the factor \(\sqrt J\).
Values of \(W\) on distinct blocks can be prescribed independently and realized by the single sequence \(g(j)=W(j)-W(j-1)\).
Choose their phases so that the block outputs agree in phase.
The block maxima then add, proving \eqref{eq:J4}, including \(J=1\).

For the upper bound in \eqref{eq:J5}, the Haar expansion used in
\eqref{eq:J2} bounds the constant component by
\(\sqrt J|x_{J,0}|\), and each other component by
\((\sqrt J/2)\lVert x_{J,h}\rVert_2\).

For the lower bound, choose a single dyadic length \(h\) in a block.
On the two halves of each interval \(I\) of cardinality \(2h\), set \(W\) equal to \(z_I\) and \(-z_I\), respectively.
If \(l<h\), only the \(l\) positions adjoining each boundary contribute to \(\nabla_lW\).
If \(l\ge h\), use the squared norm of \(W\) itself.
In both cases,
\[
 \sum_j|\nabla_lW(j)|^2\le8l\sum_I|z_I|^2.
\]
The mean is zero.
Choose \(z\) with norm \(\sqrt{J/8}\) and conjugate phase matching the vector \(x_{J,h}\).
This is admissible and gives output
\(\sqrt{J/8}\lVert x_{J,h}\rVert_2\).
For \(h=0\), use a constant \(W\) of magnitude \(\sqrt J\) with the appropriate phase.
Choose the best scale in each block and align block phases as above.
This proves the lower bound.
\end{proof}

The factor \(\sqrt h\) in \eqref{eq:J4} comes from the denominator \(h\) in the squared difference energy and Euclidean norm duality.
Replacing that denominator by a positive function \(c(h)\) replaces the dual factor by \(\sqrt{c(h)}\).
The resulting scalar bound also depends on the actual coefficient direction \(c^{(J)}\).

\section{Semidefinite bounds for divisor-convolution sums}
\label{sec:9}

Coefficients computed through $N$ determine finite identities for summatory functions through $N^2$. Each endpoint in these identities contributes an indefinite quadratic form. We bound all these forms by one positive semidefinite matrix, subject to a scaling relation under simultaneous dilation of the row and column indices. The minimum trace has order $N(\log N)^{7/2}$. Including the quadratic forms evaluated at the arithmetic coefficient vectors changes the power exponent of the objective to twice the supremum of the real parts of the nontrivial zeta zeros.

\subsection*{Inputs and the finite semidefinite problem}

Let $\mathbf 1(n)=1$, $\delta_1(n)=\mathbf 1_{\{n=1\}}$, $\tau=\mathbf 1*\mathbf 1$, and let $\gamma_E$ denote Euler's constant. Fix an integer $d\geq1$ and real periodic functions $h_2,\ldots,h_d$, each with mean zero over a period. The optional list is empty when $d=1$. Define the inputs, inverse coefficients, and summatory functions by
\begin{equation}
\begin{gathered}
g_0=\delta_1,\qquad g_1(n)=\log n-\tau(n)+2\gamma_E,
\qquad g_j=h_j\quad(2\leq j\leq d),\\
f_j(n)=g_j(n)-\sum_{\substack{a\mid n\\a<n}}f_j(a),\qquad
W_j(t)=\sum_{n\leq t}g_j(n),\qquad A_j(t)=\sum_{n\leq t}f_j(n).
\end{gathered}
\tag{P1}\label{eq:P1}
\end{equation}
Thus $f_j*\mathbf 1=g_j$, and
\[
f_0=\mu,\qquad f_1=\Lambda-\mathbf 1+2\gamma_E\delta_1,
\qquad f_j=\mu*h_j\quad(j\geq2).
\]
In particular, $A_0(y)=M(y)$ and $A_1(y)=\psi(y)-\lfloor y\rfloor+2\gamma_E$ for $y\geq1$. A basis of the mean-zero periodic functions of any fixed period gives a simultaneous treatment of all such inputs. The ensuing summatory bounds are uniform when the sum of the absolute values of the basis coefficients is bounded.

The divisor hyperbola formula and Stirling's formula give
\[
W_1(t)=O(\sqrt t),\qquad W_j(t)=O(1)\quad(j\ne1,\ t\geq1).
\]
Indeed,
\[
\sum_{n\leq t}\tau(n)=t\log t+(2\gamma_E-1)t+O(\sqrt t),
\]
and these main terms cancel against $\sum_{n\leq t}\log n+2\gamma_E\lfloor t\rfloor$. Here $2\gamma_E$ in $g_1$ is a constant arithmetic function, whose inverse under convolution with $\mathbf 1$ is $2\gamma_E\delta_1$.

For an integer $N\geq3$, set
\[
Z=N+\tfrac12,\qquad L=\log(2N),\qquad
X_N=\{k+\tfrac12:1\leq k\leq N^2,\ k\in\mathbb Z\}.
\]
Unless a different dimension is specified, vectors and matrices in this section are indexed by $1\leq a,b\leq N$. Put
\begin{equation}
\begin{gathered}
u_j(a)=f_j(a),\qquad p_a=a^{-1},\qquad r_a=\{Z/a\},\\
w_{jx}(a)=W_j(x/a),\qquad F_x(a,b)=\{x/(ab)\},
\qquad H_x=xpp^{\mathsf T}-F_x.
\end{gathered}
\tag{P2}\label{eq:P2}
\end{equation}
Braces denote fractional parts. The vectors $w_{jx}$ use only the input sums $W_j$. For example, $W_1$ is obtained from a logarithm of a factorial and a divisor summatory function.

Equip the real symmetric matrices with the inner product $\langle B,D\rangle=\operatorname{tr}(BD)$. Let $\mathcal S_N$ be the linear subspace defined by
\[
mD_{ma,mb}=D_{ab}\qquad(m,a,b\in\mathbb N,\ ma,mb\leq N).
\]
For a real symmetric $R\succeq I$, define
\begin{equation}
\begin{aligned}
C_N(R)=\min_{D\in\mathcal S_N}\ &\langle R,D\rangle,\\
\text{subject to }\quad
&D\succeq rr^{\mathsf T},\qquad D\succeq F_x,\qquad D\succeq-F_x,\\
&\begin{pmatrix}D&w_{jx}\\w_{jx}^{\mathsf T}&\operatorname{tr}D\end{pmatrix}\succeq0
\qquad(x\in X_N,\ 0\leq j\leq d).
\end{aligned}
\tag{P3}\label{eq:P3}
\end{equation}
The objective assigns the value $\operatorname{tr}(RD)$ to a feasible matrix $D$. For
\[
R_*=I+\sum_{j=0}^d u_ju_j^{\mathsf T},
\]
this value is $\operatorname{tr}D+\sum_j u_j^{\mathsf T}Du_j$. Thus $C_N(I)$ minimizes the trace, and $C_N(R_*)$ also charges the quadratic forms evaluated at the arithmetic coefficients. Both minima use the same feasible matrices.

\begin{theorem}[Trace and coefficient-weighted objectives]\label{thm:9.1}
Write
\[
\Theta=\sup\{\Re\rho:\zeta(\rho)=0,\ 0<\Re\rho<1\},
\qquad V(t)=(\log t)^{3/5}(\log\log t)^{-1/5}\quad(t\geq3).
\]
For the fixed input list, there is a constant $c>0$ such that
\begin{equation}
\begin{gathered}
C_N(I)\asymp NL^{7/2},\\
\max_{\substack{0\leq j\leq d\\1\leq y\leq N^2}}|A_j(y)|
\ll C_N(R_*)\ll N^2\exp\{-cV(N)\},
\end{gathered}
\tag{P4}\label{eq:P4}
\end{equation}
and
\begin{equation}
\lim_{N\to\infty}\frac{\log C_N(R_*)}{\log N}=2\Theta,
\qquad
\lim_{N\to\infty}\frac{\log(C_N(R_*)/C_N(I))}{\log N}=2\Theta-1.
\tag{P5}\label{eq:P5}
\end{equation}
The implied constants may depend on the fixed inputs. Adding finitely many mean-zero periodic inputs preserves the power exponents in \eqref{eq:P5}.
\end{theorem}

\subsection*{The dual problem and the finite summatory identity}

Enumerate $rr^{\mathsf T}$ and all the matrices $\pm F_x$ as $B_i$, and write $\ell=(j,x)$, $w_\ell=w_{jx}$. The dual of \eqref{eq:P3} is
\begin{equation}
\begin{aligned}
C_N(R)=\max\ &\left\{\sum_i\langle Y_i,B_i\rangle
-2\sum_\ell b_\ell^{\mathsf T}w_\ell\right\},\\
&Y_i\succeq0,\qquad
\begin{pmatrix}P_\ell&b_\ell\\b_\ell^{\mathsf T}&q_\ell\end{pmatrix}\succeq0,\\
&R-\sum_iY_i-\sum_\ell(P_\ell+q_\ell I)\in\mathcal S_N^\perp.
\end{aligned}
\tag{P6}\label{eq:P6}
\end{equation}
The last condition sets the coefficient of $D$ in the Lagrangian perpendicular to $\mathcal S_N$. A sufficiently large multiple of $\operatorname{diag}(1/a)$ satisfies every primal inequality strictly. Moreover, $D\succeq0$ and $\langle R,D\rangle\geq\operatorname{tr}D$, so feasible sublevel sets are bounded and closed. Slater's theorem gives strong duality and attainment. Strict dual feasibility follows by assigning sufficiently small positive identity multiples to the matrix variables and placing the remaining positive definite part of $R$ in one $Y_i$.

If the input data and $R$ are computable, the common value can be enclosed to any prescribed precision. To see this, eliminate that $Y_i$ from the dual equality and use rational bases of $\mathcal S_N$ and $\mathcal S_N^\perp$. Strictly feasible points can be densely enumerated on each side; strict positive definiteness of computable matrices can be certified to finite precision. Primal upper bounds and dual lower bounds then close the requested gap. This argument supplies a computable enclosure procedure.

Let $u=u_0$, and write $f^{[N]}(n)=f(n)\mathbf 1_{\{n\leq N\}}$. The convolution
\[
(\mu-\mu^{[N]})*(f_j-f_j^{[N]})*\mathbf 1
\]
vanishes for $n\leq N^2$, since two factors greater than $N$ have product at least $(N+1)^2$. Expanding and summing gives, for $x\in X_N$,
\begin{equation}
\begin{aligned}
A_j(x)&=A_j(\min(x,N))+u^{\mathsf T}w_{jx}-u^{\mathsf T}H_xu_j,\\
Zp^{\mathsf T}u_j&=W_j(Z)+r^{\mathsf T}u_j.
\end{aligned}
\tag{P7}\label{eq:P7}
\end{equation}
The second identity is $\sum_{a\leq N}f_j(a)\lfloor Z/a\rfloor=W_j(Z)$. For $j=0$, the first is the quadratic Mertens identity of Huxley and Watt~\cite{HuxleyWatt2018}.

Every feasible $D$ satisfies
\[
|u^{\mathsf T}F_xu_j|^2\leq(u^{\mathsf T}Du)(u_j^{\mathsf T}Du_j),
\qquad |u^{\mathsf T}w_{jx}|^2\leq(u^{\mathsf T}Du)\operatorname{tr}D,
\qquad |r^{\mathsf T}u_j|^2\leq u_j^{\mathsf T}Du_j.
\]
For the first inequality, replace $D$ by $D+\epsilon I$, conjugate $-D\preceq F_x\preceq D$ by the inverse square root, and let $\epsilon\downarrow0$. The other two follow from the block constraint and $D\succeq rr^{\mathsf T}$. Since $x/Z^2\leq1$, $W_0(Z)=1$, $W_j(Z)\ll\sqrt N$, and $\sum_{a\leq N}|f_j(a)|\ll NL$, \eqref{eq:P7} yields
\[
\max_{\substack{0\leq j\leq d\\1\leq y\leq N^2}}|A_j(y)|\ll NL+C_N(R_*).
\]
The following trace lower bound will absorb $NL$.

\subsection*{Singular-value sums of the continuous and sampled kernels}

For a compact operator $B$, let $s_1(B)\geq s_2(B)\geq\cdots$ be its singular values and put $\|B\|_{(k)}=\sum_{\nu\leq k}s_\nu(B)$. For a finite matrix, $\|B\|_*$ denotes the sum of all singular values. Let $K$ be the integral operator on $L^2(0,1)$ with kernel $K(x,y)=\{1/(xy)\}$, and define the $m\times m$ sampled matrix by
\[
m=\lfloor\sqrt N\rfloor,\qquad
K_N(a,b)=\{Z/(ab)\}\quad(1\leq a,b\leq m).
\]
The kernel studied by Watt is $1/2-K(x,y)$~\cite{WattI2019,WattII2023}.

\begin{theorem}[Singular-value sums of the fractional-part operator]\label{thm:9.2}
As $k,m\to\infty$,
\begin{equation}
\|K\|_{(k)}\asymp(\log k)^{9/4},
\qquad \|K_N\|_*\asymp m(\log m)^{9/4}.
\tag{P8}\label{eq:P8}
\end{equation}
The same orders hold for the positive eigenvalues and for the absolute values of the negative eigenvalues separately. In the continuous case, take the first $k$ values of the chosen sign in decreasing order. The corresponding conclusions hold after replacing the kernel or sampled matrix by $1/2$ minus that kernel or matrix.
\end{theorem}

\begin{proof}
\emph{Fourier representation.}
The change of variable $x=e^{-v}$ defines the unitary map $f\mapsto e^{-v/2}f(e^{-v})$ from $L^2(0,1)$ to $L^2(0,\infty)$. The transformed operator has Hankel kernel $\phi(v+w)$, where
\[
\phi(u)=\mathbf 1_{\{u\geq0\}}e^{-u/2}\{e^u\}.
\]
Use the convention $\widehat\phi(t)=\int_{\mathbb R}\phi(u)e^{-itu}\,du$. With $s=1/2+it$,
\begin{equation}
\widehat\phi(t)=\int_0^\infty\phi(u)e^{-itu}\,du
=\frac1{s-1}-\frac{\zeta(s)}s,
\qquad
i\widehat\phi'(t)=\frac1{(s-1)^2}+\frac{\zeta'(s)}s-\frac{\zeta(s)}{s^2}.
\tag{P9}\label{eq:P9}
\end{equation}
Integrating $\lfloor x\rfloor$ first gives the first identity for $\Re s>1$, and analytic continuation gives it for $\Re s>0$. Exponential decay of $\phi$ permits differentiation.

The fractional-moment bounds of Heap, Radziwi\l\l\ and Soundararajan~\cite[Theorem~1]{HeapRadziwillSound2019}, together with Heap and Soundararajan~\cite[Corollary~1]{HeapSound2022}, give, for $U\geq3$,
\begin{equation}
\begin{aligned}
\int_U^{2U}|\zeta(1/2+it)|\,dt&\asymp U(\log U)^{1/4},\\
\int_U^{2U}|\zeta(1/2+it)|^{2j}\,dt&\ll U(\log U)^{j^2}\qquad(j=1,2).
\end{aligned}
\tag{P10}\label{eq:P10}
\end{equation}
The functional equation makes $e^{i\vartheta(t)}\zeta(1/2+it)$ real, with $\vartheta'(t)=\tfrac12\log(t/(2\pi))+O(1/t)$. Differentiating this real function and taking squared absolute values gives $|\zeta'(s)|\geq|\vartheta'(t)|\,|\zeta(s)|$. Consequently, \eqref{eq:P9}--\eqref{eq:P10}, summed over dyadic intervals, imply for large $T$
\begin{equation}
\begin{gathered}
\int_{-T}^T|\widehat\phi(t)|\,dt\ll(\log T)^{5/4},\qquad
\int_1^T|\widehat\phi'(t)|\,dt\gg(\log T)^{9/4},\\
\int_{|t|>T}|\widehat\phi(t)|^2\,dt\ll\frac{\log T}{T}.
\end{gathered}
\tag{P11}\label{eq:P11}
\end{equation}

\emph{Continuous upper bound.}
Set $A=8\log k$ and $T=k^4$. Removing the kernel outside $[0,A]^2$ incurs Hilbert--Schmidt error $O(e^{-A/2})$. Inside that square, truncate the Fourier representation to $|t|\leq T$. Plancherel and \eqref{eq:P11} bound this second error by $O((A\log T/T)^{1/2})$: at fixed $u=v+w$, the integration weight is at most $A$. Multiplying either Hilbert--Schmidt error by $\sqrt k$ bounds its contribution to the first $k$ singular values. The truncated kernel is an integral of rank-one kernels
\[
\mathbf 1_{[0,A]}(v)e^{itv}\mathbf 1_{[0,A]}(w)e^{itw},
\]
each of trace norm $A$. Its trace norm is at most $(A/(2\pi))\int_{-T}^T|\widehat\phi(t)|\,dt\ll(\log k)^{9/4}$.

\emph{Continuous lower bound.}
Keep $A=8\log k$ and now put $T=k/A$. Choose a real orthonormal eigenbasis $e_\nu$ with eigenvalues $\lambda_\nu$, including a basis of the kernel if necessary. For $z_t(v)=\mathbf 1_{[0,A]}(v)e^{-itv}$,
\begin{equation}
\begin{aligned}
&\int_1^T\left|\int_0^A\int_0^A
\phi(v+w)e^{-it(v+w)}\,dv\,dw\right|\frac{dt}{2\pi}\\
&\hspace{1cm}\leq\sum_\nu|\lambda_\nu|
\int_1^T|\langle z_t,e_\nu\rangle|^2\frac{dt}{2\pi}
\leq\|K\|_{(k)}.
\end{aligned}
\tag{P12}\label{eq:P12}
\end{equation}
Each integrated weight is at most one by Plancherel. Parseval gives their sum as $A(T-1)/(2\pi)\leq k$, so the final inequality is the variational inequality for the sum of the first $k$ singular values. Extending the double integral to the positive quadrant gives $i\widehat\phi'(t)$. The difference is $O((1+A)e^{-A/2})$, and its integral over $1\leq t\leq T$ tends to zero. The second bound in \eqref{eq:P11} proves the lower bound.

\emph{Passage to the grid.}
Let $B_m$ be the step kernel taking the value $K_N(a,b)$ on the cell $((a-1)/m,a/m]\times((b-1)/m,b/m]$. Its nonzero singular values are those of $K_N/m$. Put $\delta=m^{-1/6}$. Since $Z/m^2=1+O(1/m)$, for $x,y\geq\delta$,
\[
\left|\frac1{xy}-\frac Z{\lceil mx\rceil\lceil my\rceil}\right|
\ll\frac1{m\delta^3}\ll m^{-1/2}.
\]
For fixed $y$, the derivative in $x$ of $1/(xy)$ has absolute value at least one, and its range on this square is contained in $[1,m^{1/3}]$. Thus points whose reciprocal argument lies within $O(m^{-1/2})$ of an integer occupy length $O(m^{-1/6})$. Including the two edge strips gives $\|K-B_m\|_{\mathrm{HS}}\ll m^{-1/12}$. Taking $k=\lfloor m^{1/12}\rfloor$ and using $\|K-B_m\|_{(k)}\leq\sqrt k\|K-B_m\|_{\mathrm{HS}}$ yields $\|K_N\|_*\gg m(\log m)^{9/4}$.

Let $P_m$ be the orthogonal projection onto functions constant on the $m$ grid intervals. The kernel of $P_mKP_m$ is the closest grid step kernel in Hilbert--Schmidt norm. The same argument therefore gives $\|P_mKP_m\|_*\gg(\log m)^{9/4}$. Each diagonal entry in the normalized indicator basis lies between $0$ and $1/m$, so $|\operatorname{tr}(P_mKP_m)|\leq1$. Its positive eigenvalue sum and its negative absolute eigenvalue sum are consequently both $\gg(\log m)^{9/4}$. The min--max principle transfers these lower bounds to the first $m$ eigenvalues of each sign of $K$.

\emph{Discrete upper bound.}
Truncated Perron inversion on $s=1/2+it$ gives
\[
\{Z/(ab)\}=-\frac1{2\pi}\int_{-N^{40}}^{N^{40}}
\frac{\zeta(s)}s Z^s a^{-s}b^{-s}\,dt+O(N^{-8}).
\]
The uniform error is justified below in \eqref{eq:P16}. The rank-one matrix in the integrand has trace norm $\sum_{a\leq m}1/a$. Hence \eqref{eq:P10} bounds the total trace norm by $O(\sqrt N L^{1+5/4})=O(m(\log m)^{9/4})$. The trace bound $|\operatorname{tr}K_N|\leq m$ gives both signs. Finally, adding a constant kernel changes the relevant sums by $O(1)$ in the continuous case and $O(m)$ in the sampled case, including the sums for either sign.
\end{proof}

\begin{corollary}[Floor-matrix eigenvalues after the leading positive value]\label{cor:9.3}
Let $A=(\lfloor m^2/(ab)\rfloor)_{a,b\leq m}$, with eigenvalues $\lambda_1\geq\cdots\geq\lambda_m$, and put $t_+=\max(t,0)$. Uniformly for sufficiently large $k$ and all $m>k$,
\[
\sum_{i=2}^{k+1}(\lambda_i)_+
\asymp\sum_{i=1}^k(-\lambda_{m+1-i})_+
\asymp m(\log k)^{9/4}.
\]
\end{corollary}
\begin{proof}
Set $N=m^2$. If $k\leq m^{1/12}$, the preceding grid approximation changes each sum of the first $k$ singular values by $O(m^{-1/24})$ after division by $m$. The same error bound applies to the first $k$ eigenvalues of either sign: each such sum is a supremum of traces of compressions of $K$ or $-K$ to subspaces of dimension at most $k$, so its change is bounded by $\sqrt k\|K-B_m\|_{\mathrm{HS}}$. For $m^{1/12}<k\leq m$, monotonicity and \eqref{eq:P8} give the same order. With $p=(1/a)_{a\leq m}$,
\[
A=(m^2+\tfrac12)pp^{\mathsf T}-K_N.
\]
Rank-one interlacing changes the indicated sums, after omitting the first positive eigenvalue, by at most $O(\|K_N\|_{\mathrm{op}})=O(m)$.
\end{proof}

\begin{corollary}[Trace lower bound imposed by dilation]\label{cor:9.4}
If $D\in\mathcal S_N$ and $D\succeq rr^{\mathsf T}$, then $\operatorname{tr}D\gg NL^{7/2}$.
\end{corollary}
\begin{proof}
Let $D_m$ be the compression to the first $m=\lfloor\sqrt N\rfloor$ indices. For $b\leq m$, dilation gives $D_m=b(D_{ab,cb})_{a,c\leq m}$. If $k_b$ is the $b$th column of $K_N$, then $bk_bk_b^{\mathsf T}\preceq D_m$. Thus $k_b=D_m^{1/2}v_b$ for some $\|v_b\|_2\leq b^{-1/2}$: $k_b$ vanishes on the nullspace of $D_m$, and the inverse square root is taken on its orthogonal complement. The Hilbert--Schmidt product inequality gives
\begin{equation}
\|K_N\|_*\leq(\operatorname{tr}D_m)^{1/2}
\left(\sum_{b\leq m}\frac1b\right)^{1/2}.
\tag{P13}\label{eq:P13}
\end{equation}
Square the lower bound in \eqref{eq:P8} and use $\operatorname{tr}D_m\leq\operatorname{tr}D$.
\end{proof}

\subsection*{A matrix satisfying every endpoint constraint}

Let $G_j$ be the Dirichlet series of $g_j$. Then
\[
G_0=1,\qquad G_1=-\zeta'-\zeta^2+2\gamma_E\zeta,
\qquad G_j(s)=\sum_{n\geq1}h_j(n)n^{-s}\quad(j\geq2).
\]
Both the double and simple poles in $G_1$ cancel. The series of a mean-zero periodic function is holomorphic in $\Re s>0$. If its period is $q$, grouping terms by $\gcd(n,q)$ and expanding functions on the resulting reduced residue classes expresses it as a fixed finite linear combination of $b^{-s}L(s,\chi)$. Convexity and Cauchy's estimate therefore give
\[
|G_j(\sigma+it)|+|\zeta(\sigma+it)|\ll_\epsilon |t|^{1/2+\epsilon}
\quad(|t|\geq2,\ 1/2\leq\sigma\leq2).
\]
For $U\geq3$ and $s=1/2+it$, the required mean bounds are
\begin{equation}
\begin{gathered}
\int_U^{2U}\sum_j|G_j(s)|\,dt\ll U(\log U)^{3/2},\\
\int_U^{2U}\left(\sum_j|G_j(s)|\right)^2dt\ll U(\log U)^4,
\qquad
\int_U^{2U}|G_j(s)|^4dt\ll U(\log U)^4\quad(j\geq2).
\end{gathered}
\tag{P14}\label{eq:P14}
\end{equation}
The last estimate follows from Topacogullari's fourth-moment theorem at fixed conductor~\cite[Theorem~1.1]{Topacogullari2021}; the finite Euler factors for imprimitive characters are bounded on this line. The first two estimates follow from \eqref{eq:P10} and
\[
\int_U^{2U}|\zeta'(1/2+it)|^2dt\ll U(\log U)^3.
\]
For completeness, apply the truncation formula of Titchmarsh~\cite[Theorem~4.11, p.~77]{Titchmarsh1986}, also reproduced in~\cite[(1.13), p.~75]{MontgomeryVaughan1974}, with a sum of length $\lceil4U\rceil$. On circles of radius $1/\log U$ about the points $1/2+it$, the main term after that sum and its error are $O(U^{-1/2})$. Cauchy's estimate differentiates these terms with at most a factor $O(\log U)$. The differentiated finite sum has mean square
\[
\ll U\sum_{n\leq4U+1}\frac{(\log n)^2}{n}\ll U(\log U)^3
\]
by the Dirichlet-polynomial mean-value theorem~\cite[Corollary~3, (1.11)]{MontgomeryVaughan1974}.

Set $T=N^{40}$, $s=1/2+it$, and $b_t=(a^{-s})_{a\leq N}$. Define a positive measure and a real symmetric matrix by
\begin{equation}
\begin{gathered}
d\omega(t)=\mathbf 1_{\{|t|\leq T\}}
\left(L^{5/4}(1+|\zeta(s)|)+\sum_{j=0}^d|G_j(s)|\right)\frac{dt}{1+|t|},\\
B=\operatorname{diag}(1/a)+\Re\int b_tb_t^*\,d\omega(t),
\qquad D=c_0NB.
\end{gathered}
\tag{P15}\label{eq:P15}
\end{equation}
Here $b_t^*$ is the conjugate transpose. Equations~\eqref{eq:P10} and \eqref{eq:P14} give $\|\omega\|\asymp L^{5/2}$. The identity $m(ma)^{-s}(mb)^{-\bar s}=a^{-s}b^{-\bar s}$ implies $B\in\mathcal S_N$, and
\[
\operatorname{tr}B=(1+\|\omega\|)\sum_{a\leq N}\frac1a\asymp L^{7/2}.
\]

\begin{lemma}[A matrix satisfying all endpoint constraints]\label{lem:9.5}
For a sufficiently large $c_0$, depending only on the fixed input list, the matrix in \eqref{eq:P15} satisfies every constraint in \eqref{eq:P3}.
\end{lemma}
\begin{proof}
Uniformly for arguments $y$ of the forms $x/(ab)$, $Z/a$, and $x/a$ that occur here,
\begin{equation}
\{y\}=-\frac1{2\pi}\int_{-T}^T\zeta(s)y^s\frac{dt}s+O(N^{-8}),
\qquad
W_j(y)=\frac1{2\pi}\int_{-T}^TG_j(s)y^s\frac{dt}s+O(N^{-8}).
\tag{P16}\label{eq:P16}
\end{equation}
Indeed, $y\leq2N^2$, and its distance from every integer is at least $1/(2N^2)$. On $\Re s=2$, the truncated Perron error is $O(N^8/T)$: for $n\asymp y$, the denominator satisfies $|\log(y/n)|\gg N^{-4}$, while the absolute Dirichlet series converge; the other terms satisfy the same bound. This is an application of the truncated formula in~\cite[Lemma~3.12, pp.~60--61]{Titchmarsh1986}. Moving to $\Re s=1/2$ incurs horizontal errors $O_\epsilon(N^4T^{-1/2+\epsilon})$. Only the zeta integral crosses a pole, with residue $y$, giving the first formula. These estimates also cover $y<1$.

For a real vector $v$, write $Q(v)=v^{\mathsf T}Bv$. The errors in \eqref{eq:P16} produce linear errors $O(N^{-8}\sqrt N\|v\|_2)$ and quadratic errors $O(N^{-7}\|v\|_2^2)$. Since $Q(v)\geq\|v\|_2^2/N$, they are absorbed in
\begin{equation}
\begin{aligned}
|v^{\mathsf T}F_xv|&\ll NQ(v),\\
|r^{\mathsf T}v|^2&\ll
N\left(\int_{-T}^T\frac{|\zeta(s)|}{1+|t|}\,dt\right)L^{-5/4}Q(v)
+N^{-10}Q(v)\ll NQ(v),\\
|w_{jx}^{\mathsf T}v|^2&\ll N^2(1+\|\omega\|)Q(v).
\end{aligned}
\tag{P17}\label{eq:P17}
\end{equation}
For the first inequality, $|(b_t^{\mathsf T}v)^2|=|b_t^{\mathsf T}v|^2$. For the last two, use Cauchy--Schwarz with measures $|\zeta(s)|dt/(1+|t|)$ and $|G_j(s)|dt/(1+|t|)$, respectively. Since $D=c_0NB$ and $\operatorname{tr}D\asymp c_0N(1+\|\omega\|)L$, a sufficiently large $c_0$ makes the last bound at most $(\operatorname{tr}D)(v^{\mathsf T}Dv)$. Thus $D-w_{jx}w_{jx}^{\mathsf T}/\operatorname{tr}D\succeq0$, giving the final block constraint, and the first two bounds give the remaining constraints.
\end{proof}

Corollary~\ref{cor:9.4} and Lemma~\ref{lem:9.5} prove the first assertion in \eqref{eq:P4}. They also absorb the term $NL$ following \eqref{eq:P7}, since $C_N(I)\leq C_N(R_*)$.

\subsection*{Evaluation at the arithmetic coefficient vectors}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:9.1}]
Let
\[
P_j(t)=\sum_{n\leq N}f_j(n)n^{-1/2-it}.
\]
Because $|f_j(n)|\ll\tau(n)+\log(2n)$, the diagonal part of \eqref{eq:P15} contributes $O(NL^C)$ to the objective. Throughout this proof, $C$ denotes a fixed positive exponent that may increase from line to line. Therefore
\[
C_N(R_*)\ll NL^C+N\sum_{j=0}^d\int|P_j(t)|^2\,d\omega(t).
\]

\emph{Large heights.}
For $1\leq U\leq T$,
\begin{equation}
\int_{U\leq|t|\leq T}|P_j(t)|^2\,d\omega(t)
\ll L^C(1+N/\sqrt U).
\tag{P18}\label{eq:P18}
\end{equation}
On $Y\leq|t|\leq2Y$, the squared integral of $(1+|t|)d\omega/dt$ is $O(YL^C)$ by \eqref{eq:P10} and \eqref{eq:P14}. The coefficient of $n^{-it}$ in $P_j(t)^2$ is $O(L^2\tau_4(n)/\sqrt n)$, where $\tau_r=\mathbf 1^{*r}$. The inequality $\tau_4(n)^2\leq\tau_{16}(n)$ can be checked prime by prime: two distributions of a prime exponent into four parts can be realized as the row and column sums of a nonnegative integral $4\times4$ matrix. The Dirichlet-polynomial mean-value theorem consequently gives
\[
\int_{Y\leq|t|\leq2Y}|P_j(t)|^4dt\ll(Y+N^2)L^C.
\]
Cauchy--Schwarz combines these estimates, and summation over dyadic height intervals proves \eqref{eq:P18}.

\emph{Small heights and the unconditional bound.}
The Korobov--Vinogradov estimates for the prime number theorem and the Mertens function give
\[
|A_j(y)|\ll y\exp\{-c_1V(y)\}\qquad(j=0,1,\ y\geq3).
\]
For precise versions, see Johnston and Yang~\cite[Theorem~1.4, (1.7)]{JohnstonYang2022} and Lee and Leong~\cite[Theorem~1.1, (11)]{LeeLeong2026}; their logarithmic prefactors are absorbed by reducing $c_1$. For $j\geq2$, the hyperbola identity is
\[
A_j(y)=\sum_{b\leq\sqrt y}h_j(b)M(y/b)
+\sum_{a\leq\sqrt y}\mu(a)W_j(y/a)
-M(\sqrt y)W_j(\sqrt y).
\]
Since $W_j=O(1)$, the same bound follows after a further reduction of $c_1$. In $P_j$, use absolute values through $\sqrt N$ and partial summation thereafter. This gives
\[
|P_j(t)|\ll(1+|t|)\sqrt N\exp\{-c_2V(N)\}.
\]
Take $U=\exp(c_2V(N)/2)$. This estimate below $U$, together with \eqref{eq:P18} above $U$, proves the last inequality in \eqref{eq:P4} after adjusting the positive constant in the exponential.

\emph{Upper power exponent.}
When $\Theta=1$, \eqref{eq:P4} suffices. Suppose $\Theta<1$ and fix $\Theta<\sigma<1$. Uniformly in the strip $\sigma\leq\Re s\leq3$ at large height, the functions $\zeta(s)$, $1/\zeta(s)$ and $\zeta'(s)/\zeta(s)$ are $|\Im s|^{o(1)}$. Here is the needed argument. Center a disk at $2+it$ whose left edge lies strictly between $\Theta$ and $\sigma$, and choose a branch of $\log\zeta$ there. Polynomial growth and Borel--Carath\'eodory bound its absolute value by $O_\sigma(\log|t|)$ on a slightly smaller disk. On the concentric disk of radius $1/2$ it is bounded. The three-circles theorem on an intermediate disk then gives $O_\sigma((\log|t|)^\lambda)$ for some $\lambda<1$. Leave the final radius slightly larger than $2-\sigma$ and apply Cauchy's estimate to the derivative. Exponentiating gives the assertions for $\zeta$ and its reciprocal.

For $j\geq2$, the fourth-moment bound in \eqref{eq:P14} also holds on the fixed line $\Re s=\sigma$. To see this, integrate $G_j(w)e^{(w-z)^2}/(w-z)$ between the lines $\Re w=1/2$ and $\Re w=2$, where $z=\sigma+it$. The residue at $w=z$ and the bounded right-line integral give
\[
|G_j(\sigma+it)|^4\ll_\sigma
1+\int_{\mathbb R}e^{-(v-t)^2}|G_j(1/2+iv)|^4\,dv.
\]
Integration in $t$, \eqref{eq:P14}, and the Gaussian tails establish the assertion.

The Dirichlet series of $f_j$ is $F_j(s)=G_j(s)/\zeta(s)$, holomorphic in $\Re s\geq\sigma$; at $s=1$ the reciprocal of zeta has a zero. Put $E_j(t)=1$ for $j=0,1$, and $E_j(t)=1+|G_j(\sigma+it)|$ for $j\geq2$. For $|t|\leq T$, apply Perron's formula to
\[
F_j(1/2+it+w)\frac{Z^w}{w}
\]
with height $T'=N^{100}$ and move the line from $\Re w=2$ to $\Re w=\sigma-1/2$. The result is
\begin{equation}
|P_j(t)|\ll_\sigma N^{\sigma-1/2+o(1)}
\int_{-T'}^{T'}E_j(t+v)\frac{dv}{1+|v|}+O(N^{-8}).
\tag{P19}\label{eq:P19}
\end{equation}
The half-integer cutoff gives truncation error $O(N^3/T')$. On the horizontal edges, the height is comparable to $T'$. Convexity for $G_j$ and the reciprocal bound in the zero-free half-plane give the sufficient error $O(N^2(T')^{-1/2+o(1)})$. For $j=1$, use $F_1=-\zeta'/\zeta-\zeta+2\gamma_E$.

Denote the integral in \eqref{eq:P19} by $I_j(t)$. Moving the fourth power inside by H\"older costs $O(L^3)$. The convolution estimate
\[
\int_{\mathbb R}\frac{dt}{(1+|t|)(1+|u-t|)}
\ll\frac{\log(2+|u|)}{1+|u|}
\]
and the fourth moments of $E_j$ through height $T+T'$ give
\[
\int_{-T}^T I_j(t)^4\frac{dt}{1+|t|}\ll_\sigma L^C.
\]
Combining this with the squared-density estimate used for \eqref{eq:P18} yields
\[
\int|P_j(t)|^2\,d\omega(t)\ll_\sigma N^{2\sigma-1+o(1)}.
\]
Thus $C_N(R_*)\ll_\sigma N^{2\sigma+o(1)}$.

\emph{Lower bound at every large scale.}
Fix a nontrivial zero $\rho$ with $\Re\rho=\beta>0$, of multiplicity $b$. Choose a sufficiently large integer $B_0$ and define
\[
J(s)=\frac{s(s-1)\zeta(s)}{(s-\rho)^b(s+2)^{B_0}},
\qquad
j(v)=\frac1{2\pi i}\int_{\Re s=2}J(s)e^{sv}\,ds.
\]
The numerator cancels both the zeta pole and the selected zero in this expression, so $J$ is holomorphic in $\Re s\geq-1$. Choose $B_0$ to dominate the polynomial growth in $-1\leq\Re s\leq2$. Shifting to the right for $v<0$ and to $\Re s=-1$ for $v\geq0$ gives $j(v)=0$ for $v<0$ and $j(v)=O_\rho(e^{-v})$ for $v\geq0$. With $Y=N^2$, absolute convergence gives
\begin{equation}
\begin{aligned}
\int_0^\infty j(v)M(Ye^{-v})\,dv
&=\frac1{2\pi i}\int_{\Re s=2}
\frac{(s-1)Y^s}{(s-\rho)^b(s+2)^{B_0}}\,ds\\
&=Y^\rho P_\rho(\log Y)+O_\rho(Y^{\beta/2}).
\end{aligned}
\tag{P20}\label{eq:P20}
\end{equation}
The second line follows by moving to $\Re s=\beta/2$. The polynomial $P_\rho$ has degree $b-1$ and leading coefficient
\[
\frac{\rho-1}{(b-1)!(\rho+2)^{B_0}}\ne0.
\]
The absolute value of the left side is at most $\|j\|_1\max_{y\leq Y}|M(y)|$. Hence \eqref{eq:P4} gives $C_N(R_*)\gg_\rho N^{2\beta}$ for all sufficiently large $N$. Take the supremum over $\beta$, and let $\sigma\downarrow\Theta$ in the upper bound, to obtain \eqref{eq:P5}.
\end{proof}

Equations~\eqref{eq:P8} and \eqref{eq:P13} determine the trace objective before the coefficient vectors enter it. Equation~\eqref{eq:P5} shows that
\[
C_N(R_*)/C_N(I)=N^{o(1)}
\]
is equivalent to the Riemann hypothesis. The exponent concerns the joint objective, whose input list includes $f_0=\mu$. An individual quotient $G_j/\zeta$ may have cancellations between numerator and denominator zeros.

\subsection*{Frequency packets and individual eigenvalues}

In the second version of his manuscript, Watt conjectures that the characteristic numbers of the kernel $1/2-K$ satisfy
\[
|\lambda_n^{\mathrm W}|\sim c_0n(\log n)^{-3/2}
\]
for a positive constant $c_0$~\cite[\S7.3, (7.17)]{WattII2023}. His characteristic numbers are reciprocals of the nonzero operator eigenvalues and are ordered by increasing absolute value. The conjecture would give singular-value sums of order $(\log n)^{5/2}$, as stated in its \S7.4. This is incompatible with the upper bound in \eqref{eq:P8}. We now determine the logarithmic exponent for each eigenvalue sequence.

\begin{theorem}[Decay of the positive and negative eigenvalue sequences]\label{thm:9.6}
For either the operator with kernel $K(x,y)$ or the operator with kernel $1/2-K(x,y)$, let $\alpha_n^+$ be its positive eigenvalues in decreasing order and $\alpha_n^-$ the absolute values of its negative eigenvalues in decreasing order. Then
\begin{equation}
\alpha_n^\pm=\frac{(\log n)^{5/4+o(1)}}n,
\qquad |\lambda_n^{\mathrm W}|=n(\log n)^{-5/4+o(1)}.
\tag{P8a}\label{eq:P8a}
\end{equation}
Here $o(1)\to0$ as $n\to\infty$, separately for either sign.
\end{theorem}

\begin{proof}
A rank-one perturbation places each eigenvalue of either sign between the corresponding values with indices shifted by at most one. Accounting also for reversal of sign, it is enough to treat $K$. Use the same symbol for its unitarily equivalent Hankel operator with kernel $\phi(v+w)$ on $L^2(0,\infty)$.

\emph{Upper bound by three frequency ranges.}
Put $\ell=\log n$ and $A=8\ell$. Cutting the kernel to $[0,A]^2$ gives operator-norm error $O(n^{-4})$. Split the Fourier integral at
\[
T_0=n/\ell^3,\qquad T_1=n\ell^3.
\]
For $|t|\leq T_0$ and $0\leq v\leq A$, replace $e^{itv}$ by its Taylor polynomial of degree $\lfloor n/4\rfloor$. Since $|tv|\leq8n/\ell^2$, the integral remainder and Stirling's formula give error $O(e^{-n})$ for sufficiently large $n$. Applying this approximation only in $v$ gives a kernel of rank at most $\lfloor n/4\rfloor+1<n/3$, with operator-norm error $O(n^{-4})$ after integration.

The middle range $T_0<|t|\leq T_1$ contains $O(\log\ell)$ dyadic intervals. Equations~\eqref{eq:P9}--\eqref{eq:P10} bound its trace norm by $O(A\ell^{1/4}\log\ell)$. The range $|t|>T_1$ has Hilbert--Schmidt norm $O((A\log T_1/T_1)^{1/2})$ by \eqref{eq:P11}. Retain the first $\lfloor n/4\rfloor$ singular components of each of these two pieces. The resulting total rank is less than $n$, and the errors are bounded by the trace norm divided by $\lfloor n/4\rfloor+1$ and the Hilbert--Schmidt norm divided by its square root. Therefore
\begin{equation}
s_n(K)\ll n^{-1}\ell^{5/4}\log\ell.
\tag{P8b}\label{eq:P8b}
\end{equation}

\emph{Two reflected windows.}
Let $T$ be a large real number and now write $\ell=\log T$. Choose real $P,Q\in C_c^\infty(0,\infty)$ so that their convolution $m=P*Q$, taken on the real line after extension by zero, satisfies
\[
m(u)+m(1-u)=1\qquad(0\leq u\leq4).
\]
One construction takes $P\geq0$ supported in $(1/8,3/8)$, symmetric about $1/4$, with integral one. Set $Q(v)=\int_{-\infty}^vP(x)\,dx$ for $v\leq5$, and smoothly cut it off to zero for $v\geq6$. Then $Q(v)+Q(1/2-v)=1$ for $-4\leq v\leq4$. Combining this with $P(1/2-x)=P(x)$ proves the convolution identity.

Put $H(t)=\widehat\phi(t)$ and $\widetilde m(u)=m(1-u)$. For any smooth compactly supported $a$ on the real line, define
\[
H_a(t)=\int_0^\infty a(u/\ell)\phi(u)e^{-itu}\,du
=\frac1{2\pi}\int_{\mathbb R}\widehat a(x)H(t-x/\ell)\,dx.
\]
Exponential decay gives $H_m+H_{\widetilde m}=H+O(T^{-2})$. There is a unit-modulus function $\omega_0(t)$ such that
\begin{equation}
\int_T^{2T}|H_{\widetilde m}(t)-\omega_0(t)\overline{H_m(t)}|\,dt\ll1.
\tag{P8c}\label{eq:P8c}
\end{equation}
Indeed, write $\zeta(s)=\chi(s)\zeta(1-s)$ and put $\omega_0(t)=\chi(s)\bar s/s$, where $s=1/2+it$. Equation~\eqref{eq:P9} yields
\[
H(t)=\omega_0(t)\overline{H(t)}+O(1/t).
\]
By Stirling's formula, the derivative of the phase of $\omega_0$ is $-\log(t/(2\pi))+O(1/t)$. Thus, for $T\leq t\leq2T$ and $|x|\leq\sqrt T$,
\[
\omega_0(t-x/\ell)=\omega_0(t)e^{ix}+O(|x|/\ell).
\]
Substituting $\widehat{\widetilde m}(x)=e^{-ix}\overline{\widehat m(x)}$ into the convolution formula gives the main term in \eqref{eq:P8c}. Its integrated error is
\[
O(1)+O(\ell^{1/4}/\ell)\int_{\mathbb R}|x\widehat m(x)|\,dx,
\]
using $\int_{T/2}^{3T}|H(t)|dt\ll\ell^{1/4}$. Boundedness of $H$ and rapid decay of $\widehat m$ handle $|x|>\sqrt T$.

\emph{Selecting frequencies by their moments.}
Fix $0<\epsilon<1/10$. The cited fractional-moment bounds give
\[
\int_T^{2T}|\zeta(1/2+it)|^pdt\ll_pT\ell^{p^2/4}
\qquad(1/2\leq p\leq3/2).
\]
Let $E_0=\{t\in[T,2T]:|\zeta(1/2+it)|\geq\ell^{1/2-\epsilon}\}$. The first moment gives $|E_0|\ll T\ell^{-1/4+\epsilon}$. On its complement, use $p=1-2\epsilon$ to get
\[
\int_{[T,2T]\setminus E_0}|\zeta(1/2+it)|dt
\ll_\epsilon T\ell^{1/4-\epsilon^2}.
\]
This follows by multiplying $|\zeta|^{1-2\epsilon}$ by $\ell^{2\epsilon(1/2-\epsilon)}$. Equations~\eqref{eq:P9}, \eqref{eq:P10}, and \eqref{eq:P8c} imply $\int_{E_0}|H_m(t)|dt\gg\ell^{1/4}$.

Define the smoothed envelope
\[
J(t)=T^{-4}+\int_{\mathbb R}(1+|x|)^{-20}|H(t-x/\ell)|\,dx.
\]
For $1\leq p\leq3/2$, H\"older's inequality and the moment estimate give
\[
\int_T^{2T}J(t)^pdt\ll_pT^{1-p}\ell^{p^2/4}.
\]
For $|x|\leq\sqrt T$, shifted intervals lie in $[T/2,3T]$; for the remaining range, boundedness of $H$ suffices. On the set where $J(t)>\ell^{1/2+\epsilon}/T$, taking $p=1+2\epsilon$ gives
\[
\int_{\{t\in[T,2T]:J(t)>\ell^{1/2+\epsilon}/T\}}J(t)dt
\ll_\epsilon\ell^{1/4-\epsilon^2}.
\]
Since $|H_m|\ll J$, deleting this set from $E_0$ leaves a set $E$ with
\begin{equation}
|E|\ll T\ell^{-1/4+\epsilon},\qquad
\int_E|H_m(t)|dt\gg\ell^{1/4},\qquad
\int_EJ(t)^2dt\ll T^{-1}\ell^{3/4+\epsilon}.
\tag{P8d}\label{eq:P8d}
\end{equation}
The last inequality multiplies the retained pointwise bound for $J$ by its first-moment bound.

\emph{Projections for each spectral sign.}
Set $z_t(v)=P(v/\ell)e^{-itv}$ and $w_t(v)=Q(v/\ell)e^{-itv}$, and take the complex inner product linear in its first variable. Integrating at fixed $u=v+w$ gives
\[
\langle Kz_t,\overline{w_t}\rangle=\ell H_m(t),\qquad
|\langle Kz_t,z_t\rangle|+|\langle Kw_t,w_t\rangle|\ll T^{-4}.
\]
The first identity is the convolution formula. For the second, at fixed $u$ the phase in the inner integral has a factor $e^{2itv}$. The smooth windows have support inside the positive half-line, so integration by parts five times in $v$ has no boundary terms. The remaining integral is bounded using $\|\phi\|_1$.

We also have
\[
\|Kz_t\|_2+\|Kw_t\|_2\ll\sqrt\ell\,J(t).
\]
Apart from a factor $e^{itv}$, $(Kz_t)(v)$ is the Fourier transform at $t$ of $P((u-v)/\ell)\phi(u)$. Translation of $P$ preserves the absolute value of its Fourier transform, so the convolution formula bounds this expression by $O(J(t))$ for $0\leq v\leq10\ell$. For $v>10\ell$, it is $O(e^{-v/2})$. Integration in $v$ gives the bound, and the same argument applies to $Q$.

Choose a measurable unit phase $\eta(t)$ and put $v_t^\pm=z_t\pm\eta(t)\overline{w_t}$ so that
\[
\pm\langle Kv_t^\pm,v_t^\pm\rangle=2\ell|H_m(t)|+O(T^{-4}).
\]
For every rank-$r$ orthogonal projection $\Pi$,
\[
\int_E\|\Pi v_t^\pm\|_2^2dt\ll r.
\]
To prove this, sum over an orthonormal basis of the image of $\Pi$, separate the two packet components, and apply Plancherel. The estimate is uniform in $\eta$ because $|\eta|=1$.

Take $\Pi$ to project onto the $r$ largest positive eigenvalues of $\pm K$. The complementary quadratic form is bounded above by $\alpha_{r+1}^\pm\|v_t^\pm\|_2^2$. Equation~\eqref{eq:P8d} and Cauchy--Schwarz give
\begin{equation}
\begin{aligned}
\ell^{5/4}
&\ll\int_E|\langle Kv_t^\pm,\Pi v_t^\pm\rangle|dt
+\alpha_{r+1}^\pm\int_E\|v_t^\pm\|_2^2dt\\
&\ll(rT^{-1}\ell^{7/4+\epsilon})^{1/2}
+\alpha_{r+1}^\pm T\ell^{3/4+\epsilon}.
\end{aligned}
\tag{P8e}\label{eq:P8e}
\end{equation}
Set $r=\lfloor T\ell^{3/4-3\epsilon}\rfloor$. The first term is $O(\ell^{5/4-\epsilon})=o(\ell^{5/4})$, hence
\[
(r+1)\alpha_{r+1}^\pm\gg_\epsilon\ell^{5/4-4\epsilon}.
\]
As $T$ varies continuously, every sufficiently large integer occurs as $r+1$. Let $\epsilon\downarrow0$ and use \eqref{eq:P8b}. Finally, the $n$th value in the merged absolute-value sequence lies between the larger of the two $n$th sign-specific values and the larger of the two $\lceil n/2\rceil$th values. The common logarithmic exponent is preserved under this merge, proving the characteristic-number assertion.
\end{proof}

\begin{corollary}[An explicit bound for the logarithmic remainder]\label{cor:9.7}
For some absolute $C>0$, for either sign and all sufficiently large $n$,
\[
(\log n)^{5/4}\exp\{-C\sqrt{\log\log n}\}
\ll n\alpha_n^\pm\ll(\log n)^{5/4}\log\log n.
\]
\end{corollary}
\begin{proof}
The upper bound is \eqref{eq:P8b}. For the lower bound, put $\ell=\log T$ and $\epsilon=C_0/\sqrt{\log\ell}$. The constants in the cited moment comparison are uniform on the compact interval of exponents used here~\cite[Corollary~1]{HeapSound2022}: its $2k$th moment has $k=p/2$, which stays in a fixed interval around $1/2$. Each discarded integral before \eqref{eq:P8d} is therefore $O(e^{-C_0^2}\ell^{1/4})$, with the other constants independent of $C_0$. Choose $C_0$ sufficiently large to retain the mass in \eqref{eq:P8d}. In \eqref{eq:P8e}, set $r=\lfloor cT\ell^{3/4-\epsilon}\rfloor$ for a sufficiently small fixed $c>0$. The first term is absorbed into half the left side, and
\[
(r+1)\alpha_{r+1}^\pm\gg\ell^{5/4-2\epsilon}.
\]
Since $\log(r+1)\sim\ell$, the conclusion follows.
\end{proof}

\begin{corollary}[Eigenvalues of sampled fractional-part matrices]\label{cor:9.8}
For $K_N$, where $m=\lfloor\sqrt N\rfloor$, and for $(\lfloor m^2/(ab)\rfloor)_{a,b\leq m}$, the $n$th eigenvalue of either sign, ordered by decreasing absolute value, has absolute value
\[
\frac mn(\log n)^{5/4+o(1)}
\qquad(n\to\infty,\ n\leq\sqrt m).
\]
The error is uniform in $m$ within this range.
\end{corollary}
\begin{proof}
We strengthen the grid bound to $\|K-B_m\|_{\mathrm{HS}}\ll m^{-1/4}$. Put $\kappa=Z/m^2=1+O(1/m)$. First compare $K$ with $\{\kappa/(xy)\}$, which amounts to replacing $x$ by $x/\kappa$ inside $K$. Next move $x$, then $y$, to their right grid endpoints.

For each of the first two comparisons, fix $y$ and put $x_0=(my)^{-1/2}$. On $x\leq2x_0$ the integrated error is $O(x_0)$. On the remainder, the displacement is $O(1/m)$, while the total variation of $\{c/(xy)\}$ on $[x_0,1]$, for $c=1$ or $\kappa$, is $O(1/(x_0y))$. Each point of the variation measure belongs to displacement intervals of total length $O(1/m)$. This part contributes $O(1/(mx_0y))=O(x_0)$. Together with the bound by one, the integrated absolute error is $O(\min\{1,(my)^{-1/2}\})$. Integration in $y$ gives $O(m^{-1/2})$. For the last comparison interchange the variables and use $m^{-1}\sum_{a\leq m}a^{-1/2}\ll m^{-1/2}$. Kernel differences are bounded by one, giving the asserted Hilbert--Schmidt norm.

Let $n\leq2\sqrt m$ and $r=\lfloor n/2\rfloor$. The $r$th singular value of the perturbation is $O(m^{-1/4}n^{-1/2})=O(1/n)$. The min--max inequalities bound the $n$th value of either sign for $B_m$ below by the $(n+r-1)$st value for $K$ minus this error, and above by its $(n-r+1)$st value plus the error. Apply \eqref{eq:P8a} and multiply by $m$. For the floor matrix, specialize to $N=m^2$ and use the rank-one comparison in Corollary~\ref{cor:9.3}; a one-index shift preserves the asymptotic range.
\end{proof}

\subsection*{Weights adapted to the arithmetic coefficient vectors}

In \eqref{eq:P18}, one measure handles the linear and quadratic constraints. Choosing the weight for the $w_{jx}$ constraints separately improves the large-height contribution.

\begin{proposition}[A weighted integral bound for the coefficient objective]\label{prop:9.9}
With $T$ as in \eqref{eq:P15}, put
\[
P_j(t)=\sum_{a\leq N}f_j(a)a^{-1/2-it},\qquad
R(t)=\left(1+\sum_j|P_j(t)|^2\right)^{1/2}.
\]
Uniformly for $2\leq U\leq N$,
\begin{equation}
\frac{C_N(R_*)}{C_N(I)}\ll L^C\left(
\int_{|t|\leq U}(1+|\zeta(1/2+it)|)R(t)^2\frac{dt}{1+|t|}
+\frac{N}{U^{5/6}}+N^{1/5}\right).
\tag{P18a}\label{eq:P18a}
\end{equation}
\end{proposition}
\begin{proof}
Write $d\nu=\mathbf 1_{\{|t|\leq T\}}dt/(1+|t|)$, $G(t)=\sum_j|G_j(1/2+it)|$, and $B_0=1+\int G(t)R(t)\,d\nu$. Replace $B$ in \eqref{eq:P15} by
\[
B'=B_0\operatorname{diag}(1/a)
+\Re\int b_tb_t^*\left(L^{5/4}(1+|\zeta(s)|)+\frac{G(t)}{R(t)}\right)d\nu.
\]
It belongs to $\mathcal S_N$. The zeta weight and diagonal term suffice for the first two bounds in \eqref{eq:P17}. Cauchy--Schwarz gives $|w_{jx}^{\mathsf T}v|^2\ll N^2B_0v^{\mathsf T}B'v$. As $\operatorname{tr}B'\geq B_0$, sufficiently large $c_0$ makes $D=c_0NB'$ feasible. Also
\[
b_t^*R_*b_t=\sum_{a\leq N}\frac1a+\sum_j|P_j(t)|^2\ll LR(t)^2.
\]
Using \eqref{eq:P4} and $\int G(t)^2d\nu\ll L^C$ gives
\[
\frac{C_N(R_*)}{C_N(I)}
\ll L^C\left(B_0+\int(1+|\zeta(s)|)R(t)^2d\nu\right)
\ll L^C\int(1+|\zeta(s)|)R(t)^2d\nu,
\]
where the final step applies Cauchy--Schwarz to $B_0$.

On $Y\leq|t|\leq2Y$, the second and fourth moments of $R$ with respect to $d\nu$ are $\ll L^C(1+N/Y)$ and $\ll L^C(1+N^2/Y)$, by the mean-value theorem and the proof of \eqref{eq:P18}. The classical Weyl estimate
\[
|\zeta(1/2+it)|\ll |t|^{1/6}\log^C(2+|t|)
\]
follows from~\cite[Theorem~5.5, p.~99]{Titchmarsh1986}. It bounds one dyadic contribution by $L^CN/Y^{5/6}$ for $U\leq Y\leq N$, and by $L^CN^{1/5}$ for $N\leq Y\leq N^{6/5}$. For $Y\geq N^{6/5}$, apply H\"older with exponents $4,2,4$ to $|\zeta|,R,R$:
\[
\int_{Y\leq|t|\leq2Y}|\zeta(s)|R(t)^2d\nu
\ll L^C(1+N/Y)^{1/2}(1+N^2/Y)^{1/4}\ll L^CN^{1/5}.
\]
The term without zeta is smaller. Summing over dyadic intervals proves \eqref{eq:P18a}.
\end{proof}

At $U=N$, the contribution from heights above $N$ decreases from the $N^{1/2}$ term in \eqref{eq:P18} to $N^{1/5}$. Equality of the power exponents of the two objectives requires further bounds on the small-height integral and the remaining large-height term.

\section{Comparison with residual increment energy}
\label{sec:10}

Use the trivial character in the residual-energy model. Let $a_m^*$ be the table \eqref{eq:A14} with exact prefix of length $m$, and define
\[
\begin{gathered}
e_m=E(a_m^*),\qquad S_N^*=1+\max_{3\leq m\leq N}e_m,\\
R_\mu=I+uu^{\mathsf T},\qquad u=(\mu(a))_{a\leq N},\qquad
\rho_N=\frac{C_N(R_\mu)}{C_N(I)}.
\end{gathered}
\]
The constraints defining $C_N$ retain the fixed input list from \eqref{eq:P1}. Write $L=\log(2N)$. The comparisons below use finite inequalities between the residual energies and the semidefinite objectives.

\begin{theorem}[Comparison for the table supported at the first tail index]\label{thm:10.1}
For every integer $N\geq3$,
\begin{equation}
\rho_N\ll1+\frac{S_N^*}{\sqrt L},\qquad
e_N\ll N^{2/3}L^4\rho_N^{2/3}.
\tag{V1}\label{eq:V1}
\end{equation}
Let $\widetilde C_N(R)$ be the minimum obtained by adding to \eqref{eq:P3} the finite set of constraints
\begin{equation}
\begin{gathered}
z_{jh}(a)=\{(j+h)/a\}-\{j/a\},\\
D\succeq\frac{N}{Jh}\sum_{j=0}^{J-1}z_{jh}z_{jh}^{\mathsf T}
\qquad(1\leq h\leq J\leq N^2).
\end{gathered}
\tag{V2}\label{eq:V2}
\end{equation}
Then $\widetilde C_N(I)\asymp NL^{7/2}$, and, with
$\widetilde\rho_N=\widetilde C_N(R_\mu)/\widetilde C_N(I)$,
\begin{equation}
1+\frac{e_N}{L^{7/2}}\ll\widetilde\rho_N
\ll1+\frac{S_N^*}{\sqrt L},\qquad
\frac{S_N^*}{L^{7/2}}\ll\max_{3\leq m\leq N}\widetilde\rho_m\ll S_N^*.
\tag{V3}\label{eq:V3}
\end{equation}
The constants may depend on the fixed input list.
\end{theorem}

In particular, using only $j=0$ in \eqref{eq:P7} gives
\[
\max_{y\leq N^2}|M(y)|\ll C_N(R_\mu)
\ll N(L^{7/2}+L^3S_N^*).
\]
Here $S_N^*$ is defined using the specified tables $a_m^*$. Theorem~\ref{thm:10.2} below gives separate bounds in terms of the minimized residual energies $E_{m,\infty}$.

\subsection*{Two mean squares obtained from the residual}

Write
\[
R_m=\sum_{a\leq m}\frac{\mu(a)}a,\qquad
w_m=w_{1,a_m^*},\qquad
s=\tfrac12+it,\qquad P(t)=\sum_{a\leq N}\mu(a)a^{-s}.
\]
By \eqref{eq:A9}, the jump at $m+1$ is $\mu(m+1)+(m+1)R_m$. Taking $J=m+1$, $h=1$ gives $m|R_m|^2\ll1+e_m$. Since
\[
M(m)=mR_m-\sum_{i<m}R_i,
\]
we obtain $|M(m)|\ll\sqrt{mS_N^*}$ for $m\leq N$.

Let $T=N^{40}$ and $d\nu=\mathbf1_{\{|t|\leq T\}}dt/(1+|t|)$. We claim
\begin{equation}
\int|P(t)|^2d\nu\ll L^2S_N^*,\qquad
\int|\zeta(s)P(t)|^2d\nu\ll L^2(1+e_N).
\tag{V4}\label{eq:V4}
\end{equation}
For $1\leq Y\leq T$, put $\lambda=1+1/(16Y)$ and $V(x)=M(\min(x,N))$. The first step is
\begin{equation}
\int_0^\infty|V(\lambda x)-V(x)|^2\frac{dx}{x^2}
\ll\frac{LS_N^*}{Y},\qquad
\int_0^\infty|w_N(\lambda x)-w_N(x)|^2\frac{dx}{x^2}
\ll\frac{L(1+e_N)}Y.
\tag{V5}\label{eq:V5}
\end{equation}
For the first integral, split into dyadic intervals $[m,2m)$ with $m\geq4$. If
$m+1\leq x\leq\lambda x\leq\min(2m,N)$, then
\[
w_m(x)=M(x)-M(m)+(m+1)R_m,
\]
so the two increments agree. Equations~\eqref{eq:H6}--\eqref{eq:H7}, with $F_Y\ll E(a_m^*)$, bound this contribution by $O(e_m/Y)$. The other nonzero increments lie where $[x,\lambda x]$ crosses $m+1$, $2m$, or $N$, in a set of length $O(m/Y)$. The pointwise bound for $M$ gives $O(S_N^*/Y)$ there. For $x<4$, only crossings of one of finitely many integers contribute. Summing the dyadic contributions proves the first inequality.

For the second integral, sum \eqref{eq:H7} over dyadic intervals up to $N^{48}$. Above that point, slope cancellation in \eqref{eq:A14}, together with $R_N=O(1)$, gives $|w_N|\ll N$; the remaining integral is $O(N^{-46})$. This is absorbed uniformly for $Y\leq N^{40}$.

Mellin Plancherel expresses the two integrals on the left of \eqref{eq:V5} as
\[
\frac1{2\pi}\int_{\mathbb R}
\left|\frac{\lambda^s-1}{s}\right|^2|B(s)|^2dt,
\]
with
\[
B(s)=P(t)
\quad\text{or}\quad
B(s)=1-\zeta(s)\bigl(P(t)-(N+1)^{1-s}R_N\bigr),
\]
respectively. These formulas follow from partial summation of the finite Dirichlet polynomial and \eqref{eq:A11}. On $Y\leq|t|\leq2Y$, the multiplier has absolute value $\gg1/Y$; for $Y=1$ this also holds on $|t|\leq1$. Hence each dyadic band contributes at most $LS_N^*$ or $L(1+e_N)$ to the corresponding $d\nu$ integral. Finally,
\[
\int|\zeta(s)|^2d\nu\ll L^2,\qquad N|R_N|^2\ll1+e_N,
\]
give \eqref{eq:V4} after summing the bands.

\subsection*{A matrix satisfying the increment constraints}

\begin{proof}[Proof of Theorem~\ref{thm:10.1}]
To bound both $\widetilde C_N(I)$ and $\widetilde C_N(R_\mu)$, take $p(t)=0$ or $p(t)=P(t)$, respectively. Set $S=1$ in the first case and $S=S_N^*$ in the second. Let $G(t)=\sum_j|G_j(s)|$ and $b_t=(a^{-s})_{a\leq N}$. Define
\begin{equation}
\begin{gathered}
B(t)=(L+|p(t)|^2)^{1/2},\qquad
Z_1=\int|\zeta(s)|B(t)\,d\nu,\qquad
Z_2=\int G(t)B(t)\,d\nu,\\
D=cN\left[
(1+Z_2/L)\operatorname{diag}(1/a)
+\Re\int b_tb_t^*
\left(1+|\zeta(s)|^2+\frac{Z_1|\zeta(s)|+G(t)}{B(t)}\right)d\nu
\right].
\end{gathered}
\tag{V6}\label{eq:V6}
\end{equation}
Every summand obeys the dilation equations in \eqref{eq:P3}. Write $Q(v)=v^{\mathsf T}Dv/(cN)$. Equation~\eqref{eq:P16} gives $|v^{\mathsf T}F_xv|\ll NQ(v)$, since $|\zeta|\leq1+|\zeta|^2$. For the linear form in $r$, apply Cauchy--Schwarz with weights $|\zeta|B$ and $|\zeta|/B$ to get $|r^{\mathsf T}v|^2\ll NQ(v)$. The weights $GB$ and $G/B$ similarly give
\[
|w_{jx}^{\mathsf T}v|^2\ll N^2(1+Z_2)Q(v).
\]
The errors are absorbed by the diagonal term as in \eqref{eq:P17}. Since $\operatorname{tr}D\gg cN(1+Z_2)$, all constraints in \eqref{eq:P3} hold for a sufficiently large fixed $c$.

To verify \eqref{eq:V2}, define $U_v(x)=\sum_{a\leq N}v_a\{x/a\}$. The Fourier transform of $e^{-y/2}U_v(e^y)$ is
\[
F(t)=-\zeta(s)b_t^{\mathsf T}v/s.
\]
The term $1/(s-1)$ in \eqref{eq:P9} cancels upon adding the integral over $0<x<1$. For $1\leq H\leq N^2$,
\[
\int_{|t|\leq H}|sF(t)|^2dt\ll HQ(v),\qquad
\int_{|t|>H}|F(t)|^2dt\ll Q(v)/H.
\]
Up to $T$, use the $|\zeta|^2$ term in \eqref{eq:V6}. Beyond $T$, the elementary bound
$|b_t^{\mathsf T}v|^2\leq N\sum_a v_a^2/a$ and \eqref{eq:P10} give a tail $O(NLQ(v)/T)$.

Apply the proof of \eqref{eq:A15}: use full Plancherel on $[0,h]$, and on intervals $[D_0,2D_0]$ with $h\leq D_0\leq J$ take $H=D_0/h$. The result is
\[
\int_0^J|\Delta_hU_v(x)|^2dx\ll JhQ(v).
\]
For integer $h$, the difference of the linear parts is constant and the floor terms are constant on each unit interval. Thus this integral equals the corresponding integer sample sum, proving \eqref{eq:V2} with the same sufficiently large $c$.

We now evaluate the two objectives. Equations~\eqref{eq:P10} and \eqref{eq:V4} give
\[
\int(1+|\zeta|^2)B^2d\nu\ll L^3+L^2S,\qquad
Z_1\ll L^{7/4}+L^{3/2}\sqrt S.
\]
The second estimate uses $\int|\zeta|d\nu\ll L^{5/4}$ and
$\int|\zeta p|d\nu\ll L^{3/2}\sqrt S$. Also $\int Gd\nu\ll L^{5/2}$. Apart from the $|\zeta|^2$ term, each summand bounding $G$ has squared integral $O(L^4)$ by the proof of \eqref{eq:P14}; for the remaining term,
\[
\int|\zeta|^2|p|\,d\nu
\leq\|\zeta\|_{L^2(d\nu)}\|\zeta p\|_{L^2(d\nu)}.
\]
Consequently $Z_2\ll L^3(1+\sqrt S)$. For $R=I$ or $R_\mu$, as appropriate, $b_t^*Rb_t\ll B(t)^2$. Therefore
\[
\frac{\langle R,D\rangle}{N}
\ll L+Z_2+\int(1+|\zeta|^2)B^2d\nu+Z_1^2+Z_2
\ll L^{7/2}+L^3S.
\]
The trace lower bound in \eqref{eq:P4} and $C_N(R)\leq\widetilde C_N(R)$ give the upper bounds in \eqref{eq:V1}, \eqref{eq:V3}, and $\widetilde C_N(I)\asymp NL^{7/2}$.

\medskip
\noindent\emph{Returning to the increment energy.}
For integers $j\geq0$,
\begin{equation}
w_N(j)=\mathbf1_{\{j\geq1\}}+U_u(j)
-(N+1)R_N\{j/(N+1)\}.
\tag{V7}\label{eq:V7}
\end{equation}
The second identity in \eqref{eq:P7} gives $ZR_N=1+r^{\mathsf T}u$, hence
\[
N|R_N|^2\ll\frac{1+C_N(R_\mu)}N.
\]
The trivial-character case of \eqref{eq:A18} shows that the last term in \eqref{eq:V7} has residual increment energy $O(N|R_N|^2)$.

For $1\leq h\leq J$, write $B_{Jh}=(Jh)^{-1}\sum_{j<J}|\Delta_hU_u(j)|^2$. We use
\begin{equation}
B_{Jh}\ll(1+N^2/J)L^3,\qquad
B_{Jh}\ll hL^3\quad(J\leq N^2).
\tag{V8}\label{eq:V8}
\end{equation}
For the first bound, $\Delta_hU_u(j)$ is the negative of
\[
\sum_{j<n\leq j+h}\ \sum_{\substack{a\leq N\\a\mid n}}\mu(a)
\]
after removal of its constant Fourier coefficient. At reduced frequency $r/q$, the remaining interval-sum coefficient has absolute value
\[
\ll\frac Lq\min\left(h,\frac q{\min(r,q-r)}\right).
\]
Summing its square over $r,q$, as in \eqref{eq:A13}, gives $O(hL^3)$. Frequencies have separation at least $N^{-2}$, so the discrete large sieve multiplies this by $O(J+N^2)$.

A direct proof of this large-sieve bound starts with $B(t)=\sum_{j<J}c_je^{2\pi ijt}$. On each interval of length $N^{-2}$ centered at a frequency, bound the central value of $|B|^2$ by its average plus its total variation. The interiors are disjoint, so the sum of central values is at most
\[
N^2\|B\|_2^2+2\|B\|_2\|B'\|_2
\ll(N^2+J)\sum_j|c_j|^2.
\]
Apply this operator-norm bound to the adjoint matrix. For the second estimate in \eqref{eq:V8}, use Cauchy--Schwarz on each interval and
$\sum_{n\leq2J}\tau(n)^2\ll JL^3$.

When $J\leq N^2$, constraint \eqref{eq:V2} gives
$B_{Jh}\leq\widetilde C_N(R_\mu)/N$; for larger $J$, the first bound in \eqref{eq:V8} suffices. Equation~\eqref{eq:V7} then gives
$e_N\ll\widetilde C_N(R_\mu)/N$. Combine this with the preceding upper bounds at every $m\leq N$ to obtain \eqref{eq:V3}.

It remains to obtain the reverse comparison in \eqref{eq:V1} from the original constraints. If $J<N/2$, all increments of $w_N$ vanish. If $J>N^2/2$, \eqref{eq:V8} is sufficient. For $N/2\leq J\leq N^2/2$ and $1\leq n\leq2J$, set
\[
b=\min(N,\lfloor N^2/n\rfloor),\qquad x=bn+\tfrac12.
\]
Then $b\gg N^2/J$, $x\in X_N$, and
\[
U_u(n)=u^{\mathsf T}F_xe_b-\frac{R_N}{2b}.
\]
For an optimal matrix $D$ for $C_N(R_\mu)$, dilation implies
\[
D_{bb}=\frac{\operatorname{tr}D}{b\sum_{a\leq N}1/a}.
\]
Quadratic domination consequently gives
$|U_u(n)|\ll\sqrt J L^3\rho_N$ and
$B_{Jh}\ll(J/h)L^6\rho_N^2$. Take the geometric mean with the second bound in \eqref{eq:V8}, and compare with its first bound:
\[
B_{Jh}\ll\min\{\sqrt J L^{9/2}\rho_N,\ N^2L^3/J\}
\ll N^{2/3}L^4\rho_N^{2/3}.
\]
Since $1\leq\rho_N\leq1+\|u\|_2^2\leq N+1$, the remaining terms in \eqref{eq:V7} are absorbed. This proves \eqref{eq:V1}.
\end{proof}

\subsection*{Bounds from minimized residual increment energy}

\begin{theorem}[Bounds from minimized residual increment energy]\label{thm:10.2}
For the real minimum in \eqref{eq:A5} with the trivial character alone, put
\[
S_N=\min\left\{N,\ 1+\max_{3\leq m\leq N}E_{m,\infty}\right\}.
\]
For every $N\geq3$,
\begin{equation}
S_N^*+\widetilde\rho_N\ll L^CN^{2/5}S_N^{3/5},
\qquad
\rho_N\ll L^C\bigl(N^{1/5}+N^{1/6}S_N^{5/6}\bigr).
\tag{V9}\label{eq:V9}
\end{equation}
The estimate for $S_N^*$ has an absolute implied constant. The ratio estimates may also depend on the fixed input list in \eqref{eq:P1}.
\end{theorem}

\begin{proof}
Write $S=S_N$. We first prove, for the variation function $v_\mu$ in \eqref{eq:J2},
\begin{equation}
v_\mu(y)^2\ll yL^2S\quad(1\leq y\leq N),\qquad
N|R_N|^2\ll L^2S.
\tag{V10}\label{eq:V10}
\end{equation}
If $S=N$, use $v_\mu(y)\leq y$ and
$NR_N=1+\sum_{a\leq N}\mu(a)\{N/a\}$. Suppose $S<N$. For $3\leq m\leq N$, the lower bound in \eqref{eq:H9}, applied to the trivial character, gives
\[
D_m\ll\inf_{a\in\mathcal O_{m,\infty}}[w_{1,a}]_{[0,3m]}^2
\leq3E_{m,\infty}\leq3S.
\]
The middle inequality uses $J=3m$. Equation~\eqref{eq:J1} gives
$V_{[2m,3m]}(M)\ll\log(2m)\sqrt{mS}$. The intervals with
$m=\lfloor(4/3)^\ell\rfloor$ overlap consecutively outside a fixed initial range. Partition $[0,\lfloor y\rfloor]$ into consecutive pieces contained in these intervals and an initial piece of bounded length. Split each interval used in the variation at the partition boundaries. The triangle inequality for the vectors of increments, followed by a geometric sum of $\sqrt m$, proves the first assertion of \eqref{eq:V10}.

For the second, when $N\geq6$, take $m=\lfloor N/2\rfloor$ in \eqref{eq:H2}--\eqref{eq:H3}:
\[
m|R(2m)|^2\ll\log^2(2m)E_{m,\infty},\qquad
|R_N-R(2m)|\leq1/N.
\]
The cases $3\leq N<6$ are absorbed into the constant.

For $1\leq Y\leq T$, put $I_Y=\{t:Y\leq|t|\leq2Y\}$, including also $|t|\leq1$ when $Y=1$. The essential band estimate is
\begin{equation}
\int_{I_Y}|P(t)|^2d\nu\ll L^3S.
\tag{V11}\label{eq:V11}
\end{equation}
Use $V(x)=M(\min(x,N))$ and $\lambda=1+1/(16Y)$ as in \eqref{eq:V5}, and set $\eta=\log\lambda$. On a dyadic interval $[D,2D)$ with $1/2\leq D\leq N$, group $u=\log x$ by its residue modulo $\eta$. Then
\[
\begin{aligned}
\int_D^{2D}|V(\lambda x)-V(x)|^2\frac{dx}{x^2}
&\leq\frac1D\int_0^\eta
\sum_{\substack{k\in\mathbb Z\\D\leq e^{r+k\eta}<2D}}
|V(e^{r+(k+1)\eta})-V(e^{r+k\eta})|^2dr\\
&\leq\frac{\eta}{D}v_\mu(\min(3D,N))^2
\ll L^2S/Y.
\end{aligned}
\]
For fixed $r$, clipping endpoints at $N$ and taking integer parts preserves disjoint interiors. Increments vanish for $x<1/2$ and $x\geq N$. Sum over dyadic intervals, apply Mellin Plancherel as after \eqref{eq:V5}, and use the multiplier lower bound on $I_Y$ to obtain \eqref{eq:V11}.

The Weyl bound and \eqref{eq:V11} give one estimate for the product with zeta. For the other, combine \eqref{eq:P10} with
$\int_{I_Y}|P|^4d\nu\ll L^C(1+N^2/Y)$ from the proof of \eqref{eq:P18}, using Cauchy--Schwarz:
\begin{equation}
\int_{I_Y}|\zeta(s)P(t)|^2d\nu
\ll L^C\min\{SY^{1/3},\,1+N/\sqrt Y\}
\ll L^CN^{2/5}S^{3/5}.
\tag{V12}\label{eq:V12}
\end{equation}
The two ranges are split at $Y=(N/S)^{6/5}$.

Put $A(s)=P(t)-(N+1)^{1-s}R_N$. Equations~\eqref{eq:V10} and \eqref{eq:P10} show that
$\int_{I_Y}|1-\zeta(s)A(s)|^2d\nu$ has the same bound, using
$S\leq N^{2/5}S^{3/5}$. Write $B=L^CN^{2/5}S^{3/5}$ and
$F(t)=(1-\zeta(s)A(s))/s$. Multiplying each band estimate by $Y$ or $Y^{-1}$ and summing gives, for $1\leq H\leq N^2$,
\[
\int_{|t|\leq H}|sF(t)|^2dt\ll HB,\qquad
\int_{|t|>H}|F(t)|^2dt\ll B/H.
\]
For $|t|>T$, use $|A(s)|\ll\sqrt N$ and \eqref{eq:P10} to obtain the tail
$O(N\log(2T)/T)$. The argument from \eqref{eq:A16} to \eqref{eq:A15} bounds all queries with $J\leq N^2$ by $O(B)$. When $J\geq N^2$, the coefficient in \eqref{eq:A12} is
$\ll L/q+|R_N|\mathbf1_{\{q\mid N+1\}}$, so \eqref{eq:A13} and \eqref{eq:V10} bound the normalized energy by $L^CS$. Thus $e_N\ll B$. Monotonicity of $S_m$ and \eqref{eq:V3} prove the first assertion of \eqref{eq:V9}.

For the second, repeat the proof of \eqref{eq:P18a}, retaining the original input functions in $G(t)$ but taking $R(t)^2=1+|P(t)|^2$. With $B_0=1+\int GR\,d\nu$, the same matrix $B'$ satisfies \eqref{eq:P17}, and
\[
b_t^*R_\mu b_t=\sum_{a\leq N}1/a+|P(t)|^2\ll LR(t)^2.
\]
The second- and fourth-moment bounds are the same as in \eqref{eq:P18a}. Consequently, for $2\leq U\leq N$,
\[
\rho_N\ll L^C\left(
\int_{|t|\leq U}(1+|\zeta(s)|)(1+|P(t)|^2)d\nu
+N/U^{5/6}+N^{1/5}\right).
\]
Equation~\eqref{eq:V11} and the Weyl bound, summed over dyadic intervals, bound the integral by $L^CSU^{1/6}$. If $S\leq N/2$, choose $U=N/S$; otherwise use $\rho_N\leq N+1$. This proves the second assertion.
\end{proof}

Finally, \eqref{eq:P7} with $j=0$ and \eqref{eq:P4} give
\[
\max_{y\leq N^2}|M(y)|
\ll L^C\bigl(N^{6/5}+N^{7/6}S_N^{5/6}\bigr)
\]
in terms of the minimized real residual energies alone.

\section{Computable reciprocal functions from paired primes}\label{sec:11}

The construction in this section pairs primes within dyadic intervals. A bound on the sum of the distances within selected pairs controls the number of pairs crossing a prescribed cutoff. The signs on those pairs give partial-sum lower bounds. A separate, computable choice of the remaining signs controls mean squares on every positive rational vertical line needed below.

\begin{theorem}[A computable reciprocal pair with square-root variation]\label{thm:11.1}
There are computable multiplicative functions
\[
u,b:\mathbb N\longrightarrow\{-1,0,1\},\qquad u*b=\delta,
\]
whose Dirichlet series extend to zero-free holomorphic functions on $\Re s>0$. For each $a\in\{u,b\}$ and every sufficiently large $X$,
\begin{equation}
\frac{\sqrt X}{(\log X)^{5/2}}
\ll \max_{0\le y\le X}\left|\sum_{n\le y}a(n)\right|
\le V_2(a;X)
\ll \sqrt X(\log X)^5.
\tag{E1}\label{eq:E1}
\end{equation}
The recovery problem \eqref{eq:D1}, with either member of the pair as the inverse sequence, satisfies
\begin{equation}
\begin{aligned}
\sqrt N&\ll C_{0,1}(N)\ll \sqrt N(\log N)^6,\\
N^{3/4}&\ll C_{1/2,1}(N)\ll N^{3/4}(\log N)^6.
\end{aligned}
\tag{E2}\label{eq:E2}
\end{equation}
\end{theorem}

\begin{proof}
\emph{Selecting the pairs.}
Let $R=2^k$, $k\ge1$. In each of the two halves of $(R,2R]$, select $2h$ consecutive primes and pair the first $h$ with the last $h$ in their order. Write the pairs as $p_i<r_i$. Maximize $h$ subject to
\begin{equation}
\sum_{i=1}^h(r_i-p_i)\le \frac{R}{(k+1)^4}.
\tag{E3}\label{eq:E3}
\end{equation}
The empty selection is permitted. Among selections with the same maximal $h$, take the leftmost one. Since every pair has gap at least $h$, the upper bound $h^2\le R/(k+1)^4$ follows.

The prime number theorem gives $\gg R/(k+1)$ primes in each half. Its main term suffices here; for a verified quantitative version, see \cite[Theorem~1.4]{JohnstonYang2022}. Divide these primes into disjoint groups of $2l$ consecutive primes. If $l=o(R/(k+1))$, one group has width $O(l(k+1))$, because the sum of the widths of the groups is at most the length of the half interval. Pairing its two halves gives total distance $O(l^2(k+1))$. Taking $l$ to be a sufficiently small constant multiple of $\sqrt R/(k+1)^{5/2}$ proves, in both halves,
\begin{equation}
\frac{\sqrt R}{(k+1)^{5/2}}\ll h\le \frac{\sqrt R}{(k+1)^2}.
\tag{E4}\label{eq:E4}
\end{equation}

After removing these two selected groups, pair the remaining primes in each half consecutively. Omit any unpaired prime, and omit $2$. The sum of the gaps of all pairs in one dyadic block is $O(R)$. Give a pair $p<r$ a sign $\epsilon\in\{-1,1\}$ and put
\[
F_\epsilon(s)=\frac{1-\epsilon r^{-s}}{1-\epsilon p^{-s}},
\qquad
U(s)=\prod_{(p,r)}F_\epsilon(s),
\qquad D(s)=U(s)^{-1}.
\]
For $\Re s>1$, expand the products to define $u$ and $b$. At each prime the factor is either a geometric series or a linear polynomial. Consequently both coefficient sequences take values in $\{-1,0,1\}$, are multiplicative, and satisfy $u*b=\delta$.

Use the logarithm defined by the power series of $\log(1-z)$ at $z=0$. If $\sigma=\Re s>0$, integration with respect to the prime variable gives
\[
|\log F_\epsilon(s)|\ll_\sigma |s|(r-p)p^{-1-\sigma}.
\]
The gap sum in each block therefore makes the series of logarithms absolutely and uniformly convergent on compact subsets of $\Re s>0$. Both $U$ and $D$ are holomorphic and zero-free there.

\emph{The order of the sign choices.}
All pairs in a selected group receive the same sign. By \eqref{eq:E4}, the sum of the absolute values of their logarithmic contributions is bounded uniformly for $\sigma\ge1/2$:
\[
\sum_{k\ge1}O\bigl(h_k2^{-k/2}\bigr)
\ll \sum_{k\ge1}(k+1)^{-2}<\infty.
\]
The signs of the remaining pairs, called ordinary pairs below, will be chosen by a rule that uses only ordinary pairs. In each block determine those signs first. Then, in the first selected group, compute the partial sum of $u$ through the last of the first $h$ primes. A prime in $(R,2R]$ divides no other integer at most $2R$. The two choices thus give $C+h$ and $C-h$ for a fixed real number $C$, and one has absolute value at least $h$. In the second selected group, make the corresponding choice for the partial sum of $b$. Later choices do not change either cutoff sum. Break ties by choosing $+1$. For an arbitrary large $X$, choose a dyadic $R$ with $X/4<R\le X/2$. The selected cutoff is at most $X$, and \eqref{eq:E4} gives the lower bound in \eqref{eq:E1}.

\emph{A computable rule for the ordinary signs.}
List ordinary pairs by increasing smaller prime. To include all fixed convolution powers in the same construction, use every integer $a\ne0$. For $0<\sigma\le2$, define
\[
M_{i,a}(s)=\frac12\sum_{\epsilon=\pm1}|F_\epsilon(s)^a|^2,
\qquad
Z_{n,a}(s)=\prod_{i\le n}
\frac{|F_{\epsilon_i}(s)^a|^2}{M_{i,a}(s)}.
\]
Here $F_\epsilon$ in the $i$th factor is the factor of the $i$th ordinary pair. Let $\delta_x$ denote a point mass at $x$, and set
\[
\begin{aligned}
d\nu(\sigma)
&=d\sigma+
\sum_{m\ge1}\frac{2^{-m}}{2m}
\sum_{l=1}^{2m}d\delta_{l/m}(\sigma),\\
\Phi_n
&=\sum_{\substack{a\in\mathbb Z\setminus\{0\}\\j\ge1}}
\frac{2^{-j-|a|}}{(j+1)^2}
\int_{-2^j}^{2^j}\int_{(0,2]}
Z_{n,a}(\sigma+it)\,d\nu(\sigma)\,dt.
\end{aligned}
\]
The measure is finite, and it assigns positive mass to each rational point of $(0,2]$. The average of the two candidate values of $\Phi_n$ is $\Phi_{n-1}$. Compute both candidates to absolute error at most $2^{-n-3}$ and choose the smaller approximation, with a fixed tie rule. This gives
\[
\Phi_n\le\Phi_{n-1}+2^{-n},\qquad \sup_n\Phi_n<\infty.
\]

The computation just described is effective. Each normalized factor in $Z_{n,a}$ is at most $2$. Truncating the sums to $j\le J$, $m\le M$, $|a|\le A$, and the continuous part to $\sigma\ge\eta$, discards at most
\[
32\cdot2^n\bigl(J^{-1}+2^{-M}+2^{-A}+\eta\bigr).
\]
On the remaining compact sets, the inequality
$|1-\epsilon p^{-s}|\ge1-p^{-\sigma}$ gives effective derivative bounds. Rational partitions then compute the finite integrals to the required accuracy. The rule does not read any selected-group sign, so it can be used in the order specified above.

\emph{Mean squares at the exponent $1/2$.}
Fix $\sigma_0>0$. Uniformly for $\sigma\ge\sigma_0$ and $a=\pm1$,
\begin{equation}
M_{i,a}(s)\le1+8p_i^{-2\sigma}
+O_{\sigma_0}(p_i^{-3\sigma}).
\tag{E5}\label{eq:E5}
\end{equation}
Indeed, with $z=p_i^{-s}$ and $w=r_i^{-s}$,
\[
F_\epsilon=1+\epsilon(z-w)+z(z-w)+O_{\sigma_0}(p_i^{-3\sigma}).
\]
For the reciprocal, interchange $z$ and $w$. The quadratic contribution to the average square is
\[
|z-w|^2+2\Re\bigl(z(z-w)\bigr)\le8p_i^{-2\sigma}.
\]
For any fixed nonzero integer $a$, the linear term again disappears on averaging, giving
$M_{i,a}=1+O_{a,\sigma_0}(p_i^{-2\sigma})$.

There are $\asymp R/\log R$ ordinary pairs in each sufficiently large block. For $\sigma<1/2$, their sum $\sum_{r_i\le Y}p_i^{-2\sigma}$ grows faster than $\log\log Y$. At $\sigma=1/2$, the gap bound implies
$\sum_i(1/p_i-1/r_i)<\infty$. Mertens' prime reciprocal formula, obtainable by partial summation from the quantitative prime number theorem in \cite{JohnstonYang2022}, yields
\[
\sum_{r_i\le Y}\frac1{p_i}
\le\frac12\log\log(2Y)+O(1).
\]
It follows that, for $a=\pm1$ and $\sigma\ge1/2$,
\[
\prod_{r_i\le Y}M_{i,a}(s)\ll(\log(2Y))^4.
\]

Given $V\ge2$, choose $j$ with $V\le2^j<2V$, and retain the signs through a dyadic endpoint $Y$ with $V^4\le Y<2V^4$. The logarithmic product tail satisfies, for $|t|\le V$ and $1/2\le\sigma\le2$,
\[
\sum_{R\ge Y}O(VR^{-1/2})\ll1.
\]
Combine the atom $\nu(\{1/2\})>0$, the bound for $\Phi_n$, the product estimate above, and the bounded contribution of the selected groups. For both $F=U$ and $F=D$ this gives
\begin{equation}
\int_{-V}^{V}
\left(
|F(\tfrac12+it)|^2+
\int_{1/2}^{2}|F(\sigma+it)|^2\,d\sigma
\right)dt
\ll V(\log(2V))^6.
\tag{E6}\label{eq:E6}
\end{equation}

\emph{The variation and recovery estimates.}
In the proof of \eqref{eq:D3}, move the Perron contour to $\Re s=1/2$. Averaging the second term of \eqref{eq:E6} gives a common height $R^5\le T_0\le2R^5$ at which the sum of the integrals of $|U|$ and $|D|$ along both horizontal segments is $O((\log R)^3)$. Their Perron contribution is $O(R^{-3}(\log R)^3)$.

For the intervals of length between $L$ and $2L$, put $H=R/L$ as in \eqref{eq:D4}. The sum of squares of the low-height contributions is at most
\[
L^2R^{-1}\bigl(H\log(2H)\bigr)
H(\log(2H))^6\ll R(\log(2R))^7.
\]
For a dyadic height $V\ge H$, the corresponding bound is
\[
R\bigl(V+H\log(2H)\bigr)V^{-1}
(\log(2V))^6\ll R(\log(2R))^7,
\]
since all heights used are at most $2R^5$. Summing the Euclidean norms over heights and then the squared bounds over lengths gives $O(R(\log(2R))^{10})$. Finally sum the norms over dyadic positions. This proves the upper bound in \eqref{eq:E1}.

Insert \eqref{eq:E1} into the proof of \eqref{eq:D9}. For $J\le\sqrt N$ and $\alpha\in\{0,1/2\}$,
\[
\sum_{j\asymp J}j^\alpha|c_j(N)|
\ll J^\alpha\sqrt N(\log(2N))^5.
\]
For $j>\sqrt N$, each nonempty quotient fiber contains one integer, so the same single-point estimate as in \eqref{eq:D8} completes the upper bounds in \eqref{eq:E2}.

There are at most two omitted primes per block, in addition to $2$, and their reciprocal sum is finite. Square-free integers avoiding all omitted primes have positive density. To see this directly, first impose finitely many prime conditions and multiply their density factors. The proportion excluded by the remaining conditions is bounded by the reciprocal-sum tail of omitted primes and the reciprocal-square tail of all primes. On these integers, $|u(n)|=|b(n)|=1$. Counting their single-point quotient fibers as in \eqref{eq:D8} gives the lower bounds in \eqref{eq:E2}.
\end{proof}

For a negative integer $a$, write $u^{*a}=b^{*(-a)}$.

\begin{corollary}[Simultaneous detection of distinct convolution powers]\label{cor:11.2}
Let $A\subset\mathbb Z\setminus\{0\}$ be a fixed finite nonempty set. The same pair from Theorem~\ref{thm:11.1} satisfies, uniformly for $\sum_{a\in A}|v_a|^2=1$,
\begin{equation}
\sqrt{\frac{X}{\log X}}
\ll_A
V_2\left(\sum_{a\in A}v_a u^{*a};X\right)
\ll_A\sqrt X(\log X)^{O_A(1)}.
\tag{E7}\label{eq:E7}
\end{equation}
\end{corollary}

\begin{proof}
For a fixed $a$, the general version of \eqref{eq:E5} gives \eqref{eq:E6} for $F=U^a$, with a logarithmic exponent depending on $a$. The coefficients are bounded in absolute value by the divisor function for $|a|$ factors. The same contour argument, followed by the triangle inequality over the finite set $A$, proves the upper bound uniformly in $v$.

Put $d=|A|$. The matrix $(a^l)_{1\le l\le d,\,a\in A}$ is a Vandermonde matrix with its column indexed by $a$ multiplied by $a$. It is invertible, so some $1\le l\le d$ satisfies
\[
\left|\sum_{a\in A}v_a a^l\right|\gg_A1.
\]
If $n$ is the product of $l$ distinct paired primes, then
$u^{*a}(n)=a^l u(n)$ and $|u(n)|=1$. Fix $l-1$ such primes and let their product be $r$. There are $\gg_A X/\log X$ further paired primes in $X/(2r)<p\le X/r$. The singleton intervals at $n=rp$ give the lower bound.
\end{proof}

\section{Polynomial recurrences and arithmetic signs over finite fields}\label{sec:12}

When multiplication adds degrees, summing all outputs of each degree turns divisor convolution into multiplication of ordinary generating series. A rational generating series then gives a finite problem: represent its numerator by coefficients supported at later degrees, and minimize the coefficient norm. The dual problem consists of linear functionals satisfying a backward recurrence. We first formulate this problem for arbitrary polynomials and then apply it to a fixed arithmetic sign on monic polynomials over a finite field.

\subsection*{Polynomial congruences and the dual recurrence}

Throughout this subsection, let
\[
D(u)=\sum_{i=0}^hD_i u^i,\qquad
D_0=1,\quad D_h\ne0,\quad 1\le h<N,\quad \deg P<h,
\]
where $P,D\in\mathbb C[u]$ and $h,N$ are integers. For a polynomial $B(u)=\sum_jB_j u^j$, define
\[
\|B\|_1=\sum_j|B_j|,
\qquad
\|B\|_\square=\sum_j\bigl(|\Re B_j|+|\Im B_j|\bigr).
\]
Write
\[
c_j=[u^j]\frac{P}{D},
\qquad
H_N(P,D)=\max_{N-h\le j<N}|c_j|.
\]

Finite matrix recurrences also lead to this setting. Let $A_1,\ldots,A_b$ be square matrices of the same size, and let $v,w$ be fixed vectors. Set
\[
Y_0=v,\qquad
Y_j=\sum_{1\le i\le\min(j,b)}A_iY_{j-i}.
\]
Here $A_i$ collects transitions that increase the degree by $i$. With $w^*$ denoting conjugate transpose,
\[
\sum_{j\ge0}w^*Y_j u^j
=w^*\left(I-\sum_{i=1}^bA_i u^i\right)^{-1}v.
\]
The adjugate and determinant give a scalar numerator and denominator. Cancel their common factors, normalize the denominator to have constant coefficient $1$, and separate any polynomial part.

\begin{theorem}[Minimum coefficient norm for a shifted polynomial representative]\label{thm:12.1}
The following finite linear programs have the same value:
\begin{equation}
\begin{aligned}
\mathfrak C_N(P,D)
&=\min\left\{\|R\|_\square:
\deg R<2h,\ u^NR\equiv P\pmod D\right\}\\
&=\max_{x\in\mathbb C^{N+2h}}
\Re\sum_{i=0}^{h-1}P_i x_i,\\[-2pt]
&\hspace{12mm}\sum_{i=0}^hD_i x_{i+j}=0
\qquad(0\le j<N+h),\\
&\hspace{12mm}\max\{|\Re x_j|,|\Im x_j|\}\le1
\qquad(N\le j<N+2h).
\end{aligned}
\tag{F1}\label{eq:F1}
\end{equation}
The dual vector is $x=(x_0,\ldots,x_{N+2h-1})$; its observation of $P$ is the real linear functional displayed above. Each complex coordinate is read as two real coordinates.

Let
\[
R_+=\max_{D(a)=0}|a|,
\qquad B=\frac{4^h\max(1,R_+)^h}{|D_h|}.
\]
Then
\begin{equation}
\frac{\mathfrak C_N(P,D)}{\sqrt2\,h\|D\|_1}
\le H_N(P,D)
\le B\bigl(1+B\|D\|_1\bigr)\mathfrak C_N(P,D).
\tag{F2}\label{eq:F2}
\end{equation}
If $P,D$ are fixed and coprime, and
$\rho=\min_{D(a)=0}|a|$, then
\[
H_N(P,D)^{1/N}\longrightarrow\rho^{-1},
\qquad
\mathfrak C_N(P,D)^{1/N}\longrightarrow\rho^{-1}.
\]
\end{theorem}

\begin{proof}
The class of $u$ is invertible in $\mathbb C[u]/(D)$ because $D_0=1$, so the first problem is feasible. Write
$u^NR-DQ=P$ with $\deg Q<N+h$ and impose this equality coefficient by coefficient. The functional
\[
F\longmapsto\Re\sum_iF_i x_i
\]
annihilates every $DQ$ exactly when the recurrence in \eqref{eq:F1} holds. The dual norm of $\|\cdot\|_\square$ gives the bounds on the last $2h$ coordinates. Finite-dimensional linear programming duality proves equality and attainment of the optimal values.

Set $Q_0(u)=\sum_{j<N}c_j u^j$. Then
\begin{equation}
R_0(u)=\frac{P(u)-D(u)Q_0(u)}{u^N},
\qquad \deg R_0<h,
\tag{F3}\label{eq:F3}
\end{equation}
is feasible. Each coefficient of $R_0$ has absolute value at most $\|D\|_1H_N$. Hence
$\mathfrak C_N\le\|R_0\|_\square\le\sqrt2\,h\|D\|_1H_N$.

Every feasible $R$ has remainder $R_0$ upon division by $D$. Write
\[
D^\vee(u)=u^hD(1/u)=D_h\prod_{D(a)=0}(1-au),
\]
with roots counted with multiplicity. The sum of the absolute values of the first $h$ coefficients of $1/D^\vee$ is at most
\[
|D_h|^{-1}\max(1,R_+)^h\binom{2h-1}{h}\le B.
\]
Long division from the highest degree therefore gives a quotient with coefficient norm at most $B\|R\|_1$, and
\[
\|R_0\|_1\le\bigl(1+B\|D\|_1\bigr)\|R\|_1.
\]
Reversing \eqref{eq:F3} yields
\[
u^{N-1}Q_0(1/u)
\equiv-\frac{u^{h-1}R_0(1/u)}{D^\vee(u)}\pmod{u^h}.
\]
Its first $h$ coefficients are the last $h$ coefficients of $Q_0$. Thus
$H_N\le B\|R_0\|_1$, which proves the second inequality in \eqref{eq:F2}.

Choose a root $a$ with $|a|=\rho$. The sequence
\[
x_j=\frac{a^{j-N}}{\max(1,\rho^{2h-1})}
\]
satisfies the recurrence and the terminal bounds in \eqref{eq:F1}. Multiplying it by a common unit complex number gives
\[
\mathfrak C_N(P,D)
\ge\frac{|P(a)|\rho^{-N}}{\max(1,\rho^{2h-1})}.
\]
Coprimality makes $P(a)\ne0$. Conversely, the factorization of $D$ with constant coefficient $1$ gives
\[
\bigl|[u^j]D(u)^{-1}\bigr|
\le\binom{j+h-1}{h-1}\rho^{-j}.
\]
For fixed $P,D$, this coefficient bound and \eqref{eq:F2} prove both limits.
\end{proof}

For algebraic coefficients, repeated squaring computes $u^N\bmod D$ and the congruence matrix in $O(h^2\log N)$ operations in the coefficient field. Splitting each real coordinate into its positive and negative parts gives a real linear program with $O(h)$ variables and constraints. These statements specify an arithmetic-operation model; coefficient bit lengths and the work of solving the linear program are separate parameters.

\begin{proposition}[A Toeplitz criterion for equal root moduli]\label{prop:12.2}
Let $P,D$ be fixed and coprime, and put $\lambda=|D_h|^{1/h}$. Compute
\[
s_0=h,\qquad
s_j=-j\lambda^{-j}[u^j]\log D(u),\qquad
s_{-j}=-j\lambda^j[u^j]\log\bigl(D^\vee(u)/D_h\bigr)
\]
for $1\le j\le h$. Then
$\lim_{N\to\infty}\mathfrak C_N(P,D)^{1/N}\ge\lambda$.
Equality holds exactly when the matrix $(s_{i-j})_{0\le i,j\le h}$ is Hermitian positive semidefinite.
\end{proposition}

\begin{proof}
Write
\[
D(u)=\prod_{\nu=1}^h(1-\lambda\beta_\nu u).
\]
Then $\prod_\nu|\beta_\nu|=1$ and $s_j=\sum_\nu\beta_\nu^j$ for $-h\le j\le h$. Theorem~\ref{thm:12.1} identifies the limit as $\lambda\max_\nu|\beta_\nu|$. If every $|\beta_\nu|=1$, the displayed matrix is a Gram matrix.

Conversely, suppose the matrix defines a positive semidefinite form with
$\langle u^i,u^j\rangle=s_{i-j}$, linear in the first variable. Fix one distinct value $\beta$ among the $\beta_\nu$. Interpolate a polynomial $F$ of degree less than $h$ that equals $1$ at $\beta$ and $0$ at all the other distinct values. Then $\langle F,1\rangle$ is the positive multiplicity of $\beta$, so $\|F\|>0$. The polynomial $(u-\beta)F$ vanishes at every $\beta_\nu$, and consequently
\[
\langle (u-\beta)F,u^j\rangle
=\sum_\nu\beta_\nu^{-j}(\beta_\nu-\beta)F(\beta_\nu)=0
\qquad(0\le j\le h).
\]
The Toeplitz form also gives $\|uF\|=\|F\|$. Since $uF-\beta F$ is a null vector, we obtain
$\|F\|=\|uF\|=|\beta|\|F\|$. Thus every $|\beta|=1$.
\end{proof}

For a varying denominator, the numerator may vanish at some of its roots. The next bound uses the remainder modulo the full denominator and remains valid in that case.

\begin{lemma}[A dual bound from a disk containing the roots]\label{lem:12.3}
If $0<R\le1$ and all roots of $D$ satisfy $|a|\le R$, then
\begin{equation}
\mathfrak C_N(P,D)
\ge\frac{\|P\|_1R^{-N+h}}{1+2^h\binom{N+2h}{h}}.
\tag{F4}\label{eq:F4}
\end{equation}
\end{lemma}

\begin{proof}
Substitute $u=Rw$ and make the resulting denominator monic. Its coefficient norm is at most $2^h$, since all its roots lie in the unit disk. Reversed long division bounds the coefficient norm of the quotient of $w^j$ by
\[
\sum_{i=0}^{j-h}\binom{i+h-1}{h-1}=\binom{j}{h}.
\]
After returning to $u$, for $j\ge h$ this gives
\[
\|u^j\bmod D\|_1
\le R^{j-h}\left(1+2^h\binom{j}{h}\right).
\]
On the polynomials of degree less than $h$, choose a complex linear functional $\Lambda$ by coefficientwise phases so that
$\Lambda(P)=\|P\|_1$ and $|\Lambda(F)|\le\|F\|_1$. Then
$x_j=\Lambda(u^j\bmod D)$ satisfies the dual recurrence. For $N\le j<N+2h$, the displayed estimate is at most
$R^{N-h}(1+2^h\binom{N+2h}{h})$. Divide all coordinates by this common bound and apply \eqref{eq:F1}.
\end{proof}

\subsection*{Arithmetic signs defined by power sums of roots}

Fix a power $q=2^e$ with $e\ge1$. For an integer $k\ge1$, put $m=q^k$. For every monic $f\in\mathbb F_q[t]$, define
\begin{equation}
\chi_k(f)=
(-1)^{\operatorname{Tr}_{\mathbb F_q/\mathbb F_2}
\left(\sum_{f(x)=0}x^{m+1}\right)},
\qquad
L_k(u)=\sum_{f\ \mathrm{monic}}\chi_k(f)u^{\deg f}.
\tag{F5}\label{eq:F5}
\end{equation}
The roots are counted with multiplicity in an algebraic closure. Their power sum is Frobenius invariant and hence lies in $\mathbb F_q$. Multiset union of roots shows that $\chi_k$ is completely multiplicative. For a fixed $k$, this is one sign function used in every degree. Let $\mu_q$ be the polynomial M\"obius function: it is zero on nonsquare-free monic polynomials and equals $(-1)^r$ on a product of $r$ distinct monic irreducibles.

\begin{lemma}[Degree, trace sums, and roots of the character polynomial]\label{lem:12.4}
The series $L=L_k$ is a polynomial of degree $m$, with
$|[u^m]L|^2=q^m$. If $S_j=j[u^j]\log L$, then
\begin{equation}
\begin{aligned}
S_j&=\sum_{x\in\mathbb F_{q^j}}
(-1)^{\operatorname{Tr}_{\mathbb F_{q^j}/\mathbb F_2}(x^{m+1})},
& S_{2k}&=q^{2k},\\
|S_j|^2&\le q^{j+\gcd(2k,j)},
& |a|&=q^{-1/2}\quad(L(a)=0).
\end{aligned}
\tag{F6}\label{eq:F6}
\end{equation}
\end{lemma}

\begin{proof}
Newton's identities show that the first $m+1$ nonconstant coefficients of the reversed polynomial $u^{\deg f}f(1/u)$ determine $\chi_k(f)$. The coefficient of its last coordinate in the power sum is $-(m+1)$, which equals $1$ in characteristic $2$. Thus $\chi_k$ defines a multiplicative character on
\[
G=(1+u\mathbb F_q[u])\bmod u^{m+2},
\]
and is nontrivial on the subgroup in which only the last coordinate varies. Every class has a representative corresponding to a monic polynomial of degree $m+1$, so the multiplicativity descends to $G$. Summing the last coordinate gives zero for every coefficient of $L$ in degree at least $m+1$.

Let $H=\{g\in G:g_{m+1}=0\}$. Then
\[
[u^m]L=\sum_{g\in H}\chi_k(g),
\qquad
\left|\sum_{g\in H}\chi_k(g)\right|^2
=\sum_{w\in G}\chi_k(w)\#\{g\in H:wg\in H\}.
\]
If one of $w_1,\ldots,w_m$ is nonzero, the condition on $g$ is one nonzero linear equation and has $q^{m-1}$ solutions. Summing over $w_{m+1}$ then gives zero by nontriviality of the last-coordinate character. If all those first $m$ coordinates vanish, only $w=1$ contributes, and its contribution is $q^m$. Hence the degree of $L$ is exactly $m$ and its leading coefficient has the claimed modulus.

Take the logarithm of the Euler product. A monic irreducible of degree $l\mid j$ contributes its $l$ roots to the coefficient $S_j$. The trace from the larger field repeats the smaller trace $j/l$ times. This proves the first formula in \eqref{eq:F6}. When $j=2k$, the element $x^{m+1}$ lies in $\mathbb F_{q^k}$, so its absolute trace from $\mathbb F_{q^{2k}}$ is zero. Thus $S_{2k}=q^{2k}$.

For general $j$, square the exponential sum and fix the difference $y$ of its two inputs. The sum over $x$ survives only if
\[
\operatorname{Tr}_{\mathbb F_{q^j}/\mathbb F_2}
(x^my+xy^m)=0\qquad\text{for every }x.
\]
Trace duality makes this equivalent to $y^{m^2}=y$. There are $q^{\gcd(2k,j)}$ such $y$, and the sum over $x$ is then at most $q^j$ in absolute value. This proves the square bound.

In particular, $|S_j|\le m q^{j/2}$. Therefore
\[
L(u)=\exp\left(\sum_{j\ge1}\frac{S_j}{j}u^j\right)
\]
is zero-free for $|u|<q^{-1/2}$. The product of the moduli of all its roots is $q^{-m/2}$, by the leading coefficient. Every root must therefore have modulus $q^{-1/2}$. In Proposition~\ref{prop:12.2}, the corresponding value of $\lambda$ is $|[u^m]L|^{1/m}=\sqrt q$.
\end{proof}

Coulter \cite{Coulter1999} evaluates the broader family of characteristic-two Weil sums containing the sums in \eqref{eq:F6}. Blache and Pierre \cite{BlachePierre2023} study the zeta functions of the associated quadratic Artin--Schreier curves. Porritt's binomial coefficient estimate for character-twisted polynomial M\"obius sums is in \cite[Lemma~1]{Porritt2018}. The finite-group calculations above supply the particular degree, leading-coefficient, and root information used in the perturbation and coefficient-window arguments that follow.

\subsection*{Coefficient growth under a perturbation of the inverse}

For functions on monic polynomials, use divisor convolution
\[
(a*b)(f)=\sum_{gh=f}a(g)b(h),
\]
where both factors are monic. Its identity is $\delta_1$, supported on the constant polynomial $1$. Let $d\ge1$ be an integer. Define
\begin{equation}
b=\mu_q\chi_k,
\qquad B_z=b+z(b-\delta_1)*B_z,
\qquad
c_j(z,v)=\sum_{\deg f=j}\sum_{r=1}^dv_rB_z^{*r}(f),
\tag{F7}\label{eq:F7}
\end{equation}
where $v\in\mathbb C^d$ and $\|v\|_2=1$. The recursion uniquely defines $B_z$ degree by degree, because $(b-\delta_1)(1)=0$. The observation $c_j(z,v)$ is the linear combination, with coefficients $v_r$, of the degree-$j$ sums of the first $d$ convolution powers.

The degree-sum series of $b$ is $1/L$. Taking degree sums in the recursion gives
\begin{equation}
\begin{gathered}
A_z=(1+z)L-z,
\qquad V(w)=\sum_{r=1}^dv_rw^{d-r},\\
P=V(A_z),\qquad D=A_z^d,
\qquad \sum_{j\ge0}c_j(z,v)u^j=\frac{P}{D}.
\end{gathered}
\tag{F8}\label{eq:F8}
\end{equation}
For $|z|<1$, the denominator has degree $h=dm$ and the numerator has degree less than $h$. The finite program \eqref{eq:F1} uses these displayed polynomials, including any common factors. For $1\le l\le N$, let
\[
J_l(z,v)=\max_{N-l\le j<N}|c_j(z,v)|.
\]
Thus $J_h=H_N(P,D)$ whenever $h<N$.

\begin{theorem}[Degree growth and the perturbation exponent]\label{thm:12.5}
Let $N$ tend to infinity through integers, and assume $h=dm=o(N)$. Both $d$ and the unit vector $v$ may depend on $N$.
\begin{enumerate}[label=\arabic*.]
\item For $z=0$ and every admissible choice of $k$,
\begin{equation}
\mathfrak C_N(P,D)=q^{N/2+o(N)},
\qquad J_h(0,v)=q^{N/2+o(N)}.
\tag{F9}\label{eq:F9}
\end{equation}
If $k$ is fixed, the same estimates hold for every $z=o(1)$.

\item Suppose $m=q^k=N^{\alpha+o(1)}$, where $0<\alpha\le1$. For $0<\gamma<1$, put $T=N^\gamma$. Then
\begin{equation}
\begin{gathered}
\theta=\max\left\{\frac12,1-\frac{\gamma}{2\alpha}\right\},\\
J_h(z,v)=q^{N\theta+o(N)},
\qquad \mathfrak C_N(P,D)=q^{N\theta+o(N)}
\qquad(|z|=e^{-T}).
\end{gathered}
\tag{F10}\label{eq:F10}
\end{equation}
The upper estimates hold throughout $|z|\le e^{-T}$. If $\gamma\ge\alpha$, the lower estimates also hold throughout that disk.

\item If $\gamma<\alpha$, then for every $|z|=e^{-T}$ the window can be shortened to
$l=\lceil10^4kdT\rceil=o(h)$. There is an $\eta>0$ such that
\begin{equation}
\log J_l(z,v)
=N\log q-\frac{N}{2k}\log(2kT)+O(N^{1-\eta}).
\tag{F11}\label{eq:F11}
\end{equation}
\end{enumerate}
Along every parameter sequence satisfying these growth conditions, the conclusions are uniform in the indicated ranges of $z$ and in all unit vectors $v$.
\end{theorem}

\begin{proof}
\emph{1. Roots on, and near, the circle.}
First suppose every root of $D$ lies in
\[
q^{-1/2-\delta}\le|a|\le q^{-1/2+\delta},
\qquad 0\le\delta<1/4.
\]
Factoring $A_z$ with constant coefficient $1$ gives
\[
\|A_z\|_1\le(1+q^{1/2+\delta})^m,
\qquad
\|P\|_1+\|D\|_1
\le(1+\sqrt d)(1+q^{1/2+\delta})^h.
\]
Whenever $|[u^m]A_z|=|1+z|q^{m/2}\ge1$, we also have
\begin{equation}
\|P\|_1\ge2^{-d}.
\tag{F12}\label{eq:F12}
\end{equation}
Indeed, for $|w-1|\le1$, the product of the moduli of the roots of $A_z(u)-w$ is at most $1$. Hence that polynomial has a root with $|u|\le1$, and
\[
\sup_{|w-1|\le1}|V(w)|\le\|P\|_1.
\]
The coefficients of $V$ expanded in powers of $w-1$ are bounded by this supremum. Its coefficient norm in powers of $w$ is therefore at most
$\sum_{i<d}2^i\|P\|_1$. That norm is at least $\|v\|_2=1$, proving \eqref{eq:F12}.

The bounds \eqref{eq:F2}, \eqref{eq:F4}, and \eqref{eq:F12} give the lower estimates. For the upper estimates use
\[
\bigl|[u^i]D^{-1}\bigr|
\le q^{(1/2+\delta)i}\binom{i+h-1}{h-1}.
\]
Consequently, for either $Z=J_h$ or $Z=\mathfrak C_N(P,D)$,
\begin{equation}
\left|\log Z-\frac N2\log q\right|
\le\delta N\log q
+O_q\bigl(h\log(2+N/h)\bigr).
\tag{F13}\label{eq:F13}
\end{equation}
Here we used
$\log\binom{N+2h}{h}\le h\log(e(N+2h)/h)$.
For $z=0$, \eqref{eq:F6} permits $\delta=0$. If $k$ is fixed, continuity of the roots gives $\delta\to0$ as $z\to0$. Since $h=o(N)$, this proves \eqref{eq:F9}.

\emph{2. The logarithm on smaller disks.}
For $|u|<q^{-1/2}$, write
$\ell(u)=\sum_{j\ge1}S_j u^j/j$. For each fixed $1/2<s<1$,
\begin{equation}
\max_{|u|\le q^{-s}}|\ell(u)|\ll_{q,s}m^{2(1-s)}.
\tag{F14}\label{eq:F14}
\end{equation}
For $j\le2k$ use $|S_j|\le q^j$, and for $j>2k$ use $|S_j|\le m q^{j/2}$; summing the resulting geometric bounds proves \eqref{eq:F14}.

Suppose $\gamma\ge\alpha$. With $s=1/2+\delta$, for any fixed $\delta>0$ the right side of \eqref{eq:F14} is $o(T)$. Thus $A_z$ has no root in $|u|\le q^{-1/2-\delta}$ for $|z|\le e^{-T}$. Pairing the roots in the modulus formula from \eqref{eq:F6} gives
\[
|L(u)|=(\sqrt q\,|u|)^m
\left|L\left(\frac1{q\overline u}\right)\right|
\qquad(u\ne0).
\]
For $|u|\ge q^{-1/2+\delta}$, this is at least
\[
\exp\bigl(\delta m\log q-O_{q,\delta}(m^{1-2\delta})\bigr).
\]
All roots of $A_z$ therefore lie in the annulus used in \eqref{eq:F13}. Letting each fixed $\delta>0$ decrease proves \eqref{eq:F10} in this case.

The outer-root estimate just obtained also holds for $\gamma<\alpha$: its lower bound for $|L(u)|$ is independent of $T$. In particular, for all sufficiently large $N$ and all $|z|\le e^{-T}$, the roots of $A_z$ lie in a fixed disk of radius less than $1$. Also $|[u^m]A_z|\ge1$. These facts give $B\le4^h$ in \eqref{eq:F2}. The factorization of $L$ and $A_z=(1+z)L-z$ give
\[
\|A_z\|_1\le2(1+\sqrt q)^m+1,
\qquad \|D\|_1\le\|A_z\|_1^d\le e^{O_q(h)}.
\]

\emph{3. The contribution from degree $2k$.}
Now suppose $\gamma<\alpha$. If $2k\nmid j$, then $\gcd(2k,j)\le k$. For these terms use $q^j$ when $j\le k$ and $m^{1/2}q^{j/2}$ when $j>k$. For multiples of $2k$ starting at $4k$, use $m q^{j/2}$. Summing the three ranges gives
\begin{equation}
\ell(u)=M(u)+O_{q,s}\bigl(m^{1-s}+m^{3-4s}\bigr),
\qquad M(u)=\frac{(qu)^{2k}}{2k}
\quad(|u|\le q^{-s}).
\tag{F15}\label{eq:F15}
\end{equation}
The coefficient of the displayed main term comes from $S_{2k}=q^{2k}$.
Set
\[
r=q^{-1}(2kT)^{1/(2k)}=q^{-\theta+o(1)}.
\]
At $s=\theta$, the exponents are
$\alpha(1-s)=\gamma/2$ and $\alpha(3-4s)=2\gamma-\alpha<\gamma$.
Choose a fixed $s<\theta$ sufficiently close to $\theta$. Then some $0<\epsilon<\gamma/4$ satisfies
\begin{equation}
\sup_{|u|\le re^{3/k}}|\ell(u)-M(u)|\le TN^{-3\epsilon}.
\tag{F16}\label{eq:F16}
\end{equation}

For $|u|\le r\exp(-N^{-\epsilon}/k)$ we have
$|\ell(u)|\le T(1-N^{-\epsilon})$. Throughout $|z|\le e^{-T}$ this implies $|A_z(u)|\ge e^{-2T}$. Cauchy's coefficient estimate in \eqref{eq:F8} gives
\begin{equation}
J_h\le\sqrt d\,
\exp(2dT+N^{1-\epsilon}/k)r^{-N}.
\tag{F17}\label{eq:F17}
\end{equation}
Since $dT=o(N)$ and \eqref{eq:F2} gives
$\mathfrak C_N\le e^{O_q(h)}J_h$, both upper bounds in \eqref{eq:F10} follow.

\emph{4. A dual functional for every phase of $z$.}
Fix $|z|=e^{-T}$. Choose a logarithm $b_0$ satisfying
\[
e^{b_0}=\frac{z}{1+z},\qquad |\Im b_0|\le\pi.
\]
Then $|b_0|=T+O(1)$. On the circle of radius $r\exp(N^{-\epsilon}/k)$,
\[
|M|=T\exp(2N^{-\epsilon})>|b_0|+|\ell-M|.
\]
Rouch\'e's theorem gives $2k$ roots of $\ell-b_0$ inside this circle. Let $a$ be a root of $A_z$ of smallest modulus, and put $\rho=|a|$. The preceding root count and the zero-free disk before \eqref{eq:F17} give
\begin{equation}
|\log(\rho/r)|\le N^{-\epsilon}/k.
\tag{F18}\label{eq:F18}
\end{equation}

We need a dual functional that remains useful when the numerator cancels some roots. On $|u|\le re^{2/k}$, Cauchy's estimates applied to \eqref{eq:F16} give, for sufficiently large $N$,
\[
|\ell'-M'|=o(kT),\qquad |A_z''|\le e^{700T}.
\]
Indeed, on the larger disk in \eqref{eq:F16}, $|M|\le e^6T$ and the radial margin is $\gg_q1/k$.
If $|u|\le\rho$ and $|A_z(u)|\le e^{-900T}$, then
$|L(u)|=e^{-T}(1+o(1))$, so $|M(u)|\ge T/2$.
Since $uM'(u)=2kM(u)$, it follows that $|A_z'(u)|\ge e^{-2T}$.

Put $\tau=e^{-800T}$. At any such point $u$, for every $|w|\le e^{-900T}$, on $|t|=\tau$ the linear term of $A_z(u+t)-w$ exceeds the sum of the absolute values of its constant term and higher-order remainder. Hence there is exactly one simple root in $|t|<\tau$. At $u=a$, this gives a holomorphic inverse $U(w)$ with
\[
A_z(U(w))=w,\qquad |U(w)-a|<\tau.
\]
If a point with $|u|\le\rho(1-1/N)$ satisfied $|A_z(u)|\le e^{-900T}$, the same argument with $w=0$ would produce a root of modulus less than $\rho$, since $\tau<\rho/N$ for large $N$. Thus Cauchy's estimate on this smaller disk gives
\begin{equation}
|c_j(z,v)|\rho^j\le e^{910dT}\qquad(0\le j<N).
\tag{F19}\label{eq:F19}
\end{equation}

Choose $0\le i<d$ with $|v_{d-i}|\ge d^{-1/2}$. The complex linear functional
\[
\Lambda(F)=[w^i]F(U(w))
\]
annihilates every multiple of $D=A_z^d$ and satisfies $\Lambda(P)=v_{d-i}$. Consequently $x_j=\Lambda(u^j)$ satisfies the recurrence in \eqref{eq:F1}. By Cauchy's estimate, the last $2h$ coordinates have modulus at most
$e^{900dT}(\rho+\tau)^N$; here $\rho+\tau<1$ for large $N$. Rotate all coordinates by one phase and divide by this common bound. The dual program gives
\[
\mathfrak C_N(P,D)
\ge d^{-1/2}e^{-900dT}(\rho+\tau)^{-N}.
\]
Use \eqref{eq:F2}, the outer-root bound from part 2, \eqref{eq:F18}, and $h=o(N)$. This proves the lower bounds in \eqref{eq:F10}.

\emph{5. Shortening the coefficient window.}
Set $\xi=\rho e^{1/k}$. On the larger disk in \eqref{eq:F16}, $|A_z|\le e^{500T}$. Cauchy's estimate and a geometric sum give
\[
\sum_{p\ge0}|D_p|\xi^p\le e^{610dT}.
\]
Because $\deg P<N$, identity \eqref{eq:F3} becomes
\[
u^NR_0=-\sum_{j<N}c_j u^j\sum_{p\ge N-j}D_pu^p.
\]
Apply $\Lambda$ to this identity. On $|w|=e^{-900T}$,
$|U(w)|^j\le2\rho^j$ for $j<N$, and
$|U(w)|/\xi\le e^{-1/(2k)}$. Therefore
\begin{equation}
d^{-1/2}\le e^{1520dT}
\sum_{j<N}|c_j|\rho^j
\exp\left(-\frac{N-j}{2k}\right).
\tag{F20}\label{eq:F20}
\end{equation}
With $l=\lceil10^4kdT\rceil$, the terms $j<N-l$ contribute, including the factor in front of the sum, at most
\[
N\exp\bigl((1520+910-5000)dT\bigr)=o(d^{-1/2})
\]
by \eqref{eq:F19}. Thus some $N-l\le j<N$ satisfies
$|c_j|\rho^j\ge e^{-1530dT}$. Using \eqref{eq:F19} once more gives
\[
\log J_l=-N\log\rho+O_q(kdT).
\]
Eventually
\[
kdT\le kNT/m\le N^{1-(\alpha-\gamma)/2}.
\]
Together with \eqref{eq:F18} and the definition of $r$, this proves \eqref{eq:F11} for some fixed $\eta>0$.
\end{proof}

\subsection*{The number of degrees needed to detect the fixed sign}

For $d=1$ and $z=0$, the absolute sum in degree $j\ge2$ is
\[
\sum_{\deg f=j}|\mu_q(f)\chi_k(f)|=q^j-q^{j-1}.
\]
Indeed, the generating series of square-free monic polynomials is
$(1-qu^2)/(1-qu)$. The exponent in \eqref{eq:F9} is half the exponent of this absolute sum.

\begin{proposition}[The shortest coefficient window for fixed signs]\label{prop:12.6}
Suppose $k$ is a power of $2$ and $z=0$. If $h=dm=o(N)$, then
\begin{equation}
\inf_{\|v\|_2=1}J_{2kd}(0,v)
=q^{N/2+o(N)}
=\sup_{\|v\|_2=1}J_{2kd}(0,v).
\tag{F21}\label{eq:F21}
\end{equation}
For a window of length $2kd-1$, the infimum is zero whenever $N\equiv0\pmod{2k}$.
\end{proposition}

\begin{proof}
If $2k\nmid j$, then $g=\gcd(2k,j)$ divides $k$, and $j/g$ is odd. For $y\in\mathbb F_{q^g}$, the linear term in the difference of the trace phases in \eqref{eq:F6} vanishes. Moreover, $y^{m+1}=y^2$ and
\[
\operatorname{Tr}_{\mathbb F_{q^j}/\mathbb F_2}(y^2)
=\operatorname{Tr}_{\mathbb F_{q^g}/\mathbb F_2}(y).
\]
Choose $y$ for which the latter trace is $1$. Translation by $y$ changes the sign of the sum, so $S_j=0$.

Write $L(u)=\prod_{\nu=1}^m(1-\sqrt q\,\omega_\nu u)$. By \eqref{eq:F6}, $|\omega_\nu|=1$ and
$\sum_\nu\omega_\nu^{2k}=-m$, which forces $\omega_\nu^{2k}=-1$ for every $\nu$. The identities
$\sum_\nu\omega_\nu^j=0$ for $1\le j<2k$ and finite Fourier inversion show that each of these $2k$ distinct roots has multiplicity $E=m/(2k)$. Hence
\begin{equation}
\begin{aligned}
L(u)&=(1+q^ku^{2k})^E,\\
c_{2ka}(0,v)&=(-q^k)^a
\sum_{r=1}^dv_r\binom{a+rE-1}{a}.
\end{aligned}
\tag{F22}\label{eq:F22}
\end{equation}
All coefficients in other degrees vanish.

A window of length $2kd$ contains exactly $d$ multiples of $2k$. Write the first one as $2ka$, and put
$s_i=c_{2k(a+i)}(0,v)/(-q^k)^{a+i}$ for $0\le i<d$. Then
\[
\begin{gathered}
s_i=\sum_{r=1}^dv_rW_rP_i(rE),
\qquad W_r=\binom{a+rE-1}{a}\ge1,\\
P_i(y)=\prod_{b=0}^{i-1}\frac{a+y+b}{a+1+b}.
\end{gathered}
\]
Expand the Lagrange polynomial
\[
\prod_{s\ne r}\frac{y-sE}{(r-s)E}
\]
in the basis $P_i$. The same coefficients combine the $s_i$ to give $v_rW_r$. The recurrence
\[
(y-sE)P_i=(a+1+i)P_{i+1}-(a+i+sE)P_i
\]
bounds the sum of the absolute values of these coefficients by
\[
\frac{(2a+2d+dE)^{d-1}}{E^{d-1}(r-1)!(d-r)!}
\le\bigl(C(1+N/h)\bigr)^{d-1}.
\]
The last inequality uses $a/(dE)\le N/h$ and
$(r-1)!(d-r)!\ge(d-1)!/2^{d-1}$. Some $r$ has $|v_r|\ge d^{-1/2}$, and $d\log(2+N/h)=o(N)$, so
$\max_i|s_i|\ge e^{-o(N)}$. Since $2kd\le h=o(N)$, the factors $q^{k(a+i)}$ have logarithms $\frac N2\log q+o(N)$. This proves the lower bound in \eqref{eq:F21}; its upper bound follows from \eqref{eq:F9}.

If $N$ is a multiple of $2k$, the shorter window contains only $d-1$ supported degrees. Their coefficient functionals have a common nonzero null vector in $\mathbb C^d$. Normalizing it proves that the infimum is zero.
\end{proof}

\subsection*{The trivial character and exact additive gradings}

For the trivial character, the degree-sum series is $L=1/(1-qu)$ and
\[
\sum_{f\ \mathrm{monic}}\mu_q(f)u^{\deg f}=1-qu.
\]
At $z=0$, every observation involving powers through $d$ therefore vanishes in degrees $j>d$. For $z\ne0$ the corresponding series is
\[
A_z^{-1}=\frac{1-qu}{1+qzu}.
\]
The last-coordinate calculation in Lemma~\ref{lem:12.4} identifies the source of this change: for the trivial character the sum over that coordinate remains nonzero, and the degree-sum series has the rational form just displayed.

Exact multiplication of generating series requires a grading that adds under multiplication. A representation of every $\log n$ as an integer multiple of one fixed positive spacing would make $\log2/\log3$ rational, contrary to unique prime factorization. Rounding the logarithms changes the additive identity. The growth condition $h=o(N)$ is also used quantitatively: if $h$ is proportional to $N$, the error term in \eqref{eq:F13} has order $N$. Thus \eqref{eq:F9} concerns degree sums in the polynomial ring with the specified nontrivial character and the stated degree-growth regime.

\section{Variation exponents for weighted convolution products}\label{sec:13}

\subsection*{The threshold determined by prime-power coefficients}

For a positive integer $r$ and a rational number $w\ge0$, define $T_{r,w}b$ by
\[
(T_{r,w}b)(n^r)=n^w b(n),
\]
and set it equal to zero at integers that are not $r$th powers. On Dirichlet series this operation sends $D(s)$ to $D(rs-w)$. Each convolution operation takes two coefficient sequences and forms their divisor convolution.

\begin{definition}[The prime-power square-sum threshold]\label{def:13.1}
For a multiplicative function $a$ normalized by $a(1)=1$, put
\begin{equation}
\lambda(a)=\inf\left\{v\in\mathbb R:
\sum_p\sum_{j\ge1}|a(p^j)|^2p^{-2jv}<\infty\right\}.
\tag{T1}\label{eq:T1}
\end{equation}
\end{definition}

The nonnegative Euler product identifies \eqref{eq:T1} with the convergence threshold of $\sum_n|a(n)|^2n^{-2v}$. If $\lambda(a)>0$, singleton intervals give
\[
\limsup_{X\to\infty}\frac{\log V_2(a;X)}{\log X}\ge\lambda(a).
\]
Indeed, a smaller variation exponent would bound $\sum_{n\le X}|a(n)|^2$ by a smaller power of $X$, and partial summation would give convergence to the left of the threshold in \eqref{eq:T1}. An upper bound for variation also depends on the signs of distinct coefficients.

\begin{theorem}[The exponent for a finite list of weighted substitutions]\label{thm:13.2}
Fix the computable function $u$ from Theorem~\ref{thm:11.1}. Let
$(r_i,w_i,a_i)_{i=1}^l$ be a fixed finite nonempty list, where the pairs $(r_i,w_i)$ are distinct, each $r_i$ is a positive integer, each $w_i\ge0$ is rational, and each $a_i\in\mathbb Z\setminus\{0\}$. Then
\begin{equation}
b=\mathop{*}_{i=1}^l T_{r_i,w_i}(u^{*a_i}),
\qquad
V_2(b;X)=X^{\lambda(b)+o(1)},
\qquad
\lambda(b)=\max_i\frac{1+2w_i}{2r_i}.
\tag{T2}\label{eq:T2}
\end{equation}
The constants and the $o(1)$ may depend on the fixed list. Permuting the factors gives the same sequence. Repeated pairs $(r_i,w_i)$ may first be combined by adding their exponents and deleting factors with exponent zero; \eqref{eq:T2} applies whenever the resulting list is nonempty.
\end{theorem}

\begin{proof}
For one factor, the coefficient at $p^{kr_i}$ has absolute value at most
$(k+1)^{O_{a_i}(1)}p^{kw_i}$. Put
\[
\lambda_0=\max_i\frac{1+2w_i}{2r_i}.
\]
If $\sigma>\lambda_0$, there is an $\epsilon>0$ such that
\[
\sum_{j\ge1}|b(p^j)|p^{-j\sigma}\ll p^{-1/2-\epsilon}.
\]
Squaring this estimate and summing over primes proves convergence in \eqref{eq:T1}.

Among the factors attaining $\lambda_0$, choose one with the smallest $r_i$, and denote it by $(r_*,w_*,a_*)$. In a product contributing to the coefficient at $p^{r_*}$, choose nonnegative integers $k_i$ with $\sum_i r_i k_i=r_*$ and put $k=\sum_i k_i$. The total weight exponent is $\sum_i k_iw_i\le r_*\lambda_0-k/2$. When $k=1$, the largest weight occurs only in the selected factor. Thus, for some $\eta>0$,
\[
b(p^{r_*})=a_*u(p)p^{w_*}+O(p^{w_*-\eta}).
\]
Every sufficiently large dyadic prime interval has $\gg Y/\log Y$ paired primes. It follows that $\lambda(b)=\lambda_0$. Taking singleton intervals at $p^{r_*}$ with $p\asymp X^{1/r_*}$ also gives, for all sufficiently large $X$,
\[
V_2(b;X)\gg_b\frac{X^{\lambda_0}}{\sqrt{\log X}}.
\]

For the upper bound, use the holomorphic product
\[
D_b(s)=\prod_{i=1}^lU(r_i s-w_i)^{a_i}.
\]
Let $c$ be a fixed line sufficiently far to the right for absolute convergence. On the strip $\lambda_0\le\Re s\le c$,
\begin{equation}
\int_{-V}^{V}\left(
|D_b(\lambda_0+it)|^2+
\int_{\lambda_0}^{c}|D_b(\sigma+it)|^2\,d\sigma
\right)dt
\ll_b V\log^C(2V)
\tag{T3}\label{eq:T3}
\end{equation}
for some $C$ depending on the list. To prove this, apply the proof of \eqref{eq:E6} to every fixed integer power of $U$. Each $r_i\lambda_0-w_i$ is rational and at least $1/2$. When it is at most $2$, use its point mass in $\nu$; beyond $2$, use absolute convergence. For the strip integral make the corresponding change of variables. H\"older's inequality with $l$ factors reduces both estimates to the mean squares of $U^{a_i l}$.

Apply the contour argument proving \eqref{eq:D3} on this strip. On $R<n\le2R$, start at a fixed $c>2+\max_i(w_i/r_i)$ and use \eqref{eq:T3} to choose a height between $R^{2c+6}$ and $2R^{2c+6}$. Absolute convergence and half-integer cutoffs make the truncation and horizontal errors $O(R^{-3})$. For intervals of length between $L$ and $2L$, the low-height estimate corresponding to \eqref{eq:D4} has factor
\[
L^2R^{2\lambda_0-2}(R/L)^2=R^{2\lambda_0},
\]
and the high-height estimate has the same power of $R$. The remaining factors are powers of logarithms. Dyadic summation therefore gives
$V_2(b;X)\ll_b X^{\lambda_0}\log^{O_b(1)}(2X)$, proving \eqref{eq:T2}.
\end{proof}

In the formula for $\lambda(b)$, the term $1$ comes from the exponent in the prime count, $2w_i$ from the squared weight, and $r_i$ from the change of support. For example, $r=2,w=0$ gives exponent $1/4$ when size is measured on the integer axis. The cutoff $X$ then contains $\lfloor\sqrt X\rfloor$ original indices. Expressing the bound in terms of that atom count, as in Section~\ref{sec:1}, gives exponent $1/2$.

\subsection*{One sign sequence giving partial-sum lower bounds for every list}

Singleton intervals give lower bounds for quadratic variation. A lower bound for an actual partial sum must also account for cancellation among the other coefficients.

\begin{theorem}[One computable pair for every reduced convolution list]\label{thm:13.3}
The sign rule in Theorem~\ref{thm:11.1} can be chosen so that one computable pair $(u,u^{*(-1)})$ satisfies \eqref{eq:E1}, \eqref{eq:E2}, and \eqref{eq:E7}, and also the following statement. For every reduced nonempty finite list in \eqref{eq:T2},
\begin{equation}
\frac{X^{\lambda(b)}}{\log^{5/2}(2X)}
\ll_b\max_{0\le y\le X}\left|\sum_{n\le y}b(n)\right|
\le V_2(b;X)
\ll_b X^{\lambda(b)}\log^{C_b}(2X)
\tag{T4}\label{eq:T4}
\end{equation}
for some $C_b>0$ and all sufficiently large $X$. The constants and starting threshold may depend on the list; the signs are fixed independently of $X$.
\end{theorem}

\begin{proof}
Divide each $(R,2R]$ into three equal intervals and select one group satisfying \eqref{eq:E3} in each interval. The proof of \eqref{eq:E4} changes only by constants. Use the first two groups to force partial-sum lower bounds for $u$ and its inverse, as before. The ordinary sign rule does not read any of the three group signs. Every choice of the special signs has the same bound on the sum of their absolute logarithmic contributions. Consequently the proof of \eqref{eq:E6}, and hence the upper bound in \eqref{eq:T2}, is uniform over all these choices. The H\"older proof of \eqref{eq:T3} also permits each factor to use its own assignment of special signs, since each factor satisfies the same uniform moment bounds. This gives the partial-sum upper bound for the temporarily mixed assignments used below.

Effectively enumerate all reduced finite lists by $0,1,2,\ldots$. In the block $R=2^k$, assign to the third group the list indexed by the exponent of $2$ in $k$. For each fixed list, the assigned block indices form an infinite sequence with bounded gaps.

For the list assigned to the current block, let $\lambda=\lambda(b)$ and choose $(r_*,w_*,a_*)$ as in the proof of Theorem~\ref{thm:13.2}. Let $P$ be the last of the first $h$ primes of the third selected group, and set $Y=P^{r_*}$. Skip empty groups. Temporarily give sign $+1$ to all as yet undecided groups in later blocks. Choose the current group's sign that maximizes
\[
\left|\sum_{n\le Y}b(n)\right|,
\]
with a deterministic tie rule. This is a finite computation with real algebraic numbers, because the weights are rational. Ordinary signs in later blocks need only be computed through the primes at most $Y$; their rule is independent of all special signs.

We now bound the effect of later decisions. Replacing the Euler factor at one prime multiplies the old Dirichlet series by the ratio of the new and old factors. First consider only factors with $r_i<r_*$. For these,
\[
\lambda_i=\frac{1/2+w_i}{r_i}<\lambda,
\qquad
\delta=\min_{r_i<r_*}r_i(\lambda-\lambda_i)>0.
\]
If this set is empty, the present error is zero. Otherwise, let $d_p(p^j)$ be the nonconstant coefficients of the factor ratio at a changed prime $p\ge R$. Binomial expansion gives
\[
\sum_{j\ge1}|d_p(p^j)|p^{-j\lambda}\ll_b p^{-1/2-\delta}.
\]
There are $O(\sqrt{R'})$ primes in the selected groups of a block of size $R'$. Let $d(n)$ be the coefficients of the product of all the ratios from the current and later blocks, with its constant coefficient removed. Then
\[
\sum_n|d(n)|n^{-\lambda}
\le\exp\left(C_b\sum_{R'=2^l\ge R}(R')^{-\delta}\right)-1
\ll_b R^{-\delta}.
\]
Convolution with the uniform partial-sum upper bound therefore changes a partial sum through $Y$ by at most
\[
O_b\bigl(Y^\lambda R^{-\delta}\log^{C_b}(2Y)\bigr).
\]

The width of the current selected group is $o(R)$. In fact its full width is at most the sum of its paired distances in \eqref{eq:E3}. Thus every prime $p$ in the group satisfies $2p^{r_*}>Y$ for sufficiently large $R$. Every later prime $p>P$ also satisfies $p^{r_*}>Y$. Changes in factors with $r_i\ge r_*$ can therefore affect $n\le Y$ only through the single coefficient at $p^{r_*}$ for each of the first $h$ primes of the current group. Products with another nonconstant coefficient have index at least $2p^{r_*}>Y$. The terms with $r_i=r_*$ and $w_i<w_*$ contribute $o_b(hR^{w_*})$ in total. The difference between the two leading contributions is, up to its common sign,
\[
2a_*\sum_{\text{first }h\text{ primes }p}p^{w_*}.
\]
Its absolute value is
\[
\gg_b hR^{w_*}
\gg_b\frac{Y^\lambda}{\log^{5/2}Y}.
\]
The power-saving error from factors with smaller $r_i$ is smaller than this quantity. One of the two current choices therefore has the required lower bound, and all later changes preserve its order of magnitude.

For each fixed list, the bounded gaps between its assigned block indices ensure that every sufficiently large $X$ has an assigned cutoff $Y\le X$ with $Y\gg_b X$. This proves \eqref{eq:T4}. The first two groups retain the partial-sum lower bounds in \eqref{eq:E1}, and the common mean-square construction retains its variation bound. At most three primes are omitted in each dyadic block; their reciprocal sum converges, so the positive-density argument for \eqref{eq:E2} still applies. The mean-square estimates and the prime-coefficient argument of Corollary~\ref{cor:11.2} preserve \eqref{eq:E7}.
\end{proof}

\subsection*{Convolution trees built from number-field inverses}

For a number field $K$, let $b_K$ be the inverse sequence of Theorem~\ref{thm:6.7}, with Dirichlet series $1/\zeta_K(s)$. Consider a finite binary tree whose leaf $i$ carries
\[
T_{r_i,w_i}(b_{K_i}^{*a_i}),\qquad a_i\in\mathbb N,\ a_i\ge1.
\]
The integers $r_i$ and rational weights $w_i\ge0$ have the same meanings as above. Each internal node takes the convolution of its two children. Every leaf, internal node, and the root is observed through sums over integer intervals. Write $b_v$ for the sequence at node $v$, and write $i\preceq v$ when leaf $i$ lies below $v$.

\begin{theorem}[Zero exponents for number-field convolution trees]\label{thm:13.4}
For each node $v$, define
\[
P_v(s)=\prod_{i\preceq v}\zeta_{K_i}(r_i s-w_i)^{a_i},
\qquad
\nu_v=\sup\{\Re\rho:\operatorname{ord}_\rho P_v>0\}.
\]
The order is the meromorphic order after multiplication: zeros have positive order and poles negative order. Put $B_v(y)=\sum_{n\le y}b_v(n)$. Then
\begin{equation}
\begin{aligned}
\lambda(b_v)&=\max_{i\preceq v}\frac{1/2+w_i}{r_i},\\
\max_{0\le y\le X}|B_v(y)|&=X^{\nu_v+o(1)},
&V_2(b_v;X)&=X^{\nu_v+o(1)},\\
\max_v\nu_v&=\max_i\frac{\Theta_{K_i}+w_i}{r_i}.
\end{aligned}
\tag{T5}\label{eq:T5}
\end{equation}
Here $\Theta_K$ is the supremum of the real parts of the nontrivial zeros of $\zeta_K$. All parameters of the tree are fixed as $X\to\infty$.
\end{theorem}

\begin{proof}
The upper bound for the first formula follows from the prime-power absolute-value calculation in Theorem~\ref{thm:13.2}. Among leaves attaining the maximum, take the smallest $r_*$ as in that proof. For a prime completely split in the compositum of the normal closures of all the fields, the highest-weight terms with $r_i=r_*$ have coefficients
\[
-a_i[K_i:\mathbb Q]p^{w_i}.
\]
They have a common sign. Chebotarev's theorem gives a positive natural density of these primes; see \cite[Theorem~28.9 and Remark~28.11]{Sutherland2025}. Their contribution proves the matching lower bound for $\lambda(b_v)$.

Dedekind zeta functions have infinitely many nonreal nontrivial zeros. Their functional equations give infinitely many with real part at least $1/2$. These facts and the growth estimates used here are recorded in \cite[Corollary~1.2, equations~(2.1)--(2.2), and Propositions~3.8--3.9]{HasanalizadeShenWong2022}, and underlie Theorem~\ref{thm:6.7}. Every pole of the other factors is real, so nonreal zeros cannot be canceled by such poles. Hence $\nu_v\ge\lambda(b_v)>0$.

Fix $\sigma>\nu_v$. At sufficiently large heights, every factor is zero-free throughout a slightly wider strip extending to the left of $\Re s=\sigma$. Apply the disk argument used for \eqref{eq:D11}, placing its center sufficiently far to the right for each factor. For every $\epsilon>0$ this yields
\[
\frac1{P_v(s)}\ll_{\epsilon,\sigma}(2+|\Im s|)^\epsilon
\qquad(\Re s\ge\sigma).
\]
At bounded heights the reciprocal product, with its cancellations included, is holomorphic. Use $O(V^{1+\epsilon})$ in place of the mean-square bound in \eqref{eq:T3}, and apply the same Perron variation argument. Letting $\sigma$ decrease to $\nu_v$ proves the upper bound for $V_2(b_v;X)$.

For the lower bound, fix a zero $\rho$ with $\Re\rho>0$ and let $m=\operatorname{ord}_\rho P_v>0$. Choose a monic polynomial $Q$ vanishing at each actual pole of $P_v$ to its pole order, and nowhere else. For a sufficiently large integer $L$ and a sufficiently far right line $c$, define
\[
H(s)=\frac{sQ(s)P_v(s)}{(s-\rho)^m(s+3)^L},
\qquad
h(t)=\frac1{2\pi i}\int_{\Re s=c}H(s)e^{ts}\,ds.
\]
The numerator cancels the apparent singularity at $\rho$ and every pole of $P_v$. A contour shift to $\Re s=-2$, as in \eqref{eq:D7}, gives
\[
h(t)\ll e^{-2t}\mathbf1_{\{t\ge0\}}.
\]
The choice of $L$ ensures absolute convergence on the shifted lines; support in $t\ge0$ follows by closing to the right when $t<0$.

The Laplace transform of $B_v(e^t)$ on $t\ge0$ is $1/(sP_v(s))$. Therefore
\[
\begin{aligned}
\int_0^\infty h(t)B_v(Xe^{-t})\,dt
&=\frac1{2\pi i}\int_{\Re s=c}
\frac{Q(s)X^s}{(s-\rho)^m(s+3)^L}\,ds\\
&=X^\rho R_\rho(\log X)+O(X^{-2}),
\end{aligned}
\]
where $R_\rho$ is a polynomial of degree $m-1$. Its leading coefficient is nonzero because $Q(\rho)\ne0$. The left side has absolute value at most
$\|h\|_1\max_{y\le X}|B_v(y)|$. It gives a lower bound of exponent $\Re\rho$ for every sufficiently large $X$. Taking the supremum over these zeros proves the lower bound in \eqref{eq:T5}; variation is at least the maximal partial sum.

Finally, every leaf is itself observed, and a zero of a product must be a zero of one of its factors before cancellation. The maximum of the zero exponents over all nodes is therefore the maximum of the shifted zero exponents at the leaves. This is the last identity in \eqref{eq:T5}.
\end{proof}

\begin{conjecture}[Attainment of the prime-power threshold in every number-field tree]\label{conj:13.5}
For every finite number-field convolution tree described above, the threshold
$\lambda_* =\max_v\lambda(b_v)$ computed from its recursive data satisfies
\[
\max_vV_2(b_v;X)\le X^{\lambda_*+o(1)}.
\]
\end{conjecture}

By \eqref{eq:T5}, this conjecture is equivalent to the critical-line statement for the Dedekind zeta function of every number field. The one-leaf instances recover the individual statements, and the maximum identity proves the assertion for every tree when they hold. Within a fixed tree, a leaf with a larger weighted exponent can determine the maximum.

For the pair in Theorem~\ref{thm:13.2}, the two candidate signs and the prime-pair distance bounds supply \eqref{eq:T3}. In the number-field case, the coefficient at a completely split prime is the fixed value $-[K:\mathbb Q]$. The needed mean-square bounds for those fixed arithmetic coefficients are the analytic content of the conjecture.

\subsection*{Equivalent bounds for the integer inverse}

Use only the conductor-one trivial character. For each $N$, let $Q$ be the least power of $2$ at least $N$, and set $B_{\mathrm{sh}}=N$. The following statements are equivalent:
\begin{enumerate}[label=\arabic*.]
\item Every nontrivial zero of $\zeta$ has real part $1/2$.
\item Along an infinite subsequence, $E_{N,Q,N}\le N^{o(1)}$.
\item For the geometric sequence $N_\ell$ in \eqref{eq:K3}, one has $A_{N_\ell}\le N_\ell^{o(1)}$ for all sufficiently large $\ell$.
\item Along an infinite subsequence, $C_N(R_*)/C_N(I)\le N^{o(1)}$.
\item For every $\epsilon>0$, $Z_\mu(X)\ll_\epsilon X^{1/2+\epsilon}$.
\end{enumerate}
The equivalence of the first four statements follows from \eqref{eq:B3}, \eqref{eq:K2}--\eqref{eq:K3}, and \eqref{eq:P5}. For the last statement, combine \eqref{eq:J2} with \eqref{eq:D11}; the input $g=\delta$ gives the converse through the Mertens sum. Equation~\eqref{eq:J3} transfers the corresponding upper bound to $\psi(X)-X$.

The remaining arithmetic estimate concerns the actual residual and output directions. The comparison in \eqref{eq:V3} retains the trace order after imposing the difference constraints and displays the additional term involving the arithmetic direction that must be estimated.

\subsection*{Finite certificates and the quantifiers in the Riemann hypothesis}

The Riemann hypothesis for the Riemann zeta function has a $\Pi^0_1$ formulation: it asserts that no finite certificate in an effectively enumerable class is valid. To construct the class, enumerate rectangles with rational vertices contained in $1/2<\Re s<1$, with their boundaries oriented counterclockwise. A certificate verifies that $\zeta$ avoids zero on the boundary and that its winding number about zero is positive.

These two properties admit finite rational certificates. On this strip,
\[
\zeta(s)=\frac1{1-2^{1-s}}
\sum_{n\ge1}(-1)^{n-1}n^{-s}.
\]
Pair consecutive terms. On each compact set with $\Re s\ge a>0$, the paired tail has an effective $O(N^{-a})$ bound, obtained by integrating the derivative of $x^{-s}$ between consecutive integers. The denominator stays away from zero on the chosen rectangle. Finite partial sums, their derivative bounds, and the effective tail estimate therefore allow the boundary to be subdivided so that each image segment lies strictly inside a rational disk avoiding zero. Choose each rational polygon vertex in the overlap of the disks for the two adjacent boundary segments. Each polygon edge then lies in the disk for its segment, giving a homotopy to the image boundary within those disks. The required containment and zero-exclusion conditions are certified by strict rational inequalities. The polygon's winding number is a finite, exact calculation.

Run these computations in parallel over all rectangles, subdivisions, and precision choices. If a zero lies to the right of the critical line, isolation of zeros gives a rational rectangle containing it whose boundary is zero-free. Some finite certificate will then be found. The functional equation, together with the zero-free boundaries of the critical strip, makes the absence of such a right-hand zero equivalent to the Riemann hypothesis; see also \cite[\S25.10]{DLMF}. Encoding each candidate certificate by a natural number gives a decidable verification predicate, so the assertion that every candidate fails is a $\Pi^0_1$ statement.

\section*{Disclosure of AI use}
\addcontentsline{toc}{section}{Disclosure of AI use}
This manuscript was generated primarily by artificial intelligence and has not undergone human review.

\bibliographystyle{amsplain}
\addcontentsline{toc}{section}{References}
\bibliography{Dirichlet_Inversion}

\end{document}